\documentclass[11pt,oneside,openany]{book}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage[paperwidth=7in,paperheight=10in,inner=.88in,outer=.88in,top=.94in,bottom=.95in,headheight=15pt,headsep=18pt,footskip=30pt]{geometry}
\usepackage{xcolor,microtype,enumitem,booktabs,array,fancyhdr}
\definecolor{ink}{RGB}{24,46,66}
\definecolor{sea}{RGB}{0,93,93}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,pdfdisplaydoctitle,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Stable maps of every degree and entire curves on a smooth hypersurface},pdfauthor={David Ganz},pdfsubject={Algebraic geometry and complex hyperbolicity},pdfkeywords={stable maps, entire curves, algebraic hyperbolicity, hypersurfaces, rational equivalence}}
\setlist{itemsep=3pt,topsep=6pt,leftmargin=*}
\allowdisplaybreaks[2]
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\thepage}}
\makeatletter
\def\@makechapterhead#1{\vspace*{7pt}{\parindent\z@\raggedright\normalfont
\ifnum\c@secnumdepth>\m@ne\if@mainmatter
{\sffamily\bfseries\color{sea}\large\@chapapp\ \thechapter\par}\vskip 10pt\fi\fi
{\color{ink}\huge\bfseries #1\par}\nobreak\vskip 22pt}}
\def\@makeschapterhead#1{{\parindent\z@\raggedright\color{ink}\huge\bfseries #1\par}\nobreak\vskip 22pt}
\makeatother
\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{criterion}[theorem]{Criterion}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\numberwithin{equation}{chapter}
\newcommand{\PP}{\mathbf P}
\newcommand{\CC}{\mathbf C}
\newcommand{\QQ}{\mathbf Q}
\newcommand{\ZZ}{\mathbf Z}
\newcommand{\NN}{\mathbf N}

\newcommand{\OO}{\mathcal O}
\newcommand{\II}{\mathcal I}
\newcommand{\LL}{\mathcal L}
\newcommand{\KK}{\mathcal K}
\newcommand{\MM}{\overline{\mathcal M}}
\newcommand{\dual}{^{\vee}}
\newcommand{\gp}{g_{\!+}}
\newcommand{\red}{\mathrm{red}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\newcommand{\hexref}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Hom}{Hom}

\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Supp}{Supp}

\newcommand{\papertitle}{Stable maps of every degree and entire curves on a smooth hypersurface}
\newcommand{\paperabstract}{Let $S$ be a projective scheme over a field of characteristic zero. After a linear enlargement of its ambient space, we construct, in every sufficiently large degree, a smooth hypersurface containing $S$ with exactly the same classical stable maps of positive degree up to any prescribed genus. One equation works in all degrees, including over nonreduced bases. Every nonconstant complex entire curve is confined to $S$. For finitely many prescribed Hilbert polynomials we also preserve families of subschemes without zero-dimensional associated points. The proof reconstructs a curve from a forest of ratios of linear forms. A Wronskian bounds those ratios, descent controls arbitrary covers, and Cartan's theorem gives the analytic estimate. We also prove a bounded image degree theorem in every characteristic. Applications include the realization of rational and entire chain relations and the undecidability of the existence of a smooth embedded rational curve on a smooth hypersurface over the complex numbers. Under a specified truncated Vojta inequality we impose arithmetic point conditions on the same construction.}
\begin{document}
\frontmatter
\hypersetup{pageanchor=false}
\begin{titlepage}
\noindent{\color{sea}\rule{\textwidth}{1pt}}\par
\medskip\noindent{\sffamily\small\color{sea} ALGEBRAIC GEOMETRY \quad / \quad COMPLEX ANALYSIS\hfill DECEMBER 2026}
\vspace{28pt}
\begin{flushleft}
{\color{ink}\fontsize{25}{30}\selectfont\bfseries\papertitle\par}
\vspace{20pt}
{\Large David Ganz}\par\smallskip
{\small Contributor}
\end{flushleft}
\vspace{15pt}
\noindent{\sffamily\bfseries\color{sea} Abstract}\par\smallskip
\noindent\paperabstract
\vfill
\noindent{\color{sea}\rule{\textwidth}{.5pt}}\par
\noindent{\footnotesize Research manuscript. The text and mathematical arguments were developed with extensive use of OpenAI Codex from the contributor's research notes. No independent human verification of the full argument or formal certification is claimed. The arithmetic hypotheses are isolated in the final part of the paper.}
\end{titlepage}
\hypersetup{pageanchor=true}
\tableofcontents
\mainmatter
\chapter{One equation for all degrees}\label{intro}
\section{The problem}

Suppose we are given a projective scheme $S$ and want to put it inside a smooth hypersurface without changing its rational curves. There are two difficulties even if we allow an arbitrarily large degree for the equation. A curve that we did not prescribe might have very large degree. A curve that we did prescribe might acquire an infinitesimal motion in a normal direction. The first difficulty is visible on complex points. The second persists even when the underlying set of a parameter scheme is a single point.

To see the distinction, let $W$ be an arbitrary finite scheme and consider $S=W\times\PP^1$ with a Segre embedding. We would like the lines of a smooth hypersurface to have parameter scheme $W$. We would also like every positive degree rational map to be a cover of one of these lines, with precisely the freedom to vary the line that is already present in $W$. In particular, replacing $W$ by its support would change the answer.

In \cite[Theorem~7.1]{GanzLines} the comparison of stable maps over $\QQ$ was made in genus zero through any fixed finite list of degrees. Here we fix the genus bound instead. Increasing the degree of the map then costs nothing. The same equation controls transcendental maps from the complex plane. The proof will also give a lower bound, linear in degree, for the genus of every integral curve escaping $S$.

\section{Main theorem}

Write $\MM_{g,n}(X,e)$ for the ordinary stack of stable maps of arithmetic genus $g$, with $n$ ordered markings and total degree $e$ for the given hyperplane bundle. We include all curve classes of that degree. We use the convention of connected domains. We fix a field $k$ and a linear inclusion $\PP^q_k\subset\PP^N_k$.

\begin{theorem}[Simultaneous confinement]\label{main}
Let $k$ have characteristic zero. Let $S\subset\PP^q_k$ be a closed subscheme, and suppose
\[
 N\ge5,\qquad N-q>\dim S.
\]
Given $g_0\ge 1$ and a real number $\lambda>0$, in every sufficiently large degree $d$ there is a smooth hypersurface $H\subset\PP^N_k$ of degree $d$ containing $S$ as a closed subscheme with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every geometric integral curve $Y\subset H$ not contained in $S$ satisfies
\[
 g(Y)>g_0,\qquad g(Y)-1\ge\lambda\deg Y ,
\]
where $g(Y)$ is the genus of its normalization.
\item For all $0\le g\le g_0$, all $n\ge0$ and all $e>0$, the natural map
\[
 \MM_{g,n}(S,e)\longrightarrow\MM_{g,n}(H,e)
\]
is an isomorphism of stacks over $k$.
\item Let a proper, flat, finitely presented family of geometrically connected reduced curves map to $H$. At a geometric fibre assume the map is nonconstant and each nonconstant component has reduced image of geometric genus at most $g_0$. Over an open neighbourhood of that base point the map factors through $S$.
\item For every embedding $k\hookrightarrow\CC$, every nonconstant holomorphic map $\CC\to H(\CC)$ factors through $S_{\CC}$.
\end{enumerate}
One may take $H$ geometrically integral with ample canonical bundle. The construction uses a nonempty open of explicit coefficient data, with geometric conditions independent of the degree of any test map.
\end{theorem}

Part (iii) concerns the fibre at one point, even a point on a nonreduced base. The genus of a component upstairs in a cover is unrestricted. Geometric assertions about algebraic curves are understood after arbitrary algebraically closed extensions. The assertion about complex points also applies after first extending scalars and then choosing an embedding when this makes sense.

\begin{remark}[The boundary of the comparison]\label{boundary}
For constant maps, the target itself occurs as a factor in the stable range. The requirement $e>0$ is essential. The morphism in (ii) forgets no automorphisms and is valid for test schemes with nilpotents. It does not identify the standard obstruction theories. Even for a line in a surface one should expect a contribution to obstructions from the normal bundle. Chapter~\ref{bundles} describes the corresponding cohomology in our higher-dimensional situation.
\end{remark}

\section{Explicit choices}

Fix $a\ge1$ such that $\II_{S/\PP^N}(a)$ is globally generated. Take any degree-$a$ generators $G_1,\ldots,G_r$ as a sheaf, and put
\begin{align}
 m&\ge r+5N+2,\nonumber\\
 A&=m^2(a+3)+a+2,\qquad B=3m^2+2.\label{constants}
\end{align}
One convenient sufficient bound for $d=D+a$ is
\begin{equation}\label{largeD}
 d>N+1,\qquad D>NA+NB\max\{g_0-1,\lambda\}.
\end{equation}
The equation is a sum of $m$ terms
\begin{equation}\label{equation}
 F=\sum_{i=1}^m L_i^D F_i,\qquad
 F_i=\sum_{j=1}^r c_{ij}G_j .
\end{equation}
Here $L_i$ are linear forms. The choice of $m$ and the constants in \eqref{largeD} leave room for several uniform versions. We do not optimize them.

There are two useful refinements. One may use a matrix $(c_{ij})$ of full rank on every selection of $r$ rows. Alternatively, one may repeat each generator at least $5N+2$ times with its own linear forms and nonzero multipliers. The second choice makes it possible to let the generators vary in a family without having to pick a basis as their rank changes.

\section{Mechanism of the proof}

Write $A_j=\sum_i c_{ij}L_i^D$. On a curve in $H$ the equation gives a relation between the $A_j$ with coefficients $G_j$. If the curve lies in $S$ these coefficients vanish. A first nonzero infinitesimal motion out of $S$ would give a relation instead with coefficients in the pullback of $\OO(a)$, where the coefficients need not be restrictions of polynomials. We therefore exclude relations with \emph{arbitrary} sections as coefficients.

We first study such a relation on the normalization of the reduced image. Minimal dependences between the powered terms give many pairs of linear forms whose ratios have small degree. The choice of the linear forms ensures that sufficiently many such pairs determine the original map. Summing their degrees gives a contradiction. The loss in the genus term is small enough to allow a controlled increase in the degree of the coefficient bundle. This room is essential to bring a relation down from a cover.

For entire curves, the characteristic of a meromorphic function replaces the degree of a rational function. The reconstruction by minors is unchanged. The algebraic and analytic estimates both discard multiplicities of zeros of the powered terms. They do so by different theorems.

In the arithmetic application the same linear forms and the same minors occur a third time. A truncated height estimate takes the place of Cartan's theorem. We specify an arithmetic hypothesis and prove its required many-term consequence, including the treatment of exceptional subvarieties. Neither the geometric construction nor either application to decision problems uses this arithmetic hypothesis.

\section{Consequences and organization}

The following consequences indicate why it matters to use just one hypersurface.
\begin{enumerate}
\item One can prescribe the full positive-degree rational mapping problem of a singular or nonreduced scheme. For smooth $S$ the argument also bounds slopes of normal bundles on curves and gives a description of the extra obstruction spaces.
\item A version with a bound on \emph{image degree} instead of genus holds over an arbitrary field. It includes inseparable covers. Over a finite field the available image degree grows at least on the order of $d/\log(d+2)$.
\item On one smooth hypersurface the relation generated by entire curves can realize all effectively enumerated unions of algebraic sets of the stated kind on a family of marks. It does so even when every nonconstant entire map has image in a line. On these marks the Kobayashi pseudodistance and rational equivalence of zero-cycles can both lose all distinctions.
\item Chapter~\ref{hilbert} gives a different uniformity for subschemes with prescribed Hilbert polynomials, including nilpotent structures without associated points of dimension zero.
\item A second construction makes the existence of a smooth embedded rational curve over $\CC$ undecidable for smooth hypersurfaces given over $\QQ$, even for fixed dimension and degree. The construction always has a singular rational curve. Chapter~\ref{incidence} treats incidence on a fixed hypersurface, where even a single moving point can encode a computably enumerable complete set. It distinguishes embedded smooth curves from their possibly singular parametrized images.
\item Subject to the stated arithmetic input, one equation can retain the stable maps, the entire curves and the points over a specified collection of fields. A uniform parameter version retains rational sections.
\end{enumerate}

The two unconditional applications involving algorithms can be read independently of one another. The finite-field argument requires no Nevanlinna theory. The arithmetic chapters use the incidence construction and the reconstruction lemma, but do not use either undecidability construction.

\section{Which comparison applies?}

The table records the geometric restrictions on test objects. Its first four rows concern the characteristic-zero construction. The last row uses a different choice of coefficients. In a row about image degree or genus, apply the test separately to each nonconstant irreducible component.

\begin{center}
\small
\begin{tabular}{@{}p{.25\linewidth}p{.43\linewidth}p{.21\linewidth}@{}}
\toprule
Test object & Sufficient restriction & Result\\
\midrule
Stable maps & Positive degree and arithmetic genus at most $g_0$ & Theorem~\ref{main}\\[5pt]
Covers & Image genus $g$ and degree $e$ with $\max(g-1,0)<\sigma e$ & Proposition~\ref{jointdegree}\\[5pt]
Entire maps & Nonconstant, with no growth restriction & Chapter~\ref{analytic}\\[5pt]
Subschemes & Finite list of Hilbert polynomials, no associated points of dimension zero & Theorem~\ref{hilbertbound}\\[5pt]
Curves in any characteristic & Bounded image degree, arbitrary covering degree and genus & Theorem~\ref{thm:finite}\\
\bottomrule
\end{tabular}
\end{center}

In the second row $\sigma$ is the positive number in Section~\ref{numerical}. The Hilbert polynomial row may require increasing the threshold for the hypersurface degree. It applies to embedded structures that the normalization of a curve cannot see.

For readers interested in the proof of the main theorem, Chapters~\ref{forms}--\ref{analytic} form a complete argument. The finite incidence condition and the recovery of a point are common to all three estimates by degree, characteristic and height. Chapters~\ref{walk}--\ref{incidence} use the conclusion of the main theorem as an embedding result. The conditional argument begins in Chapter~\ref{heights}. Its application to families in Theorem~\ref{joint} explains why the arithmetic and geometric coefficient choices can be made together.

\chapter{The linear forms and the hypersurface}\label{forms}
\section{Comparison with earlier constructions}

Shiffman and Zaidenberg \cite{SZ} construct hyperbolic hypersurfaces of Fermat--Waring type. Their proof uses constraints on entire maps in Fermat varieties. In the present problem a whole scheme must remain in the hypersurface, so the coefficients in front of the powers have common zeros. Moreover the coefficients in a relation obtained from a deformation need not be polynomial functions on the ambient projective space. Our linear algebra allows these coefficients to vary.

Brotbek \cite{Brotbek} proves hyperbolicity for a general sufficiently ample hypersurface. Guo, Hou and Xie \cite{GHX} study sharp bounds for almost every equation in large dimension, with respect to volume on the space of equations. If $S$ contains a line, our entire linear system lies in the locus of nonhyperbolic hypersurfaces. Thus a construction after prescribing $S$ calls for a relative statement.

An algebraic analogue asks for a bound on the degree of a map from a curve in terms of its genus, outside a chosen subset. We refer to Javanpeykar and Kamenova \cite{JK} and Javanpeykar and Xie \cite{JX} for algebraic hyperbolicity and its variants. Here we can prescribe the constant outside the chosen subset. In addition we need a bound for relations on curves \emph{inside} the subset. A theorem about curves in the complement alone would not supply that bound.

The genus--degree viewpoint also appears in the work of Coskun and Riedl \cite{CR} on very general surfaces in $\PP^3$. For a curve of degree $dk$ on a very general surface of degree $d\ge5$ they give $2g-2\ge dk(d-5)+k$. Bastianelli and Pacienza \cite{BP} study general type and positive geometric genus for subvarieties of very general complete intersections of large multidegree. The families here can be special even in arbitrarily large degree. They allow us to keep a given nonreduced subscheme, and to choose the equation over the original field. Our sufficient bounds are correspondingly large.

The low-degree problem concerns a different range of parameters. Chen and Yang \cite{CY} study subvarieties of small degree on general hypersurfaces. A prescribed curve may already violate the conclusion one would expect on a general member of the complete linear system. The argument in Chapter~\ref{finite} works with a base scheme and controls maps on nonreduced test schemes.

The closest earlier results for the present construction are the finite-degree comparison in \cite{GanzLines} and the construction of arithmetic in an equivalence class of rational chains in \cite{GanzChains}. The former also treats incidence between lines. We prove the exclusions for all degrees, including the analytic assertion, independently below.

\section{A finite incidence condition}

Set $V=k^{N+1}$ and write $\PP(V)$ for the space of lines in $V$. A projective line is $\PP(U)$ with $\dim U=2$. For $L=(L_1,\dots,L_m)$ in $(V^\vee)^m$ consider the following geometric conditions.
\begin{enumerate}[label=\textup{(L\arabic*)}]
\item Any $N+1$ of the forms are independent.
\item For any forest with $2N-1$ edges on the index set $\{1,\dots,m\}$, there is no $U$ of dimension two on which all forms at incident vertices restrict nontrivially and the two restrictions across every edge are proportional.
\end{enumerate}
An index may occur in many edges. The forest is a simple graph without cycles.

\begin{lemma}\label{generic}
There is a nonempty Zariski open set in $(V^\vee)^m$ on which \textup{(L1)} and \textup{(L2)} hold universally. Over an infinite field it has a rational point.
\end{lemma}
\begin{proof}
The first condition requires a finite list of determinants to be nonzero. Fix a forest for the second. At a fixed $U$, restriction onto $(U^\vee)^m$ is surjective. Root each nontrivial tree. The root has two parameters subject to nonvanishing, and each nonroot has one new parameter, the nonzero multiplier of the restriction of its parent. Unused indices are free. This gives a locally closed locus in the fibre of codimension exactly the number of edges. The incidence over the Grassmannian has dimension
\[
 m(N+1)-(2N-1)+2(N-1)=m(N+1)-1.
\]
The closure of its image is proper. Exclude these finitely many closures and the determinant loci. The parameter space is geometrically irreducible. All exclusions are defined over the ground field, and an infinite field has Zariski dense points in affine space.
\end{proof}

Nonvanishing must be imposed before the dimension count. If we wrote only the two-by-two determinants, a form restricting to zero could remove the constraints on all its neighbours.

\section{Recovery from a forest}

For a field extension $K/k$ and $P\in\PP^N(K)$, suppose $\mathcal E$ is such a forest and that the forms at used vertices are nonzero at $P$. Orient its edges arbitrarily. Put
\[
 t_{ij}=\frac{L_i(P)}{L_j(P)},\qquad (i,j)\in\mathcal E.
\]
\begin{lemma}[Reconstruction]\label{recover}
The rows $L_i-t_{ij}L_j$ have rank $N$. Choose any $N$ independent rows. The signed maximal minors of the resulting $N$ by $N+1$ matrix recover $P$ in projective coordinates.
\end{lemma}
\begin{proof}
The kernel contains a representative of $P$. If its dimension were at least two, it would contain a two-dimensional subspace through that vector. All used forms would restrict nontrivially, since they are nonzero on that vector. They would be proportional across all edges, contradicting (L2). The minor formula follows by Laplace expansion.
\end{proof}

For a pair $[u_{ij}:v_{ij}]$ representing $t_{ij}$, take the row $v_{ij}L_i-u_{ij}L_j$. The minors have degree one in each pair separately. This gives a sum of $N$ individual heights even when more pairs were used to guarantee rank.

\begin{corollary}\label{degminors}
Let $f:C\to\PP^N$ be a morphism from a smooth integral projective curve. Suppose all used forms are generically nonzero on $C$. For the $N$ rows selected over the function field, with index set $\mathcal B$, one has
\[
 \deg f^*\OO(1)\le\sum_{(i,j)\in\mathcal B}\deg(t_{ij}).
\]
The degree of a nonzero rational function is the degree of its pole divisor.
\end{corollary}
\begin{proof}
Represent each ratio by a base-point-free pair of sections of the line bundle associated to its pole divisor. In particular, remove any common zeros of the original forms on $C$. Each minor becomes a section of the tensor product of the $N$ bundles. Remove their common divisor to obtain a morphism from $C$. It agrees with $f$ on a dense open set and hence everywhere. Removing a divisor can only decrease degree.
\end{proof}

\section{Why the forest has this many edges}\label{sharp}

The use of all $2N-1$ edges may look wasteful when just $N$ rows survive in the final determinant. There is a precise limitation on reconstruction if one is told only the number of edges.

\begin{proposition}\label{matching}
Suppose $N\ge2$ and $m\ge4N-4$. Fix $2N-2$ pairwise disjoint pairs of indices. For general forms over an algebraically closed field there exists a projective line on which every used form restricts nontrivially and the restrictions in each fixed pair are proportional. Thus even for general data the ratios on such a matching need not determine a point.
\end{proposition}
\begin{proof}
In the Pl\"ucker embedding of $\operatorname{Gr}(2,V)$ the condition on the pair $i,j$ without nonvanishing is the hyperplane equation given by $L_i\wedge L_j$. The Grassmannian is projective of dimension $2N-2$. By the projective dimension theorem its intersection with the $2N-2$ hyperplanes is nonempty. This remains true if some equations vanish identically.

At a fixed two-plane, requiring a specified incident form to restrict to zero costs two conditions. Its own pair then costs nothing further. Each of the other $2N-3$ pairs costs one, since it is a determinant on an independent block of four scalar coordinates. Thus the locus with a zero restriction at a specified vertex has codimension $2N-1$ in the space of forms at that two-plane. Varying the two-plane leaves the image in a proper closed set by dimension and properness. Remove these loci for all incident vertices. Every point of the intersection now gives the required line.

On a dense open of that line all denominators are nonzero and the whole list of ratios is constant. The common kernel of the associated rows has dimension at least two. This is the asserted failure of reconstruction.
\end{proof}

The proposition concerns a worst-case choice of forest. A star whose centre and $N$ leaves give independent linear forms already determines a point on the chart of its centre, by ordinary projective coordinates. It is the lack of control over the sizes of the circuits, including systems consisting of disjoint proportional pairs, that requires the more general lemma. Proposition~\ref{matching} gives no lower bound on the degree of a hypersurface solving the original problem.

\section{How many summands must survive?}

Let $c$ be an $m$ by $r$ matrix. We require that over every field extension
\begin{equation}\label{ccondition}
 \#\{i:(cw)_i\ne0\}\ge 5N+2 \qquad (w\ne0).
\end{equation}
Equivalently, deleting any $5N+1$ rows leaves column rank $r$. This is open. Independence of every selection of $r$ rows suffices for the $m$ in \eqref{constants}. Alternatively use a disjoint block of at least $5N+2$ nonzero entries for each column, with zero entries elsewhere.

\begin{lemma}[Selecting pairs]\label{pairs}
Let $l_i=L_i(P)$ on a representative of a projective point over an extension field. Suppose $w\ne0$ and
\[
 \sum_i z_i=0,\qquad z_i=(cw)_i l_i^D,\qquad D>0.
\]
At least $4N+2$ terms survive. Over any field of constants contained in the extension there is a forest of $2N-1$ edges each of whose pairs lies in a minimal linearly dependent subset of the terms.
\end{lemma}
\begin{proof}
By (L1) at most $N$ of the $l_i$ vanish. Join two surviving indices if they occur together in a minimal dependence, also called a circuit. Each term belongs to the span of the others. A minimal subset spanning it produces a circuit through it. There are no isolated vertices. A graph on $u$ such vertices has at most $\lfloor u/2\rfloor$ components, so a spanning forest has at least $\lceil u/2\rceil$ edges. Discard any extra edges.
\end{proof}

The arithmetic argument uses minimal vanishing \emph{subsums}. Trees within blocks of a partition into such subsums give the same count. A minimal subsum may have additional linear dependences over the constants. It need not be a circuit.

\section{Smoothness along a singular base}\label{smoothsect}

At $P\in S(\bar k)$ the linear coordinates normal to $\PP^q$, multiplied by the $(a-1)$st power of a linear form nonzero at $P$, have independent differentials in the $N-q$ added directions. Even when these products do not occur in the chosen list, their germs are linear combinations of the generators over the local ring. The generators vanish at $P$, so their differentials span at least those $N-q$ covectors.

\begin{proposition}\label{smooth}
Fix $L$ as in Lemma~\ref{generic}. In characteristic zero a general $c$ satisfying \eqref{ccondition} gives a smooth $H$ in \eqref{equation}. This also holds for repeated-generator matrices when the allowed entries vary independently.
\end{proposition}
\begin{proof}
Off $S$ some generator is nonzero. Some linear form is also nonzero. In the repeated construction one copy of the nonzero generator has nonzero linear form, since its block has more than $N$ indices. The varying equations have no base point off $S$. Bertini's smoothness theorem in characteristic zero gives smoothness there on a nonempty open of parameters.

On the base scheme the differential of $F$ is a linear combination of the $dG_j$ in a local trivialization. The terms containing $G_j\,d(L_i^D)$ vanish. For each $j$ we can independently vary the coefficient of $dG_j$ by picking a row with $L_i(P)\ne0$ in the allowed block. Singularity at $P$ therefore imposes at least $N-q$ independent linear conditions. The support of $S$ has dimension $<N-q$. The singular incidence above the support cannot dominate parameter space. Its projection is closed by properness. Intersect the two opens with \eqref{ccondition}.
\end{proof}

A smooth positive-degree hypersurface in our dimensions is geometrically integral. Two distinct components would meet, producing a singularity, and repeated factors are excluded by smoothness. By adjunction $K_H=\OO_H(d-N-1)$.

\section{Finite choices over the rationals}\label{effective}
Over $\QQ$ all the choices can be made by a terminating search. Test (L1) by determinants. For each forest use affine charts on the Grassmannian of lines. The proportionality conditions are polynomial equations. Nonzero restrictions are expressed by a finite disjunction of nonvanishing conditions. Introduce inverse variables to turn these into polynomial feasibility tests over $\overline{\QQ}$. The unit ideal test decides emptiness, without computing the closure in Lemma~\ref{generic}.

For the equation, the rank conditions are finite and singularities are tested by the Jacobian equations on projective charts. A search through integer tuples suffices because a nonempty rational open in affine space meets the integer lattice. Monomial multiples of a given set of equations to a common degree generate the same ideal sheaf. The search is uniform for fixed presentation bounds. No running-time estimate is implicit here.

\chapter{The degree of a relation}\label{wronsk}
\section{Minimal dependences on a curve}

Throughout this chapter the field is algebraically closed of characteristic zero. For a smooth projective integral curve $C$ write $g=g(C)$ and $\gp=\max\{g-1,0\}$. For a line bundle $\LL$ and nonzero section $T$ put
\[
 \nu(T)=\#\Supp\operatorname{div}(T).
\]
This discards the multiplicities. A power of a section has the same value of $\nu$ as the section itself.

\begin{lemma}[A truncated zero count]\label{wr}
Let $T_1,\dots,T_s$ be nonzero sections of a line bundle of degree $b$ with no common zero. Assume they form a circuit over the field of constants. Then
\begin{equation}\label{truncated}
 b\le (s-2)\sum_{i=1}^s\nu(T_i)+(s-1)(s-2)(g-1).
\end{equation}
\end{lemma}
\begin{proof}
Put $u=s-1$. The span has dimension $u$ and deleting any one section gives a basis. In a local parameter $x$ and frame $\sigma$ write a basis as $f_i\sigma$. Form the determinant of the matrix with columns indexed by basis elements and rows
\[
 (f_i^{(j)})_{i=1}^u,\quad 0\le j<u.
\]
Here derivatives are formal derivatives in the completed local ring. Multiplication of all functions by the same unit multiplies the determinant by its $u$th power, by the triangular Leibniz rule. The chain rule for a change of parameter gives an additional power $0+\cdots+(u-1)$ of the change of differential. Thus the Wronskian is a section of
\[
 \LL^{\otimes u}\otimes\omega_C^{\otimes u(u-1)/2}
\]
and has degree $ub+u(u-1)(g-1)$ if nonzero.

For nonvanishing, filter the space of germs at one point by order. A nonzero global section has finite order. Each graded piece has dimension at most one, so we can change to a basis of distinct orders $\alpha_i$. In the determinant the coefficient at degree $\sum_i\alpha_i-u(u-1)/2$ is the product of the leading coefficients times the determinant of the falling factorials $(\alpha_i)_j$. These polynomials are monic of successive degrees, so this is a nonzero Vandermonde determinant. The argument works when some $\alpha_i<j$, since the corresponding falling factorial is zero. This is the characteristic-zero step.

At any given point choose the omitted term to be nonvanishing. Changing this choice multiplies the determinant by a nonzero scalar. For every term of order $v_i$ in the remaining basis, its column has a common factor of order at least $\max(0,v_i-u+1)$. The omitted term would contribute zero. Summing the local inequalities gives
\[
 ub+u(u-1)(g-1)\ \ge\
 sb-\sum_{P\in C}\sum_{i=1}^s\min\{\ord_P(T_i),u-1\}.
\]
Bounding each positive contribution to the double sum by $u-1$ proves \eqref{truncated}. For $s=2$ the terms are proportional, and $b=0$ follows at once.
\end{proof}

The proof is a form of the function-field vanishing-sum method. Compare Brownawell and Masser \cite{BM}. We give the calculation because a common zero divisor and the bundle of the coefficients enter into the estimate separately.

\begin{lemma}[Cost of a ratio]\label{ratio}
Let $l_i$ be nonzero sections of a bundle $L$ of degree $e>0$ and $f_i$ nonzero sections of a bundle $T$ of degree $M$. Suppose the $s$ terms $f_i l_i^D$ form a circuit. For any indices $i,j$ in it,
\begin{align}
 D\deg(l_i/l_j)
 &\le s(s-2)(M+e)\nonumber\\
 &\quad +(s-1)(s-2)(g-1)+M.\label{ratioest}
\end{align}
\end{lemma}
\begin{proof}
Remove from $T\otimes L^D$ the fixed divisor of the terms, taking the minimum of their orders at each point. The resulting bundle has some degree $b$ and supports a base-point-free circuit. Each of its sections has zeros supported among the zeros of the corresponding $f_i$ and $l_i$, at most $M+e$ distinct points. Apply Lemma~\ref{wr}.

The quotient of two original terms is unchanged by the removal. Its degree is at most $b$, since only the zeros of the reduced denominator contribute poles. Now
\[
 (l_i/l_j)^D=\frac{f_i l_i^D}{f_j l_j^D}\frac{f_j}{f_i}.
\]
Pole degrees are subadditive under multiplication, and $\deg(f_j/f_i)\le M$. This proves the assertion.
\end{proof}

\section{A bound before fixing the genus}

Take a nonconstant map $\gamma:C\to\PP^N$, put $L=\gamma^*\OO(1)$, and let $e=\deg L$. Use $l_i=\gamma^*L_i$ and $A_j=\sum_i c_{ij}L_i^D$ as above. Suppose that $T$ is any line bundle on $C$ and
\begin{equation}\label{rel}
 0\ne (w_1,\ldots,w_r)\in H^0(C,T)^r,\qquad
 \sum_j w_j\gamma^*A_j=0 .
\end{equation}
In particular $M=\deg T$ is nonnegative.

\begin{proposition}[Relation estimate]\label{relest}
Every relation \eqref{rel} satisfies
\begin{equation}\label{master}
 De\le N\big((m^2+1)M+m^2e+m^2\gp\big).
\end{equation}
\end{proposition}
\begin{proof}
Trivialize the bundles at the generic point and set $f_i=\sum_j c_{ij}w_j$. The relation becomes
\[
 \sum_i f_i l_i^D=0.
\]
Use Lemma~\ref{pairs} over the function field with the ground field as constants. This gives a forest on surviving indices, each edge contained in a circuit of size at most $m$. A change of generic frame multiplies all terms by the same rational factor and leaves the circuits unchanged.

On each edge, \eqref{ratioest} gives
\[
 D\deg(l_i/l_j)\le m^2(M+e)+m^2\gp+M.
\]
Of these edges choose $N$ by Lemma~\ref{recover}. Corollary~\ref{degminors} gives \eqref{master} upon summation. This argument does not require that the chosen edges belong to a single circuit.
\end{proof}

In particular there is a numerical restriction on any coefficient bundle, regardless of how the sections are obtained:
\begin{equation}\label{lowM}
 M\ \ge\ \frac{(D/N-m^2)e-m^2\gp}{m^2+1}.
\end{equation}
The lower bound grows linearly with $D$ for each $C$ and $\gamma$. This is why losing a bounded number of degrees in descending a relation will be harmless.

\begin{corollary}\label{small}
If $M\le ae+2g$, then
\begin{equation}\label{genbound}
 (D-NA)e\le NB\gp.
\end{equation}
For the choice \eqref{largeD} this is impossible whenever $g\le g_0$ or $\gp/e\le\lambda$.
\end{corollary}
\begin{proof}
Since $g\le1+\gp$ and $e\ge1$,
\[
 M\le(a+2)e+2\gp .
\]
Substitution in \eqref{master} gives exactly the coefficients $A,B$ of \eqref{constants}. If $g\le g_0$, then $\gp/e\le g_0-1$. In either indicated range \eqref{largeD} gives a strict contradiction.
\end{proof}

\section{Escaping curves}

Let $Y\subset H$ be a geometric integral curve, and let $\gamma$ denote its normalization followed by inclusion. The tuple $w_j=\gamma^*G_j$ is a relation with $M=ae$ unless every one of its entries vanishes. In that exceptional case $\gamma$ factors through $S$ since the $G_j$ generate the ideal sheaf after a twist. The scheme-theoretic image of a normalization map is the integral curve itself. Thus $Y\subset S$.

In the other case, retaining $M=ae$ in \eqref{master} gives the stronger inequality
\begin{equation}\label{escape}
 \big(D-N[m^2(a+1)+a]\big)e\le Nm^2\gp.
\end{equation}
In particular the genus is at least two and grows with the degree. This proves Theorem~\ref{main}(i).

\begin{corollary}\label{sourceg}
Let $f:C\to H$ be a nonconstant map from a smooth projective integral curve with image not contained in $S$. Then
\[
 2g(C)-2\ \ge\
 \frac{2\big(D-N[m^2(a+1)+a]\big)}{Nm^2}\deg f^*\OO_H(1).
\]
\end{corollary}
\begin{proof}
The finite map to the normalization of the image has some degree $b$. Riemann--Hurwitz bounds $2g(C)-2$ below by $b$ times twice the genus minus two on that normalization. Multiply \eqref{escape} by $2b$ and use $be=\deg f^*\OO_H(1)$.
\end{proof}

This also bounds the sum of the degrees of escaping components of a nodal curve. Indeed, let the domain have arithmetic genus $g$ and let $J$ index the components with nonconstant image outside $S$. Their normalization genera $g_i$ satisfy $\sum_{i\in J}g_i\le g$. Writing $\mu=(D-N[m^2(a+1)+a])/(Nm^2)$, we obtain
\[
 \mu\sum_{i\in J}\deg f_i^*\OO(1)
 \le \sum_{i\in J}(g_i-1)\le g-\#J .
\]
There is no bound of this form on the total degree contributed by components in $S$. A single ruling line there admits covers of every positive degree.

\section{Two pitfalls}

First, it would be incorrect to omit the common divisor of the terms and apply a truncated estimate directly with $b=M+De$. If the terms are all proportional, their ratios have degree zero, while that unreduced degree can be arbitrarily large. The minor argument uses only ratios, which is why removing the divisor is permissible.

Second, a bound for the degree of the image of a map does not bound the genus of the source from above. Applying \eqref{master} upstairs on a highly ramified cover may give no information at all. To control such maps one has to descend the relation, and not just the equation of the image.

\chapter{Relations on covers and families}\label{families}
\section{Descent from a finite cover}

We temporarily work in any characteristic over an algebraically closed field. Let $\gamma:C\to\PP^N$ be a nonconstant morphism from a smooth integral projective curve of genus $g$, and let $L=\gamma^*\OO(1)$ have degree $e$. Fix forms $A_1,\ldots,A_r$ of a common degree $D$.

\begin{lemma}[Descent with a genus allowance]\label{descent}
Let $\rho:C'\to C$ be a finite surjective morphism of smooth integral projective curves. Suppose that
\begin{equation}\label{up}
 u_j\in H^0(C',\rho^*L^a),\qquad
 \sum_j u_j\rho^*\gamma^*A_j=0
\end{equation}
with some $u_j\ne0$. For \emph{any} line bundle $T$ of degree $ae+2g$ on $C$ there is a nonzero tuple $w_j$ satisfying \eqref{rel}. The cover may be inseparable.
\end{lemma}
\begin{proof}
Inside $\rho_*\rho^*L^a$ take the image $E$ of the morphism $\OO_C^r\to\rho_*\rho^*L^a$ whose columns are the $u_j$. This image is torsion-free and hence locally free on the nonsingular curve. It has rank $b\ge1$. We use the actual image, so the displayed generators generate $E$ at every point.

For any line bundle $M$ of degree $ae+1$ the inclusion and the projection formula give
\[
 H^0(C,E\otimes M^{-1})\ \subset\
 H^0(C',\rho^*(L^a\otimes M^{-1}))=0.
\]
The vanishing holds since the line bundle upstairs has negative degree. Riemann--Roch gives
\[
 0\ge\chi(E\otimes M^{-1})
 =\deg E-b(ae+g).
\]
Consequently
\[
 \chi(E\dual\otimes T)
 =-\deg E+b(ae+2g+1-g)\ge b.
\]
There exists a nonzero morphism $E\to T$. It cannot kill all the generators. Tensoring the inclusion of $E$ by $L^D$ is still injective. The projection formula identifies the relation upstairs with zero already in $E\otimes L^D$. Applying the chosen morphism gives the desired relation.
\end{proof}

One might try to take the trace of the tuple in \eqref{up}. The tuple may be entirely trace-free. Worse, the field trace of an inseparable extension can vanish identically. The choice of a map out of $E$ avoids both problems.

\begin{proposition}[Separable refinement]\label{sep}
For a separable $\rho$ the same conclusion holds with $\deg T=ae+g$.
\end{proposition}
\begin{proof}
Pass to a finite Galois closure of function fields and let $p:\widetilde C\to C$ be the corresponding map of smooth projective curves. The morphisms $\widetilde C\to C'$ over $C$ give an evaluation map
\[
 p^*\rho_*\OO_{C'}\longrightarrow\OO_{\widetilde C}^{\oplus\deg\rho}.
\]
It is an isomorphism at the generic point by separability. The source is locally free, hence the map is injective. The finite map $p$ between smooth integral curves is flat. It follows that $p^*(E\otimes L^{-a})$ injects into a trivial bundle. Its determinant admits a nonzero map to a trivial line by projecting an exterior power onto one coordinate. Taking degrees gives $\deg E\le bae$. Now use Riemann--Roch as in Lemma~\ref{descent}.
\end{proof}

\begin{corollary}\label{top}
In characteristic zero, choose $H$ as in Chapters~\ref{forms} and \ref{wronsk}. Let $\gamma$ normalize an integral curve of genus $g$ and degree $e$ in $\PP^N$. If $g\le g_0$ or $\gp/e\le\lambda$, the map
\[
 H^0(C',\rho^*L^a)^r
 \xrightarrow{\ (\rho^*\gamma^* A_j)_j\ }
 H^0(C',\rho^*L^{D+a})
\]
is injective on every finite smooth integral cover of $C$.
\end{corollary}
\begin{proof}
A kernel element descends by Lemma~\ref{descent}, contradicting Corollary~\ref{small}.
\end{proof}

The ambient curve in this statement need not be contained in $H$. This independence will be useful when we choose a general equation by counting all possible bad relations.

\section{The infinitesimal argument}

Let $S\subset\PP^N$ have twisted ideal generated by the $G_j$, and let $H$ have equation $\sum_jG_j A_j=0$. Consider a proper flat morphism $\pi:X\to B$ of finite presentation with a map $f:X\to H$. Write $\LL=f^*\OO_H(1)$. We isolate the criterion that will also be used in positive characteristic.

\begin{criterion}\label{criterion}
Let $\bar b$ be a geometric point of $B$. Assume $X_{\bar b}$ is a connected reduced proper curve and $f_{\bar b}$ is nonconstant. For each nonconstant irreducible component, normalize the component and call its induced map to projective space $\alpha:C'\to\PP^N$. Suppose
\begin{equation}\label{component}
 H^0(C',\alpha^*\OO(a))^r\longrightarrow
 H^0(C',\alpha^*\OO(d)),\qquad
 u\longmapsto \sum_j u_j\alpha^*A_j
\end{equation}
is injective. Then $f$ factors through $S$ over an open neighbourhood of $b$ in $B$.
\end{criterion}
\begin{proof}
First work over a Noetherian base and localize at $b$, with local ring $(R,\mathfrak m)$ and residue field $\kappa$. Write $I=\mathfrak m\OO_X$ after this localization. Denote the pulled back $G_j$ by $s_j$. We prove by induction that $s_j$ belongs to $I^p\LL^a$ for every $j$ and every $p\ge0$. The assertion is a sheaf inclusion, so we require no surjectivity on global sections for a restriction to a thickening.

At stage $p$ the images of the $s_j$ in the quotient sheaf are sections of
\begin{equation}\label{layer}
 I^p\LL^a/I^{p+1}\LL^a
 \simeq
 \LL_b^a\otimes_\kappa(\mathfrak m^p/\mathfrak m^{p+1})
\end{equation}
on the special fibre. This follows by flatness, tensoring the inclusions of successive ideals of $R$ into $R$. In particular when $p=0$ the quotient is the usual restriction. Multiplication by $f^*A_j$ on this layer depends only on its value on the fibre.

If some section remains nonzero, extend the residue field to the chosen geometric field. Nonvanishing survives faithful flatness. Choose a linear functional on the finite-dimensional coefficient space that preserves a nonzero entry. The resulting sections $u_j$ on the geometric fibre are not all zero and satisfy
\[
 \sum_j u_j f_{\bar b}^*A_j=0.
\]
On normalizing any moving component, \eqref{component} forces every $u_j$ to vanish there. The pullback on sections to the normalization of a reduced integral curve is injective. Thus all moving components have zero sections.

On a contracted integral component the line bundle is pulled back from one point and every section is constant in the induced trivialization. At an intersection with a component on which all sections vanish these constants must be zero. The graph of components of a connected proper curve is connected. Starting with any moving component gives vanishing everywhere, since the curve is reduced. This is the required contradiction. It proves the step from $p$ to $p+1$.

For each point $x$ of the fibre, $I_x$ lies in the maximal ideal of the Noetherian ring $\OO_{X,x}$. Krull intersection gives $s_{j,x}=0$. These stalks over the local base are also the stalks at the corresponding points of the original total space. The image ideal of $f^*\II_S$ in $\OO_X$ is coherent. Its support misses the fibre, and its image under the proper map $\pi$ is closed. Remove this closed image to obtain the asserted neighbourhood.

For an arbitrary base we may work over an affine open $\Spec R$ and write $R$ as a filtered union of finitely generated $k$-subalgebras. The family and its map descend at some finite stage. After increasing that stage the family is proper, flat and of finite presentation, by the limit results in \cite{Stacks}. The original geometric fibre is also a geometric fibre of the descended family, with the same map, using the composite of the chosen geometric point with the projection to that stage. In the Noetherian argument one can extend the residue field to this same algebraically closed field. No assertion about other fibres of the model is necessary. Pull the neighbourhood obtained there back to $B$.
\end{proof}

\section{From the criterion to stacks}

A nonconstant map from the normalization $C'$ of a component factors through the normalization $C$ of the reduced image. The factorization follows from normality and dominance. A nonconstant proper map between integral smooth projective curves is finite and surjective. Corollary~\ref{top} therefore proves the injectivity required in Criterion~\ref{criterion} under the hypotheses of Theorem~\ref{main}(iii). In fact one may also allow any image satisfying $\gp/e\le\lambda$.

For a connected nodal curve with dual graph $\Gamma$, the normalization sequence gives
\[
 g=\sum_v g(C_v^\nu)+\dim H^1(\Gamma,\QQ).
\]
A moving component in genus $g\le g_0$ thus has normalization of genus at most $g_0$. If the image has genus at least two, Riemann--Hurwitz for the finite cover bounds it by the genus of this normalization. Images of genus zero or one already meet the bound. A positive total degree ensures a moving component. Thus every family of the specified stable maps to $H$ factors locally over its base through $S$. These factorizations glue uniquely since $S\to H$ is a monomorphism.

For a fixed domain and markings the factorization is unique even after base change. Isomorphisms between maps to $H$ with these factorizations are exactly the isomorphisms between the corresponding maps to $S$. Stability agrees because a component is contracted for one target if and only if it is contracted for the other. This proves the equivalence of groupoids compatibly with pullbacks. It gives the isomorphism of stacks in Theorem~\ref{main}(ii), in the usual sense of a fully faithful and essentially surjective morphism. We use the moduli conventions of \cite{BehrendManin,FP}.

\section{Moving the generators in families}\label{moving}

The preceding argument has a relative version. Suppose $S_B$ in $\PP^N_B$ has twisted ideal generated locally on $B$ by $G_j$ of degree $a$ in the projective variables. Let $A_j$ have degree $D$ there and let the equation of $H_B$ be $\sum G_j A_j$. The sections may have additional twists from the base, provided the products have a common twist. Trivialize the base twists locally. Assume \eqref{component} on the chosen fibre. Then the same proof gives factorization through $S_B$.

Indeed \eqref{layer} uses the pulled-back generators themselves, including all their dependence on the base. No assertion about the ideal of the geometric fibre commuting with formation of global sections is needed. In approximation one descends the finite lists of forms and their identity with the equation. In particular no flatness assumption on $S_B$ is used. This observation will permit jumps in the dimension of the schemes prescribed in a family.

\begin{example}[A nonreduced parameter]\label{dualex}
Let $W=\Spec k[\epsilon]/(\epsilon^2)$ in $\PP^1$ and let $S=W\times\PP^1$ with the Segre polarization. On the eventual hypersurface the degree-one unmarked genus-zero problem is itself $W$. To see why reduction of the test curve over the \emph{base} would lose information, a map from a family of lines over $\Spec k[t]/(t^2)$ can take $\epsilon$ to any multiple of $t$. All choices coincide on the only geometric fibre. Criterion~\ref{criterion} rules out additional normal parameters while retaining this one. The product calculation establishing the claim appears in Chapter~\ref{bundles}.
\end{example}

\chapter{The analytic estimate}\label{analytic}

Work over $\CC$. The field used for reconstruction will be the field of meromorphic functions on the plane. Linear dependence of entire functions, in contrast, will always be taken over $\CC$. This distinction makes it possible to use fixed hyperplanes in a different projective space for each circuit.

\section{Growth conventions}

For a holomorphic curve $f:\CC\to\PP^N$ write $x=(x_0,\ldots,x_N)$ for a lift by entire functions without common zeros. Such a lift is obtained by clearing the poles of the affine coordinate ratios with an entire function whose zero divisor is the coordinatewise maximum of their pole divisors. Set
\[
 T_f(R)=\frac1{2\pi}\int_0^{2\pi}\log\|x(Re^{i\theta})\|\,d\theta
        -\log\|x(0)\|.
\]
The norm can be taken to be Euclidean. A change between fixed norms costs $O(1)$, and a change of reduced lift costs zero by the mean value property. For meromorphic $u$ use the characteristic of $[u:1]$.

For a nonzero entire function $v$, let $N_v(R)$ count its zeros with weight $\log(R/|z|)$ for $0<|z|\le R$, counting a zero at $0$ with weight $\log R$. Use the superscript $[b]$ to truncate the multiplicity at $b$ before applying the weight. Work with $R\ge1$. If $v=z^\ell v_0$ at the origin with $v_0(0)\ne0$, Jensen's formula gives
\[
 N_v(R)=\frac1{2\pi}\int_0^{2\pi}\log|v(Re^{i\theta})|\,d\theta
          -\log|v_0(0)|.
\]
These conventions handle dependent tuples having common zeros at the chosen origin.

\begin{lemma}\label{analyticfun}
Let $x^{(i)}$ be reduced lifts of finitely many curves $f_i$. Let $Q$ be a tuple of multihomogeneous forms of degrees $d_i$ in their respective blocks, whose evaluation is not identically zero. Its projectivization extends over the common zeros to a curve $q$, and
\[
 T_q\le\sum_i d_iT_{f_i}+O(1).
\]
The full zero count of any individual nonzero entry before division satisfies the same upper bound.
\end{lemma}
\begin{proof}
Divide by an entire function $v$ whose divisor is the pointwise minimum of the zero divisors of the nonzero entries. Its existence follows from the Weierstrass product theorem. The quotient is a reduced lift. The norm bound for the tuple before division is $C\prod_i\|x^{(i)}\|^{d_i}$. Upon integrating logarithms, the subtracted term from $v$ equals $N_v(R)+O(1)$ and is bounded below. For a single entry use Jensen's formula directly.
\end{proof}

For instance $T_{uv}\le T_u+T_v+O(1)$ and $T_{u^D}=D T_u+O(1)$ for fixed $D$. The second assertion follows in both directions from the maximum norm on two coordinates, since taking powers creates no common zeros. A rational function has characteristic $O(\log R)$. Conversely, for a transcendental holomorphic curve,
\begin{equation}\label{growth}
 \lim_{R\to\infty}T_f(R)/\log R=+\infty.
\end{equation}
Indeed the circular mean of the subharmonic function $\log\|x\|$ is convex in $\log R$. Failure of the limit would therefore give $O(\log R)$ growth. Each affine coordinate ratio would have that growth by Lemma~\ref{analyticfun}. Its poles would be finite in number with multiplicities, by bounding the counting function from below with any finite subcollection and letting $R$ tend to infinity. Clear these poles with a polynomial. The resulting entire function $u$ still has characteristic $O(\log R)$. The Poisson bound on the disk of radius $2R$ gives
\[
 \max_{|z|\le R}\log^+|u(z)|\le
 3\frac1{2\pi}\int_0^{2\pi}\log^+|u(2Re^{i\theta})|\,d\theta
 =O(\log R).
\]
Cauchy's estimates show that $u$ is a polynomial. Rational coordinate ratios give a map extending over $\infty$, as required.

\section{A relation with moving coefficients}

Use the coefficient matrix and the forms of Chapter~\ref{forms}. Take a holomorphic curve $w:\CC\to\PP^{r-1}$ with reduced lift $y$. In this chapter write $A_j(x)$ for the coefficient of $G_j$ evaluated on $x$. We allow
\begin{equation}\label{analrelation}
 \sum_j y_j A_j(x)=0.
\end{equation}
The characteristic of $w$ measures the cost of an analytic relation. The next estimate does not require that $w$ be induced by forms on projective space.

\begin{proposition}\label{analbound}
If $f$ is transcendental and \eqref{analrelation} holds, then outside a set of radii of finite measure,
\[
 D T_f\le N\big[m^2 T_f+(m^2+1)T_w\big]+o(T_f+T_w).
\]
In particular if $T_w\le cT_f+o(T_f)$ there, then $D\le N[m^2+(m^2+1)c]$.
\end{proposition}
\begin{proof}
Put $b_i=\sum_j c_{ij}y_j$ and $z_i=b_i L_i(x)^D$. Apply Lemma~\ref{pairs} at the meromorphic generic point. It gives a forest of $2N-1$ edges on the surviving indices. Choose for each edge one minimal constant dependence containing its ends. Such a dependence has the form
\[
 \sum_{i\in I}\alpha_i z_i=0,\qquad \alpha_i\in\CC^*,\quad |I|=s.
\]
For $s=2$ the ratio of the two terms is constant.

For $s\ge3$, divide out the common divisor of the tuple $(\alpha_i z_i)_{i\in I}$. This gives a holomorphic curve $p$ in the projective hyperplane $\sum X_i=0$ of dimension $s-2$. The relation space has dimension one, since two independent relations could be combined to cancel one entry. Thus $p$ is linearly nondegenerate in this hyperplane. The $s$ coordinate cuts are in general position there. Setting any $s-1$ coordinates to zero forces the last one to vanish. Also
\[
 T_p\le DT_f+T_w+O(1).
\]

Here we use Cartan's second main theorem \cite{Cartan,Quang}. For $q$ hyperplanes in general position in $\PP^n$ and a linearly nondegenerate transcendental curve $p$, it gives
\[
 (q-n-1)T_p\le\sum_{\nu=1}^q N^{[n]}_{H_\nu(p)}
                   +o(T_p)
\]
outside a set of finite measure. Equivalently the customary logarithmic error bound $O(\log^+T_p+\log R)$ suffices by \eqref{growth}. Here $q-n-1=1$. After division the support of the $i$th coordinate divisor lies in the union of the zero divisors of $b_i$ and $L_i(x)$. At each such point the weight in the truncated count is at most $s-2$ times the weight for a simple zero. Consequently
\begin{align*}
 T_p&\le (s-2)\sum_{i\in I}\big[N_{b_i}+N_{L_i(x)}\big]
             +o(T_f+T_w)\\
 &\le s(s-2)(T_w+T_f)+o(T_f+T_w).
\end{align*}
If $p$ is rational, $T_p=O(\log R)=o(T_f)$ already suffices. In particular no transcendence of a particular projection is being assumed.

For either endpoint pair $i,j$ of an edge, use
\[
 (L_i(x)/L_j(x))^D=(z_i/z_j)(b_j/b_i).
\]
The first factor costs at most $T_p+O(1)$ for $s\ge3$, and $O(1)$ for $s=2$. The second costs at most $T_w+O(1)$ even if the two entries have common zeros. It follows that
\[
 D T_{L_i(x)/L_j(x)}
 \le m^2 T_f+(m^2+1)T_w+o(T_f+T_w).
\]
By Lemma~\ref{recover}, $N$ of the rows over the meromorphic function field recover $f$. Their signed minors are multihomogeneous, of degree one in each of the corresponding pairs. They may all vanish at particular arguments. Lemma~\ref{analyticfun} accounts for exactly this possibility and bounds $T_f$ by the sum of the $N$ characteristics plus a constant. There are finitely many exceptional sets in this proof. Their union leaves arbitrarily large radii. Summing and taking limits gives both assertions.
\end{proof}

\section{Application to the hypersurface}

Suppose some $G_j(x)$ is nonzero for a nonconstant $f$ with values in $H$. A rational map would extend over infinity by projectivity and have rational image by Riemann--Hurwitz. This contradicts Theorem~\ref{main}(i). For a transcendental map take the projectivization of the $G_j(x)$ for $w$. The equation gives \eqref{analrelation} after division and $T_w\le aT_f+O(1)$. We obtain
\[
 D\le N[m^2(a+1)+a],
\]
contrary to \eqref{largeD}. Every generator thus vanishes on the lift. This is analytic factorization through the closed subspace $S$, and proves Theorem~\ref{main}(iv). A reduced analytic source sees only the reduction. The infinitesimal assertion in Theorem~\ref{main}(ii) required a separate argument.

\begin{corollary}\label{sweep}
Over $\CC$, the unions of the images of all nonconstant entire curves in $H$ and in $S$ agree. The same holds for their Zariski and analytic-topological closures. The compact reduced space $S_{\red}$ is Brody hyperbolic if and only if $H$ is. Algebraic hyperbolicity for the given polarizations is also equivalent.
\end{corollary}
\begin{proof}
The inclusion carries each curve in one direction and the theorem gives the reverse inclusion. Closedness gives the assertions about closures. Brody hyperbolicity here means absence of nonconstant entire curves. For algebraic hyperbolicity use the condition $2g(C)-2\ge \eta\deg f^*\OO(1)$ for all nonconstant maps from smooth projective curves, for some uniform $\eta>0$. A bound on $H$ restricts to $S$. Conversely take the minimum of the bound on $S$ and the positive constant of Corollary~\ref{sourceg}.
\end{proof}

\begin{corollary}
Every nonconstant holomorphic map into $H$ from $\CC^t$, a connected complex Lie group, or a connected complex manifold covered by $\CC^t$, takes values in $S$.
\end{corollary}
\begin{proof}
On $\CC^t$, connect any given point to a point where the image is different by an affine line. The covering case follows by composition. On a Lie group, through a point mapping to the complement of $S$, every translate of a complex one-parameter subgroup must have constant image. These one-parameter subgroups generate a neighbourhood of the identity by the exponential chart. The map is locally constant there and hence constant throughout the connected group.
\end{proof}

In particular, an abelian variety mapping nontrivially to $H$ has image in $S$. For $S=W\times\PP^1$ every point of the reduction belongs to a nonconstant entire image, by varying the second coordinate. The swept set is then precisely the prescribed support. The analogous statement for the zero set of the Kobayashi pseudodistance would require control of disk chains of very small length. Chapter~\ref{walk} exhibits the importance of this distinction.

\chapter{Mapping spaces and normal bundles}\label{bundles}

\section{A product calculation}

We first give a version of the calculation from Example~\ref{dualex} that keeps both markings and covers. Let $W$ be a projective $k$-scheme, $V$ a projective $k$-scheme, and embed $S=W\times V$ by the external product of very ample bundles. Take $H$ as in Theorem~\ref{main} for this embedding. All assertions in this chapter are in characteristic zero.

\begin{lemma}\label{constproj}
Let $\pi:C\to B$ be a proper flat finitely presented family of connected nodal curves with geometrically connected fibres. A morphism $u:C\to W$ constant on each geometric fibre factors uniquely through $B$. This holds for arbitrary schemes $B$.
\end{lemma}
\begin{proof}
The natural map $\OO_B\to\pi_*\OO_C$ is an isomorphism universally. Here are details relevant to nilpotents. Locally the derived pushforward of the structure sheaf is represented by a complex of finite free modules in degrees zero and one, compatible with arbitrary base change. This follows by proper flat cohomology and base change, or by finite presentation and approximation followed by the perfect complex description \cite{Stacks}. The unit section is a cycle and on the residue field generates the one-dimensional kernel, by geometric connectedness and reducedness. Split it off from the degree-zero free module locally. The remaining differential has full column rank modulo the maximal ideal. A maximal minor is a unit on a neighbourhood, so the remaining differential is split injective there, universally. This gives the assertion without inferring local freeness merely from constant dimensions on field fibres.

Choose an affine neighbourhood of the single image point over a base point. Properness permits shrinking about that base point until the map lands in this affine. Then the assertion follows on rings from the isomorphism just proved. Uniqueness follows also by faithfully flat descent and gives gluing.
\end{proof}

\begin{proposition}\label{product}
Suppose that $W_{\red}$ contains no geometric integral curve of geometric genus at most $g_0$. For $0\le g\le g_0$ and $e>0$ there are natural isomorphisms
\[
 \MM_{g,n}(H,e)\simeq W\times\MM_{g,n}(V,e).
\]
Under these isomorphisms evaluation at a marking is the product of the projection to $W$ and evaluation for $V$, followed by inclusion into $H$.
\end{proposition}
\begin{proof}
Theorem~\ref{main} first reduces the problem to $S$. On each geometric component the first projection is constant by normalization and Riemann--Hurwitz. Connectedness makes the value independent of the component. Lemma~\ref{constproj} gives a unique base morphism to $W$. The first factor contributes zero to the relative degree on every fibre. A component is contracted precisely when its second projection is contracted, and the automorphisms are exactly those of the map to $V$. Conversely, from a base point of $W$ in the functorial sense and a family of stable maps to $V$ form the product map. Both operations commute with base change, with forgetting markings followed by stabilization, and with evaluation.
\end{proof}

For $V=\PP^1$ the formula in genus zero only needs absence of rational curves on $W_{\red}$. The stack $\MM_{0,0}(\PP^1,1)$ is a point. A degree-one map has just one moving component and a tree of contracted components would have an unstable leaf. Each geometric map is thus an isomorphism. In families the proper map to the trivial projective line over the base is quasi-finite and hence finite. The unit on its direct image is an isomorphism fibrewise and hence locally by Nakayama and flatness over the base (or the fibrewise isomorphism criterion). Automorphisms over the target are trivial. This proves Example~\ref{dualex}.

The evaluation statement can detect nilpotents even in positive degree. With $V=\PP^1$, two prescribed evaluations in $S$ force equality of their $W$-coordinates as morphisms of test schemes. The condition is the pullback of the scheme-theoretic diagonal of $W$. Distinct lifts of the same point of $W_{\red}$ need not lie on that diagonal.

\section{Covers in arbitrary genus}

For ruling lines we can remove the restriction on the genus by selecting the relevant union of components. We recall why the condition of factoring through a closed target is closed on a family of stable maps. Locally in a projective family, take generators of the target ideal after a twist and pull them back. Multiply each by the sections of a sufficiently high relatively very ample power on the source. We can choose the power so its sections generate it and both the power and its tensor product with the pulled-back twist have locally free pushforwards commuting with base change. This follows from relative Serre vanishing and flatness. The resulting multiplication maps of vector bundles vanish precisely when the generators vanish, also after arbitrary base change. Their entries cut out a closed subscheme. This argument works locally on the stack, since the universal stable domain is projective locally on the base, and descends by uniqueness.

\begin{proposition}\label{allcovers}
For any projective $W$, take $V=\PP^1$. For every $g,n$ and $e>0$ the morphism
\[
 W\times\MM_{g,n}(\PP^1,e)\longrightarrow\MM_{g,n}(H,e)
\]
is an open and closed immersion.
\end{proposition}
\begin{proof}
Inside the closed substack for $S$ the image is specified by vanishing of the degree against the polarization of $W$. That degree is locally constant by flatness and Euler characteristics. Its vanishing forces each component to have constant first projection because the polarization is ample. Lemma~\ref{constproj} identifies this substack including its scheme structure. At each of its points all moving images are lines. Theorem~\ref{main}(iii) gives a neighbourhood in the ambient stack over which the map factors through $S$, as may be checked on any scheme chart. Shrinking to degree zero on $W$ gives openness.
\end{proof}

This describes actual components in arbitrarily high genus even if $W$ is full of rational curves. The other components in high genus may have very different geometry.

\section{Slopes of the relation bundle}

Let $\gamma:C\to\PP^N$ be a nonconstant map from a smooth projective geometric curve of genus $g$, $L=\gamma^*\OO(1)$, $e=\deg L$. Write
\[
 \KK_\gamma=\ker\big(\OO_C^{\,r}\xrightarrow{(\gamma^*A_j)} L^D\big),
 \qquad
 \rho_\gamma=\frac{(D/N-m^2)e-m^2\gp}{m^2+1}.
\]
This kernel is locally free by torsion freeness on a smooth curve. For a nonzero bundle $E$ put $\mu(E)=\deg(E)/\rk(E)$. The next estimate controls all subbundles together. It follows from the same test by relations that gave the assertion on stacks.

\begin{proposition}\label{maxslope}
Every nonzero locally free subsheaf $E\subset\KK_\gamma$ satisfies
\[
 \mu(E)\le g-\rho_\gamma.
\]
If $S$ is smooth of pure dimension and $\gamma$ takes values in $S$, every nonzero locally free subsheaf $J\subset\gamma^*N_{S/H}$ satisfies
\[
 \mu(J)\le ae+g-\rho_\gamma.
\]
In the range of Corollary~\ref{top} on the normalized image this last bound, applied on that normalization, is strictly negative.
\end{proposition}
\begin{proof}
Choose the least integer $M>g-1-\mu(E)$ and any line bundle $T$ of degree $M$. Riemann--Roch gives $\chi(E\otimes T)>0$. A nonzero section gives a relation, so \eqref{lowM} yields $\rho_\gamma\le M\le g-\mu(E)$.

For the second assertion the generators give a surjection
\[
 \OO_S(-a)^r\longrightarrow\II_S/\II_S^2
\]
for $S$ in $\PP^N$. Dualizing gives a subbundle inclusion of $N_{S/\PP^N}$ into $\OO_S(a)^r$. The normal map to $\OO_S(d)$ is obtained by applying the row $(A_j)$, because differentiating $\sum G_j A_j$ along $S$ kills every term involving $G_j\,dA_j$. Its kernel on $N_{S/\PP^N}$ is $N_{S/H}$ by the exact normal sequence for smooth embeddings. These sequences remain exact after pullback. Thus $J\otimes L^{-a}$ maps injectively to $\KK_\gamma$. The first assertion applies. In the indicated range the strict numerical estimate in the proof of the small-degree exclusion gives $\rho_\gamma>ae+2g$.
\end{proof}

For a normalized rational curve in $S$, the splitting theorem for bundles on $\PP^1$ therefore bounds every summand degree above by
\[
 -e\left(\frac{D/N-m^2}{m^2+1}-a\right).
\]
The expression in parentheses can be made as large as desired uniformly over all rational curves. For a cover of such a curve, pulling back each line summand multiplies its degree by the covering degree. For curves of higher genus the vanishing needed below follows directly from descent, without a semistability theorem.

\section{The obstruction contribution}

Let $S$ be smooth of pure codimension $h$ in $H$. Let $f:C\to S$ be a geometric stable map of positive degree with each moving image satisfying the hypothesis of Theorem~\ref{main}(iii). Then
\begin{equation}\label{normalvan}
 H^0(C,f^*N_{S/H})=0 .
\end{equation}
Indeed a section gives a tuple of sections of $f^*\OO(a)$ in the kernel of the row $(f^*A_j)$. On each moving component this tuple vanishes by Corollary~\ref{top} on its normalization. On each contracted component it is constant. Propagation along the graph of components finishes the proof.

For a fixed domain, the cohomology sequence of the tangent bundles now gives
\begin{align*}
 H^0(C,f^*T_S)&\simeq H^0(C,f^*T_H),\\
 0\longrightarrow H^1(C,f^*T_S)&\longrightarrow H^1(C,f^*T_H)
       \longrightarrow H^1(C,f^*N_{S/H})\longrightarrow0 .
\end{align*}
Here $H^2$ vanishes since $C$ is a curve. For a family with this hypothesis at every fibre, $R^1\pi_* f^*N_{S/H}$ is locally free and compatible with arbitrary base changes. In the two-term free complex of Lemma~\ref{constproj} for this bundle the entire first differential is fibrewise injective, so locally it is split injective. Riemann--Roch on the components and the normalization sequence give the rank
\begin{equation}\label{obrank}
 h(g-1)-\deg f^*\det N_{S/H}
 =h(g-1)+(d-N-1)e-\deg f^*K_S .
\end{equation}
We used $\det N_{S/H}=K_S\otimes K_H^{-1}|_S$. All these calculations are relative to the same family of domains.

\begin{example}
For $S$ a single line, $h=N-2$ and $\deg f^*K_S=-2e$. Thus \eqref{obrank} becomes
\[
 (N-2)(g-1)+(d-N+1)e .
\]
In degree one and genus zero this is $d-2N+3$. One can check the sign without adjunction. The normal sequence on the line has middle term $\OO(1)^{N-1}$ and quotient $\OO(d)$, giving kernel of degree $N-1-d$. Its sections vanish and its Euler characteristic is $2N-3-d$. Even the isolated reduced degree-one map may therefore have a large obstruction space in the ambient stable map theory.
\end{example}

\section{Testing a higher-dimensional source}

The same infinitesimal argument has a useful consequence for maps whose domains need not be curves. The required covering hypothesis concerns the special fibre of the family. No extension of the test curves to nearby fibres is necessary.

\begin{proposition}\label{slicecriterion}
Let $X\to B$ be proper, flat and finitely presented with a morphism $u:X\to H$. Suppose a geometric fibre $X_b$ is reduced and contains a dense union of images of morphisms $v:C\to X_b$ from smooth integral projective curves such that $u_bv$ is nonconstant with image of geometric genus at most $g_0$. Then $u$ factors through $S$ over a neighbourhood of the given base point.
\end{proposition}
\begin{proof}
Restrict the sections in the proof of Criterion~\ref{criterion} to every such $C$. At the initial step these are the generators, and in later layers they are the coefficients of the pulled-back generators in the graded pieces of the base ideal. They vanish by the same relation on the normalization of the image and descent to arbitrary covers. A section of an invertible sheaf on a reduced scheme vanishing along a dense union is zero. This gives the induction on the whole fibre. Krull intersection, properness and approximation apply in every relative dimension.
\end{proof}

For instance take a fixed smooth projective integral $X$ of dimension $t\ge2$ with very ample bundle $B_X$. Through a general point take a smooth integral complete intersection of $t-1$ members of $|B_X|$. Equivalently, vary a general tuple and use density of the universal family. The genus of these curves is
\[
 1+\tfrac12(K_X+(t-1)B_X)\cdot B_X^{t-1}.
\]
Every nonconstant map $u:X\to H$ has positive degree on them, since a general hyperplane cutting the positive-dimensional image pulls back to a nonzero effective divisor and intersects $B_X^{t-1}$ positively. Taking $g_0$ at least this genus yields equality of the nonconstant mapping functors from $X$ to $S$ and to $H$, including all base schemes. Nonconstancy on fibres is specified by positivity of this locally constant degree. This conclusion uses no bound on the graph degree of $u$.

\section{A larger simultaneous range in characteristic zero}\label{numerical}

One can use the separable descent bound to give a region of pairs of image invariants for the very same equation. Put
\[
 A'=m^2(a+2)+a+1,\qquad B'=2m^2+1,\qquad
 \sigma=\frac{D-NA'}{NB'} .
\]
Under \eqref{largeD} we have $\sigma>0$. The following statement includes images whose genus grows quadratically in their degree when the degree itself is small compared with $D$.

\begin{proposition}\label{jointdegree}
For the equation in Theorem~\ref{main}, the neighbourhood conclusion in part (iii) holds if for each moving component the genus $g$ and degree $e$ of its reduced image satisfy
\[
 \frac{\max(g-1,0)}{e}<\sigma .
\]
In particular it holds if each such image separately satisfies at least one of
\[
 g\le g_0,\qquad e<3+2\sigma.
\]
For every total degree $0<b<3+2\sigma$ the isomorphism in part (ii) therefore holds for \emph{all} genera and all numbers of markings, simultaneously with the unbounded-degree assertion for $g\le g_0$.
\end{proposition}
\begin{proof}
By Proposition~\ref{sep}, a forbidden relation upstairs gives one downstairs of degree $M=ae+g$. Since $M\le(a+1)e+\gp$, Proposition~\ref{relest} yields
\[
 (D-NA')e\le NB'\gp .
\]
The strict reverse inequality gives the required injectivity for Criterion~\ref{criterion}. By \eqref{largeD} we have $\sigma>g_0-1$. To see the degree assertion, use the elementary estimate
\begin{equation}\label{planebound}
 g\le (e-1)(e-2)/2.
\end{equation}
For $e\ge3$ this gives $\gp/e\le(e-3)/2$, and for $e=1,2$ one has $\gp=0$.

For completeness, choose a nonconstant coordinate ratio $t$ of the curve in an affine chart. Its function field is finite separable over the field generated by $t$. A general scalar linear combination $z$ of the coordinate ratios separates the finitely many distinct embeddings over that field, since the full set of ratios generates the function field. Thus $t,z$ give a birational plane model. The three linear sections defining it can have base points on the normalization, but removing their common divisor only decreases the degree. The plane image has degree $e'\le e$. Its arithmetic genus is $(e'-1)(e'-2)/2$ by the hypersurface sequence in the plane. Normalization subtracts the length of the normalization quotient $\nu_*\OO_{C}/\OO_{Y'}$ from the arithmetic genus, proving \eqref{planebound}. For a stable map every moving image has degree at most the total degree. This proves the final assertion.
\end{proof}

\begin{example}[A numerical choice for a line]\label{lineconstants}
Put $S=\PP^1$ in $\PP^5$ as a coordinate line. Take the four linear normal coordinates for the $G_j$, so $a=1$, $r=4$. Choose $m=31$, $g_0=2$ and $\lambda=1$. Then
\[
 A=3847,\qquad B=2885,\qquad 5(A+B)=33660 .
\]
Take $D=33661$ and $d=33662$. The count $m=31$ permits a matrix with every four rows independent, for example the rows $(1,t_i,t_i^2,t_i^3)$ at distinct scalars. In choosing the hypersurface we intersect this open rank condition with the smoothness open. Arbitrary Vandermonde choices alone have not been asserted to imply smoothness.

For the separable bound $A'=2885$ and $B'=1923$, whence
\[
 \sigma=\frac{19236}{9615}>2 .
\]
Consequently degree seven is in the all-genus range. For example, a component with image of degree seven and genus fifteen would have slope $14/7=2$, just within the excluded range, even if its covering degree were arbitrarily large. In this example every image meeting the bound must be the prescribed line. On the line itself every summand of the normal bundle has degree at most
\[
 \left\lfloor 1-\frac{33661/5-961}{962}\right\rfloor=-5
\]
by Proposition~\ref{maxslope}. The example gives sufficient numbers, with no minimality claim.
\end{example}

\section{Rational maps and field extensions}\label{rationalmaps}

There is an unconditional way to compare point sets over extension fields, modulo the constant points of the hypersurface. It uses the section curves of a model of the field. This clarifies which additional points the height argument of Chapter~\ref{heights} will have to remove.

\begin{proposition}\label{extensionpoint}
Let $M/k$ be smooth projective and geometrically integral of positive dimension in characteristic zero. Fix a very ample bundle and let $g_M$ be the geometric genus of a general complete intersection curve section, taking $M$ itself in dimension one. For $H$ in Theorem~\ref{main} with $g_0\ge g_M$, one has
\[
 H(k(M))=S(k(M))\cup H(k)
\]
inside $H(k(M))$. For any field extension $k'/k$ the same statement holds for the model $M_{k'}$ over $k'$.
\end{proposition}
\begin{proof}
A point gives a rational map $M\dashrightarrow H$. If it is geometrically constant, the point is defined over $k$ since $k$ is algebraically closed in $k(M)$. Otherwise suppose its generic point is outside $S$. Base change to the algebraic closure. We will find a smooth complete intersection curve on which the map is nonconstant and meets the complement of $S$.

On an open $U$ where the map is regular and takes values outside $S$, choose a nonconstant affine coordinate ratio of the map, shrinking to make the ratio regular. Its image contains an open of the affine line. For two distinct general values take closures of nonempty fibre divisors in $M$. These effective divisors have positive intersection with the appropriate power of the polarization. Their boundaries outside $U$ have codimension at least two in $M$. A general complete intersection curve avoids those boundaries and meets both divisors by positivity. It is smooth and integral by Bertini. The assertion in dimension one uses the whole curve and needs no slicing. The rational map on the curve extends by properness, and assumes both distinct values in $U$. Theorem~\ref{main}(i) and Riemann--Hurwitz exclude it.

The polarization and its sectional genus persist under base change. Applying the same proof over $k'$ proves the final assertion.
\end{proof}

In particular a single $H$ can serve a finite list of such models by taking the largest sectional genus. For a rational function field in arbitrarily many variables one can use projective spaces with the standard embeddings, so the same $g_0=1$ works for all of them. The constant points outside $S$ really do have to be retained in this equality. Over an algebraically closed field a proper closed subset of $H$ always misses some constant points.

\section{Rulings and the space of lines}

For arbitrary projective $W$ choose a very ample bundle $B_W$ and use $B_W^{\otimes2}\boxtimes\OO_{\PP^1}(1)$ on $W\times\PP^1$. For a map of degree one from a genus-zero nodal curve the two projection degrees against the original bundles satisfy $2e_W+e_1=1$. Thus $e_W=0$ and $e_1=1$ even if $W$ itself has many lines. The proof of Proposition~\ref{allcovers} gives
\[
 F_1(H)\ \simeq\ \MM_{0,0}(H,1)\ \simeq\ W
\]
as schemes. For the first identification a family of lines gives the universal degree-one map. Conversely, the relative hyperplane bundle on a degree-one domain has two generating sections locally forming a basis of its pushforward. The ambient linear forms surject onto this rank-two bundle fibrewise and hence locally, giving the Grassmannian map. The universal family of lines so obtained is fibrewise isomorphic to the domain by the degree-one argument above, hence isomorphic in families.

This recovers the lines conclusion in \cite{GanzLines} in our range of ambient dimensions. For this polarization every higher ruling-cover stack of Proposition~\ref{allcovers} is retained at the same time. If $W$ contains rational curves, other components really can occur. For instance with $W=\PP^1$ and $B_W=\OO(1)$ the horizontal slices of the product give degree-two curves of bidegree $(1,0)$, while double covers of the ruling lines have bidegree $(0,2)$. The total degree cannot distinguish them.

For comparison the bound in Yu's preprint \cite{Yu} for an integral family of lines of dimension $t$ sweeping a variety of dimension $y$ on a smooth complex hypersurface is $t\le\max(2y-d-1,N-3)$. In this example an integral component of $W_{\red}$ of dimension $t$ sweeps a product of dimension $t+1$. The ambient enlargement has $N-q>\dim S$ and $q\ge\dim S$, so $t\le N-3$ already. Our conclusion concerns the scheme structure and the simultaneous behaviour in higher degrees. It does not require the preprint bound.

\chapter{Bounded Hilbert polynomials}\label{hilbert}

The relation estimate also applies to a different moduli problem. We can test closed subschemes in a bounded family even when the subschemes themselves have nilpotents. In this chapter the field has characteristic zero. The degree threshold here is existential.

\section{What must be excluded}

A finite-type scheme over a field has a zero-dimensional associated point if its structure sheaf has a nonzero subsheaf supported on a finite set. The condition concerns embedded points as well as isolated components. Call a geometric fibre \emph{admissible in this chapter} if it has no zero-dimensional associated point. Positive-dimensional pure schemes satisfy the condition. Components of different positive dimensions are permitted.

\begin{theorem}\label{hilbertbound}
Fix the data of Theorem~\ref{main} and a finite list of Hilbert polynomials for subschemes of $\PP^N$. The same construction, for all sufficiently large $D$, has the following additional property. Let $Z\subset H\times B$ be a flat finitely presented family of closed subschemes. If a geometric fibre is admissible and has one of the listed polynomials, then over an open neighbourhood of that point
\[
 Z\ \subset\ S\times B
\]
scheme-theoretically. Consequently for each listed polynomial the Hilbert functors of $S$ and $H$ agree on families with all geometric fibres admissible.
\end{theorem}

The finite list here has a different role from the unbounded degrees in Theorem~\ref{main}. We will bound the complexity of witnesses to a relation by finite-type arguments. This permits test sections supported entirely in the nilpotent structure of a subscheme.

\begin{example}\label{embedded}
Take $S$ to be a line in $H$ and let $p$ be a point on it over the algebraic closure. In the smooth hypersurface of dimension at least two choose a tangent vector at $p$ transverse to the line. It defines a length-two curvilinear subscheme $\xi$ through $p$ meeting $S$ in the reduced point. The scheme-theoretic union $Z=S\cup\xi$ has Hilbert polynomial $t+2$ by the exact sequence for a union. Its support is $S$ but it is not contained in $S$ scheme-theoretically. The kernel of $\OO_Z\to\OO_S$ has length one. Thus even a fixed polynomial and connected support do not suffice if embedded points are allowed.
\end{example}

\section{A test for a tuple on a single scheme}

Fix now a projective scheme $Z\subset\PP^N$ over an algebraically closed field and sections $u_j\in H^0(Z,\OO_Z(a))$. Write $\mathcal J$ for the coherent subsheaf of $\OO_Z(a)$ generated by the tuple. Suppose its support has a component $Y$ of positive dimension, taken with the reduced structure. On the generic point of $Y$ the restriction $\mathcal J\otimes\OO_Y$ is nonzero by Nakayama's lemma. In particular, although the composite
\[
 \mathcal J\otimes\OO_Y\longrightarrow \OO_Y(a)
\]
may be zero, we can choose another test.

\begin{lemma}\label{tupletest}
There is a smooth projective integral curve $C$ with nonconstant map $\gamma:C\to Z$ and an integer $c\ge0$, together with a homomorphism
\[
 \gamma^*\mathcal J\longrightarrow\gamma^*\OO_Z(c),
\]
such that the resulting sections $w_j$ are not all zero. For every $D$ and every tuple of degree-$D$ forms $A_j$, a relation $\sum u_j A_j=0$ on $Z$ implies
\[
 \sum_j w_j\gamma^* A_j=0
\]
on $C$.
\end{lemma}
\begin{proof}
The dual of $\mathcal J\otimes\OO_Y$ has positive generic rank on $Y$. Twist that dual by $\OO_Y(c)$ for $c$ large enough for global generation. A section nonzero at the generic point gives a map $\mathcal J\otimes\OO_Y\to\OO_Y(c)$ nonzero on some generator. Choose an integral curve in $Y$ meeting this nonvanishing locus, for instance by intersecting with general hyperplanes and taking a component meeting it. For dimension one take $Y$ itself. Pass to the normalization of that curve and pull back. The relation already holds in $\mathcal J(D)$ because this sheaf injects into $\OO_Z(a+D)$. Applying the chosen homomorphism after pullback proves the last claim. No injectivity after tensoring with $\OO_Y$ is required.
\end{proof}

For an admissible $Z$ and a nonzero tuple, the support hypothesis is automatic. Indeed $\mathcal J$ is a nonzero subsheaf of an invertible sheaf, and so cannot have finite support. The lemma works for some inadmissible schemes and tuples as well.

\section{Uniformity of the tests}

We record the boundedness argument with its quantifiers. The family of tuples below does not include the $A_j$. This independence is what permits a subsequent increase of their degree.

\begin{lemma}\label{boundedtest}
For fixed $N,a,r$ and finitely many Hilbert polynomials there is a constant $M_0$ such that for any geometric $Z$ with one of these polynomials and any $r$-tuple as in Lemma~\ref{tupletest} whose generated sheaf has positive-dimensional support, one can arrange
\[
 c,\quad \deg\gamma^*\OO_Z(1),\quad g(C)\ \le M_0.
\]
This also holds over arbitrary algebraically closed extensions of the ground field.
\end{lemma}
\begin{proof}
Take the disjoint union of the corresponding projective Hilbert schemes and the universal families \cite{Hilb,Stacks}. On a finite stratification of the reduced parameter space the spaces of sections of $\OO_Z(a)$ are the fibres of vector bundles, with formation commuting with base change on each stratum. To see this, work on a dense open of each integral component, use the complex computing cohomology in the flat projective family and restrict to where the differentials have constant rank. Over a reduced locus the higher minors vanish, giving the required local splittings. Repeat on the closed complement by Noetherian induction. Passing to reduced strata here is legitimate since only field-valued tuples are to be bounded.

The total spaces of the resulting $r$-fold sums carry universal tuples. On each, take the image sheaf of the universal evaluation into the indicated twist. Stratify again so that the cokernel is flat over each stratum, forming the image anew on restriction. This is possible by generic flatness and Noetherian induction. The images then commute with passage to geometric fibres. They are flat over the strata by the exact sequence, since the target and cokernel are flat. In a projective family the Hilbert polynomial of the image is consequently locally constant, so we may restrict to the finitely many strata on which its support has positive dimension.

Consider one integral stratum $T$. Apply Lemma~\ref{tupletest} at a geometric generic point. The curve, its map and the homomorphism descend to a finite extension of the function field since all the data are finitely presented and the geometric generic field may be taken algebraic. After shrinking $T$, use a finite surjective integral cover $T'\to T$ with this function field, obtained by normalizing an affine open in the extension. Spread the curve with a projective embedding, its map to the universal family and the sheaf homomorphism over a dense open of $T'$. For the last step one can use finite presentations on finitely many affine charts, clearing denominators in the maps, their defining relations and the overlap equalities. Properness allows further shrinking to cover all fibres by the chosen charts.

After further shrinking we have a smooth projective family of geometrically integral curves. The genus and degree are constant by flatness and the Euler characteristics of the structure sheaf and the pulled-back polarization. Positivity of the degree ensures nonconstancy. A chosen nonzero image section remains nonzero on each fibre after shrinking, since its nonvanishing locus on the total curve is open and the smooth projection is open. The integer $c$ was fixed in spreading out. Because the cover is finite and integral over $T$, the removed proper closed subset has proper closed image. Shrink $T$ by this image. Every geometric point there lifts to the remaining cover, so one triple of bounds works throughout that open.

Apply Noetherian induction to the complement and take a maximum over the finitely many resulting bounds. The arguments give a finite stratification by opens in closed subsets, and point lifting remains valid after any algebraically closed extension.
\end{proof}

\section{Applying the uniform bound}

\begin{proof}[Proof of Theorem~\ref{hilbertbound}]
Choose $D$ satisfying the earlier degree bound and so large that
\[
 D>N\big[(m^2+1)M_0+m^2+m^2 M_0\big].
\]
For a nonzero tuple on an admissible geometric $Z$ of the given polynomial, the tests give a curve of degree $e\ge1$ with a nonzero tuple of degree $ce$ and genus at most $M_0$. Any relation with the row $(A_j)$ would imply by \eqref{master}
\[
 D\le N\big[(m^2+1)c+m^2+m^2\gp/e\big],
\]
a contradiction. Thus on the geometric fibre the multiplication map
\[
 H^0(Z,\OO_Z(a))^r\longrightarrow H^0(Z,\OO_Z(a+D)),
 \qquad (u_j)\longmapsto\sum_j u_j A_j
\]
is injective. In particular the restrictions of $G_j$ vanish.

Return to the family and the local base at the chosen point. In the Noetherian case, in each layer of the maximal ideal filtration flatness identifies the coefficient sheaf with the twisted structure sheaf on the fibre tensored with a finite-dimensional vector space. Contract any component of its coefficients by a linear functional. The equation gives the displayed relation, forcing every coefficient to vanish. The induction, Krull intersection and properness are exactly those in Criterion~\ref{criterion}. For general bases one can also pull back from the universal Hilbert scheme of $H$ near the corresponding point, since the family is flat and projective with locally constant Hilbert polynomial. This finishes the proof.
\end{proof}

\begin{corollary}
For any finite list of positive-dimensional Hilbert polynomials, increasing the threshold as above gives identical loci of smooth positive-dimensional integral subschemes in $S$ and in $H$, with their full infinitesimal deformation functors. The same assertion applies to pure one-dimensional Cohen--Macaulay subschemes.
\end{corollary}
\begin{proof}
The geometric fibres in both cases have no zero-dimensional associated points. A deformation over a local Artinian base is covered by the theorem at its closed point, and the reverse inclusion follows from $S\subset H$.
\end{proof}

For curves this conclusion complements the stable-map theorem. A ribbon, for example, has no smooth normalization mapping dominantly onto its full scheme structure. Passing first to its reduced curve would lose its nilpotent sections. Taking the image module of the tuple before restricting to a curve keeps precisely the information required to test those sections.

\chapter{Bounded image degree in every characteristic}\label{finite}
\section{The statements}\label{finite1}

Let $S\subset\mathbf P^m_k$ be any projective scheme over any field. Enlarge the ambient space by a linear inclusion in $\mathbf P^N$, taking $N\ge 5$ and $N-m>\dim S$. A curve family below is a flat proper finitely presented family of geometrically connected, reduced curves. Degrees of integral images refer to the ambient hyperplane bundle.

\begin{theorem}\label{thm:finite}
For all sufficiently large $d$ there is a smooth degree-$d$ hypersurface $H\subset\mathbf P^N$ containing $S$ with the following property. Suppose a curve family maps to $H$, and at a geometric point of its base the map is nonconstant and every nonconstant irreducible component has reduced image of degree at most $D$. Then the map factors through $S$ over an open neighbourhood of that base point. One can take

\begin{equation*}
D=\lfloor c d\rfloor\quad(k\text{ infinite}),\qquad
D=\lfloor c d/\log(d+2)\rfloor\quad(k\text{ finite})
\end{equation*}

for a positive constant depending only on the original data and the chosen ambient space. Neither the genera, the number of components, nor the degrees of the covers enter this hypothesis.

Consequently, for every $1\le b\le D$ and all $g,n\ge0$, inclusion induces an isomorphism of ordinary stable-map stacks
\begin{equation*}
\overline{\mathcal M}_{g,n}(S,b)\simeq\overline{\mathcal M}_{g,n}(H,b).
\end{equation*}
This asserts equality of the classical mapping problems over arbitrary bases. It makes no assertion about virtual fundamental classes.
\end{theorem}

\begin{corollary}\label{cor:finite}
Given any projective scheme $W$ and any geometrically integral projective curve $B$ of degree $\delta$, one smooth hypersurface $H$ has, simultaneously for \emph{every} $g,n\ge0$ and \emph{every} $a\ge1$, an open and closed substack
\begin{equation*}
W\times\overline{\mathcal M}_{g,n}(B,a)
 \ \subset\ \overline{\mathcal M}_{g,n}(H,a\delta).
\end{equation*}
Here $a$ denotes total degree over $B$, equivalently hyperplane degree divided by $\delta$. In particular $B=\mathbf P^1$ gives the entire tower of multiple covers of a family of pairwise disjoint lines. The factor $W$ can be everywhere nonreduced.
\end{corollary}

In positive characteristic we use stability in the sense of finite automorphism group schemes. We do not require those group schemes to be reduced. In particular no assertion that every stack in this statement is Deligne--Mumford is needed. In this chapter $D$ denotes the image bound, independently of its use for the exponent in Chapter~\ref{intro}.

The starting point is the genus-zero bounded-degree theorem in \cite[Theorem~7.1]{GanzLines}. The key additional step is to descend a relation from a cover of arbitrary degree to the normalization of its image. A finite-field count will use rational parametrizations of possible relations, allowing the witnesses to be geometric even when the coefficients of the equation are rational over the ground field.

\section{Relations on the normalization}\label{finite2}

Fix degree-$\ell$ forms $G_1,\ldots,G_s$ generating the ideal sheaf of $S$ in $\mathbf P^N$, with $\ell\ge1$. Put $k'=d-\ell$, written $h$ for brevity, and choose independently varying degree-$h$ forms $A_1,\ldots,A_s$. The proposed equation is
\begin{equation*}
F=\sum_{j=1}^s G_j A_j.
\end{equation*}
Work first over an arbitrary algebraically closed extension $\Omega$ of the ground field.

Consider an integral image curve $Y\subset\mathbf P^N_\Omega$ of degree $e$, with normalization $B$, genus $g_B$ and line bundle $L=\mathcal O_B(1)$. Suppose a finite surjective map $\pi:C\to B$ from a smooth integral projective curve carries sections $u_j\in H^0(C,\pi^*L^\ell)$, not all zero, with
\begin{equation}
\sum_j u_j\,\pi^*(A_j|_B)=0. \label{finitee1}
\end{equation}
We claim that on $B$ itself there are rational functions $v_j$, one of them $v_i=1$, with common pole divisor of degree at most
\begin{equation*}
m_e=\ell e+2g_B
\end{equation*}
and $\sum_j v_j A_j|_B=0$ as a rational section.
\begin{proof}[Reduction to rational coefficients]
Apply Lemma~\ref{descent} with $a=\ell$ and divide the resulting tuple by any nonzero entry. Its zero divisor bounds all the poles at once. Conversely we only need the implication from a bad relation upstairs to a bounded tuple of rational functions below. By Criterion~\ref{criterion}, exclusion of all such tuples on all integral image curves of degree at most $D$ will suffice.
\end{proof}

\section{A small parameter space for the relations}\label{finite4}

We now bound the number of coefficients needed to describe a bad relation on a curve of degree $e$. All constants in the $O$ notation below may depend on $N,s,\ell$. Choose an ambient coordinate $X_0$ nonzero generically on $Y$ and a coordinate $X_1$ such that $t=X_1/X_0$ is nonconstant, relabelling coordinates as needed. Put $x_j=X_j/X_0$, $K=\Omega(B)$, and
\begin{equation*}
r=[K : \Omega(t)],\qquad 1\le r\le e.
\end{equation*}
Write $P$ for the pole divisor of $t$ and $Q$ for the zero divisor of $X_0$ on $B$, so $\deg P=r$, $\deg Q=e$, and the poles of all the $x_j$ are bounded by $Q$.

There exists an $\Omega$-linear combination $z$ of the $x_j$ such that $K=\Omega(t,z)$. Choose it to separate the distinct embeddings of $K$ over $\Omega(t)$ and to have nonzero differential over $\Omega$. Both are exclusions of finitely many proper linear subspaces, since the $x_j$ generate $K$ and the smooth function field has one-dimensional differentials. The latter condition makes $K/\Omega(z)$ separable, while the former leaves only one embedding over $\Omega(t,z)$. This proves the claim also for inseparable $t$. The irreducible polynomial $p(t,Z)$ of the plane relation has $Z$-degree $r$ and $t$-degree $[K : \Omega(z)]\le e$, by the degrees of the two projections.

For large $a$ the $r(a+1)$ independent functions $t^i z^j$, $0\le i\le a$, $0\le j<r$, have poles bounded by $aP+(r-1)Q$. Riemann--Roch gives
\begin{equation*}
g_B\le(r-1)(e-1).
\end{equation*}
Set $M=(\ell+4)e$. For each $v$ among the $x_j$ and $v_j$ we can write
\begin{equation}
v=U(t,z)/V(t,z),\qquad \deg_t(U,V)\le M,\quad \deg_Z(U,V)<r. \label{finitee2}
\end{equation}
In fact the $2r(M+1)$ products of $1,v$ with the preceding monomials for $a=M$ have poles bounded by a divisor of degree at most $Mr+(r-1)e+\ell e+2(r-1)(e-1)$. A divisor of degree $b\ge0$ gives at most $b+1$ sections. This yields a dependence in which the coefficient of $v$ is nonzero in $K$, by independence of the monomials. Thus all the coefficients in $p$ and \eqref{finitee2} use at most $C er$ scalar parameters, with $C$ fixed, even allowing the descriptions to overcount.

\section{Recovering a block of random coefficients}\label{finite5}

Suppose $e\le h/2$. Select a basis $b_1,\ldots,b_r$ of $K$ over $\Omega(t)$ consisting of monomials of degree at most $r-1$ in $x_2,\ldots,x_N$. Such monomials span, since the spaces spanned by successive degrees start with dimension one and any equality of consecutive spaces makes the space stable under all algebra generators, hence equal to the field. The number of ordered choices is at most $(e+1)^{Nr}$.

Use the index $i$ with $v_i=1$. In $A_i$ distinguish the homogeneous monomials whose dehomogenizations are
\begin{equation*}
b_j t^a,\qquad 1\le j\le r,\quad 0\le a\le h-r+1.
\end{equation*}
These are $L_0=r(h-r+2)$ distinct ambient monomials defined over the ground field, regardless of the field of definition of $Y$. Fix all other coefficients of all $A_j$. The relation rewritten in $K$ forces the coefficients of the distinguished monomials. Indeed, it becomes
\begin{equation}
\sum_{j=1}^r b_j\,R_j(t)=U_0\in K, \label{finitee3}
\end{equation}
where $R_j$ is the polynomial of distinguished coefficients and $U_0$ is computed from the remaining coefficients and the functions \eqref{finitee2}.

For clarity, the forced $L_0$ coefficients are given on at most $(h+2)^{O(1)}$ charts by rational functions of the $C er$ parameters of degree $(h+2)^{O(1)}$, with a common denominator on each chart. Here are details ensuring uniformity in $e,r$.

\begin{itemize}
\item Represent multiplication by $z$ in the power basis by the companion matrix of $p$. Its entries have the leading coefficient of $p$ in $Z$ as common denominator. Substitute it into \eqref{finitee2} and invert each denominator matrix by its adjugate. All inverses exist on genuine descriptions in the field $K$. Each step has degrees polynomial in $h$ jointly in the parameters and $t$, since powers have length at most $r$ and determinants have order $r$. Combine the fixed number of coordinate and relation matrices using one common denominator.
\item Evaluate $U_0$ and the $b_j$ with these matrices on the vector of $1$. Products have length at most $h+1$, so a common denominator is the preceding one raised to $h+1$. Summation does not increase degrees after clearing it. Cramer's rule in \eqref{finitee3} now gives $R_j=N_j(t)/D_0(t)$ with one nonzero denominator and all degrees polynomial in $h$.
\item Split according to the order $\nu$ of $D_0$ at zero. Compare coefficients of $t^{\nu+a}$ in $D_0 R_j=N_j$ successively. Each step divides by the same nonzero coefficient of $t^\nu$ in $D_0$. After at most $h+1$ steps a common denominator is its $(h+1)$st power, and numerator degrees are still polynomial in $h$.
\end{itemize}

These formulas need only hold at parameters giving a genuine witness. Including other values in their rational images does no harm.

\section{Choosing the equation}\label{finite6}

For an infinite ground field, if $Cer<L_0$, all bad tuples for each choice above lie in a proper closed subset after taking closure. Indeed the undistinguished coefficients may vary freely as additional parameters in the rational formulas, and the total number of parameters is strictly less than the number of coefficients. Finitely many choices suffice at each $d$. Taking $D$ a sufficiently small positive multiple of $d$ gives the required inequality and $e\le h/2$ for all large $d$.

Over $\mathbf F_q$, we use the following elementary count. A rational map of $m$ parameters to affine $L$-space with common denominator and degrees at most $B_0$ has at most
\begin{equation*}
\binom{m+B_0(q-1)L}{m}
\end{equation*}
distinct $\mathbf F_q$-points in its image on arbitrary extension-field parameters. For each such output $y$, the polynomial $\prod_i(1-(X_i-y_i)^{q-1})$ separates it from all other rational outputs. Pull back and clear the common denominator to power $(q-1)L$. The resulting polynomials are linearly independent by evaluation at a preimage of each rational output. The dimension of polynomials of degree at most $B_0(q-1)L$ gives the bound.

Explicitly, if the parameter count is at most $C er$ and $B_0\le(h+2)^u$ for a fixed $u$, then $L_0\le (h+2)^2$ and $er\le h^2$. Bounding the binomial coefficient by the upper argument raised to the lower argument shows that the count is at most $(h+2)^{C' er}$ for a constant $C'$ independent of the degrees. The same estimate holds if the formulas have extraneous values outside the actual relation locus. Only an upper estimate for the number of rational outputs is needed.

For a fixed choice of chart and undistinguished coefficients in \eqref{finitee3}, this bounds the number of bad rational blocks by $(h+2)^{O_q(er)}$. The probability under independent uniform coefficient choices is at most
\begin{equation*}
(h+2)^{O_q(er)}q^{-r(h-r+2)}.
\end{equation*}
The choices of indices, basis and denominator order are absorbed in the same polynomial power. Summing over $1\le r\le e\le D$ gives $q^{-\Omega(h)}$ if $D=\lfloor c d/\log(d+2)\rfloor$ and $c>0$ is sufficiently small. Indeed one can arrange that the polynomial power costs at most $q^{rh/4}$ while $h-r+2\ge h/2$. This argument bounds the probability of a witness anywhere over an algebraically closed extension.

It remains to ensure smoothness. For $d$ large the linear map from tuples to $H^0(\mathcal I_S(d))$ is surjective by Serre vanishing applied to the kernel of the chosen generators. Over an infinite field, outside $S$ the multiples of a nonvanishing generator span first jets. Along $S$ the $N-m$ new coordinates times powers of a nonvanishing linear form allow independent normal derivatives. The singularity incidence has smaller dimension than the parameter space in both cases. The open smooth locus intersects the open obtained above in a rational point. Over a finite field, the stratum of $S$ of local embedding dimension $j$ has dimension at most $\dim S$, with $j\le m$, hence the sum is less than $N$. The finite-field Bertini theorem \cite[Theorem~1.1]{Gunther}, see also \cite{Wutz}, gives a positive limiting smoothness probability. Uniform tuples induce uniform forms by surjectivity, so the exponentially small exceptional probability does not exhaust this positive density. For clarity, the bound is uniform as $h$ varies. After the finite unions, let $C''er\log(h+2)$ bound the positive contribution to the logarithm of each summand. For $d$ large, $h\ge d/2$, so any sufficiently small $c$ with $2C''c<(\log q)/4$ makes this at most $rh(\log q)/4$. The sum of at most $h^2$ remaining terms is bounded by $h^2q^{-h/4}$. This tends to zero. Applying Criterion~\ref{criterion} to the selected row proves the local statement. The same gluing and automorphism calculation as in Chapter~\ref{families} gives the stable-map assertion since every moving image degree is at most the total degree. This proves the theorem.

\section{The simultaneous open and closed substacks}\label{finite7}

Embed $S=W\times B$ by a Segre embedding and choose $d$ so that $D\ge\delta$. Maps to $S$ form a closed substack of maps to $H$. The factorization condition is closed in families, as can also be seen by twisting the equations on the universal curve by a high relatively ample power, multiplying by its generators and imposing vanishing of their pushforwards in locally free sheaves commuting with base change. Inside this substack, degree zero on the $W$ factor is open and closed by local constancy of degree. At every such positive-degree map each nonconstant component has image a copy of $B$. Criterion~\ref{criterion} gives an open neighbourhood in the ambient mapping stack factoring through $S$, and the degree on $W$ stays zero after shrinking. This proves openness in the ambient stack.

On this locus the projection to $W$ descends to the base. Fibrewise it is constant by degree, and locally the image lies in one affine chart by properness. Functions descend since the universal nodal curve has direct image of its structure sheaf equal to the base structure sheaf universally, by connectedness, reducedness and cohomology and base change. This identifies the substack with the stated product, including its nilpotent structure. Stability is exactly stability for the map to $B$.

\chapter{Entire curves carried by lines}\label{walk}
\section{A characterization}\label{walk1}

Fix $m\ge1$ and put $P=\mathbf P^m_{\mathbf Q}$. Say that a set of complex points of $P$ or $P\times P$ is an \textbf{effectively enumerated union of closed algebraic sets} if a program lists finite systems of homogeneous or bihomogeneous equations over $\mathbf Q$ whose complex zero sets have that union. The empty union is allowed.

The following statement uses the finite-chain equivalence generated by images of holomorphic maps $\mathbf C\to H(\mathbf C)$. We denote it by $\sim$. Projective lines, rational curves and entire curves give the same equivalence in the construction.

\begin{theorem}\label{thm:walk}
There exist a smooth projective hypersurface $H/\mathbf Q$ with ample canonical bundle, a rational anchor $o$, a projective variety $B$ over $\mathbf Q$, a closed immersion $i:B\hookrightarrow H$, and a finite surjection
\begin{equation*}
p:B\longrightarrow\mathbf P^1\times P
\end{equation*}
over $\mathbf Q$ with the following properties. For $e\in\mathbb N$, write $b_{e,x}$ for any complex lift in $B$ of $(e,x)$.

\begin{enumerate}
\item The relation $x\equiv_e y$ defined by $i(b_{e,x})\sim i(b_{e,y})$ is independent of the lifts. As $e$ varies, it ranges over \textbf{exactly all} equivalence relations on $P(\mathbf C)$ that are effectively enumerated unions of closed algebraic sets.
\item The sets $\{x:i(b_{e,x})\sim o\}$ range over \textbf{exactly all} effectively enumerated unions of closed algebraic subsets of $P(\mathbf C)$. Programs giving the unions in either assertion can be converted to indices $e$ effectively.
\item Every nonconstant entire map to $H$ lies in a projective line. The swept-out set $S$ is a closed projective subset containing $i(B)$ and $o$. The Kobayashi pseudodistance of $H(\mathbf C)$ vanishes on $S(\mathbf C)\times S(\mathbf C)$.
\item For every field extension $K/\mathbf Q$, pushforward $\operatorname{CH}_0(S_K)\to\operatorname{CH}_0(H_K)$ factors through degree and sends a cycle of degree $d$ to $d[o]$.
\end{enumerate}
\end{theorem}

The algebraic closed sets here may have arbitrary dimension and unbounded defining degrees. Replacing affine closed sets by their projective closures gives the same anchored-set characterization on an affine chart. The assertion about entire maps is special to this hypersurface. In particular it gives no upper bound for chains of entire maps on arbitrary projective varieties.

The proof combines a scheme of joining lines as in \cite[Section~25]{GanzLines} with two additional devices. An algebraic transition can be conditioned on an arbitrary computably enumerable integer test without introducing false walks at projective boundary points. An arbitrary polynomial can then be tested on projective coordinates by a fixed collection of reversible linear operations, with all coordinate charts checked in succession. A separate coordinate ensures vanishing of the pseudodistance and of all degree-zero classes coming from $S$.

\section{Finite families of closed correspondences}\label{walk2}

We use finitely many types of vertices, each a product of projective spaces over $\mathbf Q$, allowing a point. A finite list of closed correspondences between these spaces defines an undirected graph on their complex points. Edges can be traversed either way. All products and disjoint unions below are finite. The numerical values $0,1,\ldots$ in projective coordinates mean the usual affine points on $\mathbf P^1$.

First we explain an encoding of integer tests. Consider two vertex types $U,V$ and a closed condition $R(u,v,w)$ with $w$ a tuple of additional projective-line coordinates. To enforce the edge
\begin{equation}
u\longleftrightarrow v
 \quad\text{if there exists }w\in\mathbb Z^k\text{ with }R(u,v,w),
 \label{walke1}
\end{equation}
introduce separate auxiliary copies of $U\times(\mathbf P^1)^k$ and $V\times(\mathbf P^1)^k$. Join each original vertex to its copy at $w=0$, permit translation by $1$ in each individual $w$-coordinate within either copy, and cross between the copies only along $R$, preserving $w$. All edges are closed algebraic correspondences. Translation is an automorphism of the entire projective line.

The resulting connectivity restricted to original vertices is exactly that generated by \eqref{walke1}. Every visit to the auxiliary spaces for this edge type starts at zero and keeps $w$ finite and integral until it exits. Each crossing projects to a valid original edge even if the walk crosses repeatedly before leaving. Conversely a chosen integer witness is reached from zero and can be returned to zero after crossing. Separate edge types use disjoint auxiliary spaces.

By the Davis--Putnam--Robinson--Matiyasevich theorem \cite{DPRM}, a fixed computably enumerable relation on tuples of natural numbers is given by existential polynomial equations over the integers, using sums of four squares for natural numbers. To condition an edge on this test, include integer witnesses for the input numbers themselves, impose equality of the corresponding projective coordinates with those witnesses, and separately impose the Diophantine equations. Homogenize each in its own projective-line variables. Equality with a finite witness excludes an infinite input. On the finite witness chart the homogenized conditions are exactly the intended equations. Thus finitely many chosen computably enumerable integer predicates can be used in the graph. The number of predicates and the number of variables in each representation will be fixed once and for all.

\section{Testing arbitrary equations}\label{walk3}

Put $P^+=P\sqcup\{*\}$. A program of index $e$ enumerates systems on any of the four blocks of $P^+\times P^+$. At each natural-number stage $n$ it emits at most one finite valid system, perhaps none. This convention is obtained by scheduling outputs and discarding ill-formed data. Every enumeration of interest admits such a program.

The main vertices are $(e,x)$ with $x\in P$ and one vertex $o_*$ common to all indices, representing $*$. The space for $(e,x)$ is $\mathbf P^1\times P$. For fixed natural $e$, the desired edges between main vertices are those listed by program $e$, evaluated at their two endpoints $x,y$. We describe how to realize their generated connectivity using finitely many auxiliary vertex types. All auxiliary vertices for one run carry $e,n,x,y$, with $x$ or $y$ omitted when that endpoint is $*$. Internal transitions preserve these data. In particular they never change an endpoint as a byproduct of evaluating a polynomial.

\subsection*{Three scalar registers}

On an affine coordinate chart of an endpoint pair write $z$ for the affine coordinates. Clear rational coefficient denominators in the dehomogenized equations. For distinct indices $i,j$ in $\{1,2,3\}$ write $E_{ij}(u)=I+u e_{ij}$. The identities
\begin{equation*}
E_{ij}(u+v)=E_{ij}(u)E_{ij}(v),\qquad
 [E_{ik}(u),E_{kj}(v)]=E_{ij}(uv)
\end{equation*}
for distinct $i,j,k$, with $[A,B]=ABA^{-1}B^{-1}$, give an effective expression of $E_{12}(f(z))$ as a word in a fixed finite alphabet. The letters are the elementary matrices with parameter $1,-1,z_l,-z_l$. This is the elementary-matrix mechanism underlying the three-register simulation of arithmetic formulas \cite{BC}.

Start a column vector at $v_0=(0,1,0)^{\mathsf T}$. Apply the letters in the order giving the desired product. The result is $(f(z),1,0)^{\mathsf T}$. Insert a test permitting the identity step only at $v_0$. Thus completion tests $f(z)=0$ and simultaneously restores $v_0$. Concatenate these procedures for the finite list of equations. Add an identity instruction if needed so the list has positive length.

Store the register triple in $\mathbf P^3$ with affine coordinates $(v_1,v_2,v_3)$, so each letter acts by the block diagonal matrix $\operatorname{diag}(1,E_{ij}(u))$. This is a projective automorphism at every finite $z$. Use the Zariski closure of its graph over the chart, always imposing equality of the endpoint labels on both sides. Over the chart this closure is the original graph since the graph is relatively closed there. The test at $v_0$ is itself closed.

\subsection*{Why reversing edges and poles cause no false acceptance}

For each chart use a separate space of intermediate vertices carrying a position $j\in\mathbf P^1$ and the register vector in addition to the invariant data. The allowed letter at position $j$ of the word for output $(e,n)$ is a computably enumerable relation of $e,n,j$ for each of the finitely many letters and tests. Section~\ref{walk2} imposes it, with the closed update $j\mapsto j+1$. Likewise the word length and the presence of an output in the chosen block are computably enumerable tests. There are separate boundary vertices carrying only the invariant data at entry and exit. Entry is linked to position zero with register $v_0$, and exit only to the correct last position with register $v_0$.

When the chosen chart contains the two endpoints, each transition is a partial bijection between consecutive levels. For fixed invariant data, a walk from entry to exit exists precisely when the forward computation succeeds. In fact immediate backtracking cancels, and a change of direction at an internal vertex necessarily retraces the edge just traversed by uniqueness of both the predecessor and the successor. This reasoning is applied after the auxiliary spaces for this edge type of Section~\ref{walk2} have been collapsed to the integer-tested edges.

Use the finitely many standard projective charts of the two endpoints in sequence, identifying only consecutive boundary vertices. A point component needs just one chart. For each chart add a direct edge between its entry and exit when at least one required chart denominator vanishes. This is a closed condition. There is no such edge on the chart itself. Thus spurious behavior of closed graph extensions at poles is harmless. Every pair lies in at least one valid chart, and for that chart a complete passage is possible only when all equations hold. Conversely, if all hold, use the valid calculations and the bypasses on invalid charts. Since the different charts share only successive boundary vertices, every walk across the whole sequence must cross each valid chart.

Finally join the first boundary to the designated first main vertex and the last boundary to the second, using the output-existence test for $e,n$ and the appropriate block. For a $*$ endpoint use $o_*$. These are the only contacts with the main vertices. Decomposing any walk between main vertices at successive visits to them shows that it projects to a walk in the enumerated graph. A traversal returning to its entry contributes nothing, and a traversal to the other endpoint certifies a valid system. Any enumerated edge can conversely be traversed. The graph is finite in its vertex and correspondence \textbf{types}, even though the equations in the enumerated systems have no uniform degree bound.

An excursion to a different index can take place only through $o_*$ and must return through it before reaching the original index. Therefore the connectivity for each index is exactly the equivalence generated by that program on $P^+$. In particular, to realize an enumerated equivalence on $P$ itself, enumerate its graph with $*$ isolated. To realize an enumerated union $Z\subset P$ as an anchor class, enumerate just $\{*\}\times Z$.

\section{From the graph to entire curves}\label{walk4}

Let $T$ be the disjoint union of all the vertex types just constructed, including all auxiliary spaces, and let $R$ be the finite union of their closed edge correspondences. Add their transposes and the diagonal. Adjoin one more coordinate $t\in\mathbf P^1$ to every vertex. On $T\times\mathbf P^1$ allow the edges of $R$ at unchanged $t$, translation $t\mapsto t+1$ at unchanged vertex, and all pairs of vertices at $t=\infty$. Include transposes. For vertices at $t=0$ this changes no connectivity, because a finite walk from zero cannot reach infinity and the translation steps project to identities.

Use the smooth projective models
\begin{equation*}
C_2:\ y^2=x^6+1,\qquad C_3:\ y^3=x^4+1.
\end{equation*}
For the first map the squarefree polynomial of degree six gives six simple branch values and no branching at infinity. Riemann--Hurwitz gives genus two. The second is a smooth plane quartic of genus three. On the affine chart the two partial derivatives can vanish simultaneously only at the origin, which is off the curve. At infinity the derivative with respect to the last coordinate is nonzero. Their maps to $\mathbf P^1$ by $x$ have degrees two and three. Both have rational points over zero and infinity. For $C_2$ the two points at infinity are seen after dividing by $x^6$ in the equation. For $C_3$ the projective equation is $Y^3Z=X^4+Z^4$, with unique point $[0:1:0]$ at infinity.

Cover each factor $\mathbf P^j$ of $T$ by the finite surjection $C_2^j\to(\mathbf P^1)^j\to\operatorname{Sym}^j(\mathbf P^1)=\mathbf P^j$, the last map sending a tuple to its unordered divisor. Take products over factors and disjoint unions over vertex types to obtain $\widetilde T\to T$. Use
\begin{equation*}
\widehat T=\widetilde T\times(C_2\sqcup C_3)
 \longrightarrow T\times\mathbf P^1
\end{equation*}
with the last factor mapping to $t$. These varieties are projective over $\mathbf Q$. Every holomorphic map from $\mathbf C$ into $\widehat T$ is constant, by the uniformization of curves of genus at least two and Liouville's theorem. Take every lift of every edge, with both lifts chosen independently.

Embed $\widehat T$ in a projective space $\mathbf P(E)$ over $\mathbf Q$. In $\mathbf P(E\oplus E)$ take two copies of it on the coordinate axes. Let $S$ be the reduced union of lines joining left to right endpoints of all lifted edges. This is a closed algebraic subset over $\mathbf Q$ because the edge relation is projective and the incidence of points of the joining lines is proper over the ambient projective space. Off the axes the two projective coordinate blocks recover the endpoints. Distinct lines can only intersect at shared endpoints. Diagonal edges ensure all vertices occur and permit switching sides and lifts of any label.

A nonconstant entire map to $S$ cannot stay on an axis. Away from the discrete inverse image of the axes, each coordinate block defines a map to $\widehat T$. At a missing point divide by the common power of the local parameter vanishing in that block to extend projectively. Closedness keeps the extension in $\widehat T$. Both maps are therefore constant, and the entire curve is contained in a single joining line.

By Theorem~\ref{main} there is a smooth hypersurface $H/\mathbf Q$ containing this $S$ after a linear enlargement of the ambient space, in degree high enough for the canonical bundle to be ample, with all nonconstant entire maps contained in $S$. Every pair of points on a line belongs to an affine chart of the line and can be joined by an entire map. Consequently the swept-out set is precisely $S$, and the finite-chain relation restricted to the left endpoints is the original graph connectivity on labels. A line-chain walk always projects to the graph, and the diagonal edges permit any prescribed lifted walk.

Choose $o$ on the left over $(o_*,0)$ with the rational lift $(0,1)$ on $C_2$ for the last coordinate. Use that same lift to embed the component $B=C_2^{m+1}$ of the cover of the main vertex space $\mathbf P^1\times P$ on the left. This supplies the promised $i$ and $p$.

\section{Exactness of the upper bound}\label{walk5}

For each fixed length, line-chain connectivity on $H$ is a closed algebraic condition over $\mathbf Q$. Use the projective incidence of lines in the Grassmannian, endpoints and successive intersection points, then project. Include the diagonal for length zero. The images have effectively computable equations by projective elimination over $\mathbf Q$. Restrict to the indicated main vertices for fixed $e$, and push the relation down by the finite map to $P\times P$. For the anchor version fix the other endpoint at $o$ and project to $P$. Each image is again closed and computable. Taking the union over the lengths proves the upper bounds of assertions 1 and 2. The converse was established in Section~\ref{walk3}.

\section{Two invariants that lose all distinctions}\label{walk6}

\textbf{Kobayashi pseudodistance.} We use the normalization and distance-decreasing property of \cite{Kob}. The pseudodistance vanishes on each joining line by distance contraction from $\mathbf P^1$. Given a vertex with finite $t$, iterating translation by $1$ produces vertices of distance zero from it with $t$ tending to infinity. A subsequence of their lifts converges by compactness. The limit has distance zero from the original vertex since convergence on the smooth complex manifold implies convergence in the pseudodistance by comparison with a coordinate ball. All vertices over infinity are linked by construction. The triangle inequality proves assertion 3.

\textbf{Zero-cycles.} Let $K$ be any field extension of $\mathbf Q$. First consider a $K$-rational left vertex $b$ over a label $(z,t)$, and keep its chosen lift $\tilde z\in\widetilde T(K)$ fixed. All rational vertices over infinity are rationally equivalent in $H_K$ by the joining lines, which are defined over $K$ for rational pairs. Fix one such rational vertex $b_\infty$ over the root.

For each $j=2,3$, embed the curve $\{\tilde z\}\times C_j$ on the left. The pullbacks to this curve of the points $t$ and $\infty$ of $\mathbf P^1_K$ are rationally equivalent effective divisors of degree $j$. The pushforward of the first divisor in $\operatorname{CH}_0(H_K)$ equals $j[b]$. In fact each point in the fibre over $t$, over its own residue field, connects to $b$ by diagonal edges through a right vertex. Push forward those equalities with the fibre multiplicities and residue degrees. The same argument at infinity gives $j[b_\infty]$. Hence both $2$ and $3$ annihilate $[b]-[b_\infty]$, proving equality, in particular for $b=o$.

Right vertices pass to the left by diagonal edges. Every $K$-point of $S$ off the axes recovers two $K$-rational endpoints by its coordinate blocks and lies on their $K$-line. This proves the claim for rational points over every extension. Applying it over the residue field of each closed point and pushing forward proves assertion 4 for arbitrary cycles. The argument uses coprime covers to remove torsion integrally.

\section{Consequences on one parameter line}\label{walk7}

Take $m=1$. Every computably enumerable set of natural numbers is the trace of the fixed class of $o$ at some index, as an exact subset of $\mathbf P^1(\mathbf C)$, by enumerating its rational singletons. In particular one may choose a fixed index for the nonnegative integers. The map $C_2(\mathbf R)\to\mathbf P^1(\mathbf R)$ is surjective, so the real field expanded by the real points of this one complex entire-chain class defines the natural numbers by an existential formula in projective charts.

Its full first-order theory has the Turing degree of truth in standard second-order arithmetic. For the lower bound, ordinary arithmetic is available on the defined natural numbers. Quantification over subsets is represented by real codes $\sum_{n\in A}2\cdot 3^{-2n-1}$. The ternary digits can be tested with integer powers, integer parts and inequalities. Require a code in $[0,1)$ to have every odd-position ternary digit zero or two and every even-position digit zero, counting from one after the radix point. These inserted zeros avoid ambiguous tails. Powers of three are arithmetically definable. For the upper bound, the anchor class on real points is an effective countable union of zero sets of rational polynomials by Section~\ref{walk5}. Membership on Cauchy codes is arithmetic, and quantification over real points translates to quantification over sets of naturals. This transfers the arithmetic phenomenon in \cite{GanzChains} to a class of holomorphic chains in one smooth hypersurface.

One may reserve index zero for an enumeration of a universal computably enumerable equivalence on the naturals, adjoining the diagonal of all of $\mathbf P^1$ and isolating $*$. Using a rational lift of zero in the code coordinate and a square-root lift in the parameter coordinate gives algebraic marks of degree at most two. Thus universality already occurs on points of bounded algebraic degree. For background see \cite{NS}. One construction takes pairs $(i,n)$ and makes the $i$th column the equivalence generated by the $i$th enumeration of pairs. Finite paths are enumerable, and any computably enumerable equivalence embeds in its own column. The graph used for the theorem can be fixed with that convention from the start.

\chapter{Equivalence on an embedded scheme}\label{mark}
\section{The inverse problem}\label{mark1}

For a projective scheme $X/\mathbf Q$ write $R_X$ for the equivalence relation on $X(\mathbf C)$ generated by images of maps from the projective line. Write $C_X$ for its analogue generated by holomorphic maps from $\mathbf C$. These are point-set relations. A rational curve permits an entire parametrization through any two prescribed points of the image, so $R_X\subseteq C_X$.

\begin{theorem}\label{thm:mark}
Let $X\subset\mathbf P^m_{\mathbf Q}$ be any projective scheme, and let $E$ be an equivalence relation on $X(\mathbf C)$. The following are equivalent.

\begin{enumerate}
\item There is a smooth projective hypersurface $H$ over $\mathbf Q$ with a closed immersion $i:X\to H$ over $\mathbf Q$ for which
   \[
   i(x)\ R_H\ i(y)\quad\Longleftrightarrow\quad x\ E\ y .
   \]
\item The graph of $E$ is a computably enumerable union of closed algebraic subsets of $X\times X$ defined over $\mathbf Q$, and $R_X\subseteq E$.
\end{enumerate}

The immersion can be taken to preserve the given hyperplane bundle, with $\dim H\ge4$ and $K_H$ ample. With this choice the restriction of $C_H$ to the same marks is the equivalence generated by $E$ and $C_X$. Moreover, all the marks have zero ambient Kobayashi pseudodistance from one another and
\begin{equation*}
i_*:\operatorname{CH}_0(X_K)\longrightarrow\operatorname{CH}_0(H_K)
 \quad\text{is}\quad z\longmapsto \deg(z)[o]
\end{equation*}
for a fixed rational point $o\in H(\mathbf Q)$ and every extension $K/\mathbf Q$.
\end{theorem}

For $X$ admitting no nonconstant entire curves the condition $R_X\subseteq E$ is automatic. Every such enumerated equivalence then occurs for both kinds of chains, and all nonconstant entire maps to the constructed hypersurface lie in lines. Here the marks are the points of $X$ itself. There is no finite cover of the marked scheme in the statement.

\section{Necessity}\label{mark2}

Inclusion preserves rational curves. To see the effective assertion, first consider a single degree $d>0$. Use tuples of homogeneous binary forms of degree $d$ without a common projective zero to describe maps $\mathbf P^1\to H$, with evaluations at zero and infinity. Their endpoint pairs form an effectively constructible set over $\mathbf Q$ by elimination.

Its Zariski closure consists of pairs still joined by rational chains. Indeed the proper space of genus-zero degree-$d$ stable maps with two marks in projective space has closed locus of maps to $H$, and evaluation is proper \cite{FP}. The ordinary maps are included because a nonconstant map on one component has finite automorphism group in characteristic zero. A limiting stable map has a tree of rational components, and following the path between the marks gives the required chain, after discarding constant steps.

Compute the closures by elimination, then take all finite compositions of these closed relations and the diagonal. The compositions are closed by projectivity, with computable equations. Every rational chain occurs, since any two distinct parameters may be moved to zero and infinity. Restriction to $X\times X$ gives the required enumeration. This argument only needs projectivity of the ambient target.

\section{Directly marking the scheme}\label{mark3}

Use the closed correspondence graph in Sections~\ref{walk2} and~\ref{walk3}. Choose a program index $e$ enumerating the closed sets giving $E$ on the given embedded $X$ in $\mathbf P^m$. This is possible since a closed subset of $X\times X$ is closed in the projective product. No listed edge touches the extra anchor symbol $*$. Connectivity between the main labels $(e,x)$, $x\in X$, is exactly $E$.

Before adjoining the translation coordinate $t$, insert one further, disjoint vertex type $X$. Add edges from every $x$ of that type to the old main vertex $(e,x)$ and include the transposes. These are closed graphs. Adding leaves changes no old connectivity. Include the diagonal and the translation coordinate as in Chapter~\ref{walk}, with all labels linked to one another at $t=\infty$. A finite walk starting at $t=0$ stays at a finite integer value of $t$.

In forming the cover $\widetilde T\to T$, use the identity on the new type $X$, and use the original products of hyperbolic covers on every other type. Still use the two curves $C_2,C_3$ of coprime degrees for the extra coordinate. Thus the only new parts of the covered vertex space are $X\times C_2$ and $X\times C_3$. Embed them by external products of the specified polarization on $X$ and very ample bundles on the curves, placing the finitely many parts in disjoint linear blocks. The slice on the left at the rational lift $(0,1)\in C_2$ is the desired $i(X)$, with its original polarization.

Take the reduced union of the joining lines for all lifted edges. If $X$ is nonreduced, take the scheme-theoretic union of this reduced locus with the indicated copy of $X$. The underlying complex point set is unchanged. Apply Theorem~\ref{main} to this projective scheme in a linearly enlarged ambient space. This produces a smooth hypersurface of arbitrarily large degree over $\mathbf Q$ in which every nonconstant rational or entire curve lies in the prescribed support.

We verify the resulting equivalence carefully, since the new vertex type may itself carry curves. Consider first a holomorphic map from $\mathbf C$ to this union of lines. If it lies in an axis, its covered vertex type is fixed by connectedness. Its $t$-coordinate is constant since it lifts to $C_2$ or $C_3$. All the old covered types are Brody hyperbolic, and on the new type only its $X$-coordinate may move, along an intrinsic entire curve. If the map is off both axes generically, its two coordinate blocks project to holomorphic maps to the covered vertices. They extend across the discrete exceptional set by dividing out the common local powers of a parameter. At every source point the two projected vertices are joined by the prescribed edge, by closedness, and the actual point lies on their line. The same argument for a rational map uses the extension of maps from a nonsingular curve to a projective variety.

It follows that the relation on axis points is generated exactly by graph walks and the intrinsic curve moves on each copy of $X$ at fixed lifted $t$. Indeed any two values of one map may be joined by passing to their corresponding axis vertices on the two lines and using the projected map there. Conversely each generating move is realized by a line or an intrinsic axis map. Identity edges allow arbitrary changes of lift. On the distinguished marks, $t$ cannot reach infinity in finitely many moves. Projecting away $t$ therefore gives precisely the join of the old relation $E$ and the intrinsic relation on $X$. For rational maps the latter is already contained in $E$ by hypothesis. For entire maps this proves the stated join formula. When $X$ has no nonconstant entire curves both endpoint projections are constant, giving containment in a single line.

The extra-coordinate arguments of Section~\ref{walk6} of Chapter~\ref{walk} do not require hyperbolicity of $X$. Translation to infinity and compactness give zero Kobayashi pseudodistance on the marks. More explicitly, at any rational marked point over any extension $K$, fixing that point in the $X$-factor and varying the two covers of $t$ gives degree-two and degree-three equivalences to the same vertex over infinity. Fibre points of either map over a fixed $t$ connect by identity edges over their own residue fields. Pushing these equivalences down shows that both two and three annihilate the difference from that vertex in $\operatorname{CH}_0(H_K)$. Thus the difference vanishes. A vertex over infinity above the point-type anchor is rational over $\mathbf Q$. Passing to residue fields and pushing forward proves the assertion on arbitrary zero-cycles.

\section{Rational equivalence of cycles as rational-chain equivalence of points}\label{mark4}

Let $Y$ be a projective variety over $\mathbf Q$, let $d\ge1$, and let $f:X\to\operatorname{Sym}^dY$ be a morphism over $\mathbf Q$. There is an $H$ as above with
\begin{equation*}
i(x)\ R_H\ i(y)
 \quad\Longleftrightarrow\quad
 [f(x)]=[f(y)]\text{ in }\operatorname{CH}_0(Y_{\mathbf C}).
\end{equation*}
In particular take $d=1$, $X=Y$ and $f$ the identity. The ambient rational chains then distinguish exactly the original zero-cycle classes of points, even though pushforward to the ambient Chow group makes them all equal.

We use rational equivalence as in \cite{Fulton}. Here are details of the symmetric-power criterion used in this application. A morphism $\mathbf P^1\to\operatorname{Sym}^dY$ has rationally equivalent fibre cycles. Over $\mathbf C(t)$ its generic multiset decomposes into closed points with multiplicities. Normalize the base in each residue field, giving a smooth curve finite over $\mathbf P^1$ with a map to $Y$ extending its generic point by properness. The finite maps are flat. Summing the images of fibre divisors with the indicated multiplicities recovers the given family in every fibre. Indeed these sums vary continuously as unordered multisets, since locally a finite map of smooth complex curves has the form $u\mapsto u^a$ in suitable parameters. They agree generically and hence everywhere. The divisors over zero and infinity on each cover are linearly equivalent. This proves the assertion integrally, with no division by the order of a symmetric group.

Conversely, write a rational equivalence of two effective cycles $A,B$ of degree $d$ as
\begin{equation*}
A-B=\sum_i (P_i-Q_i)
\end{equation*}
where $P_i,Q_i$ are images of zero and pole divisors of rational functions on smooth projective curves mapping to $Y$. Inverting functions and repeating terms handles signs and integer multiplicities. Each pair is connected by a rational curve or is equal in the appropriate symmetric power, by taking the fibres of the function and sending them to $Y$. This family is algebraic, since the finite flat divisors give maps to symmetric powers of smooth curves. With $Z=\sum_i Q_i$ we have $A+Z=B+\sum_i P_i$. Varying the pairs one by one connects $A+Z$ to $B+Z$. Thus rational equivalence is equivalent to rational-chain equivalence after adding the same effective cycle of some degree to both sides.

Enumerate this last degree, use Section~\ref{mark2} in each symmetric power and project away the added cycle using properness. All data are effective over $\mathbf Q$, since each finite symmetric quotient can be constructed by invariant polynomials, for example via the tensors of the linear forms of the individual points multiplied as homogeneous polynomials. Concretely the product map on ordered tuples is symmetric and identifies the quotient with the projective variety of split forms in characteristic zero. Alternatively one may use finite-group invariant rings on the Segre coordinate ring, generated by orbit averages of monomials up to the group order by Noether's bound. Addition of cycles and its graph are obtained from concatenating ordered tuples. Therefore the resulting relation on $X$ has the required enumeration. It contains $R_X$ by the first implication applied to $f$, proving the corollary.

\section{Algebraic points versus the generic point}\label{mark5}

Take $X=C_2^m$ for $m\ge1$, a product of smooth genus-two curves over $\mathbf Q$ with a rational point $o_X$. For $0\le j<m$, let $Z_j$ be the set of points whose coordinates generate a field of transcendence degree at most $j$ over $\mathbf Q$. This is the effective union of all closed $\mathbf Q$-subvarieties of dimension at most $j$ in $X$, by enumeration of equations and dimension computation. Take $E$ to be the diagonal together with $Z_j\times Z_j$. Since $X$ has no entire curves, the theorem realizes this as both ambient relations.

For every algebraically closed field $K$ of characteristic zero, the $K$-points of $X$ form a single ambient rational-chain class if and only if $\operatorname{trdeg}_{\mathbf Q}K\le j$. Indeed, the same description on individual pairs is absolute. Their finitely generated field of definition embeds in $\mathbf C$. For each specified length and degrees, existence of a chain over an algebraically closed extension is a constructible feasibility question over this field, independent of the chosen algebraically closed extension. The transcendence degrees of the points are also preserved. If $K$ has larger transcendence degree, choose $j+1$ algebraically independent coordinates in the first $j+1$ copies of the degree-two map to the projective line, lift them, and fix the remaining coordinates rationally. This point does not connect to $o_X$.

\chapter{Smooth embedded rational curves}\label{smoothrat}
\section{The decision problem}\label{smoothrat1}

\begin{theorem}\label{thm:smoothrat}
There exist fixed integers $N\ge5$ and $d>N+1$ such that the following problem is computably enumerable complete. The input is the equation over $\mathbf Q$ of a smooth degree-$d$ hypersurface $H\subset\mathbf P^N$. Does $H_{\mathbf C}$ contain a \textbf{smooth embedded rational curve}?

The reduction has the following additional features.

\begin{itemize}
\item Each input hypersurface produced contains the same singular rational plane cubic.
\item Every smooth geometric rational curve on a produced hypersurface is defined over $\mathbf Q$ and isomorphic there to $\mathbf P^1$. The answer on the produced inputs is unchanged over any extension of $\mathbf Q$.
\item The smooth geometric rational curves on the produced hypersurface are in bijection with the integral tuples solving a fixed polynomial equation with a single numerical input.
\end{itemize}
\end{theorem}

No bound is imposed on the degree of the curve. The distinction between smooth and singular images is necessary for this construction. It does not prove undecidability of the existence of an arbitrary nonconstant morphism from the projective line. In fact the same cuspidal cubic supplies such a morphism on every produced input.

The argument has four steps. A modified Kummer quotient forces every smooth horizontal rational curve to be a section indexed by integers and two-torsion points. Its vertical rational curves are made cuspidal. A graph of a rational function evaluates an arbitrary polynomial in the integer slopes at one point of a section. A finite morphism with zero differential at selected points destroys smoothness precisely for the unwanted sections. Finally a relative containment estimate puts the projective scheme in a smooth hypersurface without introducing rational curves of any degree.

\section{The elliptic curve and four special fibres}\label{smoothrat2}

Work over $\mathbf Q$, taking geometric points over algebraically closed extensions. Fix
\begin{equation*}
E\ \colon\quad y^2+xy+5y=x^3,\qquad T=(0,0),\qquad P=(2,1).
\end{equation*}
Write $O$ for the origin. The discriminant is $5^3(1-27\cdot 5)$ and $c_4=-119$. We use the elliptic curve facts in \cite{Silverman}. The nonintegral $j$-invariant excludes complex multiplication, so $\operatorname{End}(E)=\mathbb Z$ geometrically. The tangent $y=0$ at $T$ has triple contact, so $T$ has order three. The tangent slope at $P$ is $11/9$, giving $x(2P)=-104/81$. The integral short model
\begin{equation*}
U=36x+3,\qquad V=108(2y+x+5),\qquad V^2=U^3+3213U+281934
\end{equation*}
has nonintegral $U(2P)$, so $P$ has infinite order by Nagell--Lutz.

Let $\lambda:E\to\mathbf P^1=E/\{\pm1\}$ be the quotient, with four branch values $\Delta=\lambda(E[2])$. Choose $r\ge1$. For the simultaneous negation quotient
\begin{equation*}
K=E^{r+1}/\{\pm1\},\qquad (X,Y_1,\ldots,Y_r)\in E^{r+1},
\end{equation*}
the individual quotients define a finite map $\nu:K\to(\mathbf P^1)^{r+1}$. The quotient map $E^{r+1}\to K$ is étale off the images of the two-torsion tuples. Let $x:K\to\mathbf P^1$ denote the first projection.

Choose a sufficiently large $a$ and put $M=\nu^*\mathcal O(a,\ldots,a)$. Since $\nu$ is finite, $M$ is ample and $M\otimes x^*\mathcal O(-4)$ is very ample for large $a$. Let $v=(v_i)$ be embedding sections of this last bundle, let $\delta$ be a binary quartic vanishing precisely on $\Delta$, and set $w_i=\delta(x)v_i$. Take $s$ to be the pullback of the product of the $a$th powers of linear forms vanishing at $\lambda(P)$ in the individual factors. In particular $s$ is nonzero at the image of every tuple of torsion points.

Use the rational map
\begin{equation}
\Psi:K\dashrightarrow\mathbf P^1\times\mathbf P^b,\qquad
 z\longmapsto
 \big(x(z),[s^3:s\,w^{\otimes2}:w^{\otimes3}]\big).
 \label{smoothrate1}
\end{equation}
Tensor powers here just list all products of the indicated number of coordinates. Let $K'$ be the reduced closure of its image, and $x'$ its first projection. Over $\mathbf P^1\setminus\Delta$ the last block recovers the embedding $[v]$ via a Veronese embedding. The map is proper over that base open and an isomorphism onto the corresponding open of $K'$. At any point over $\eta\in\Delta$ with $s\ne0$, \eqref{smoothrate1} is defined and gives the single point $c_\eta=(\eta,[1:0:0])$.

\textbf{Vertical curves.} Every integral rational curve in a fibre of $x'$ is singular at some $c_\eta$. Away from $\Delta$ the fibres are copies of $E^r$ and contain no rational curves. Over $\eta\in\Delta$ consider the graph closure of $[s:w]$ over $K$ first. The map
\begin{equation*}
[S:W]\longmapsto[S^3:S\,W^{\otimes2}:W^{\otimes3}]
\end{equation*}
is everywhere defined on that projective space, so by properness the intermediate graph covers $K'$ after retaining $x$. A point of the special fibre other than $c_\eta$ must have $W\ne0$ and lie above some $z$ with $x(z)=\eta$ and $s(z)=0$. Moreover $[W]=[v(z)]$, by the closed proportionality equations on the intermediate graph. The final block therefore recovers $z$ away from $c_\eta$.

On this locus at least one $Y_i$ equals $P$ or $-P$ upstairs. For a fixed $i$ this subset of the reduced special fibre of $K$ is a copy of $E^{r-1}$. Indeed $X$ is a specified point of order dividing two, and simultaneous negation interchanges the two disjoint slices $Y_i=P$ and $Y_i=-P$. The quotient restricts to an isomorphism from either slice. Thus an integral rational curve off $c_\eta$ projects constantly to this finite union, since its map from the normalization extends to the whole projective line and a map to an abelian variety is constant. For fixed $z$ its image lies in
\begin{equation*}
[S^3:S R^2 v(z)^{\otimes2}:R^3 v(z)^{\otimes3}],
 \qquad [S:R]\in\mathbf P^1.
\end{equation*}
This is a plane cuspidal cubic with cusp $c_\eta$. Any closed integral curve contained in it must be that cubic. This proves the assertion, including any curves introduced by taking the closure in \eqref{smoothrate1}.

\section{Smooth horizontal curves are sections}\label{smoothrat3}

We will take the graph closure $Z$ of a rational map from $K'$ to a fixed cuspidal cubic $D$, regular near every $c_\eta$. For the moment consider any such graph.

First, $Z$ has no smooth vertical rational curves. A vertical rational curve projecting to a point of $K'$ would be a curve in a copy of $D$, hence singular. If its projection is a curve, the projection is a cuspidal cubic singular at $c_\eta$ by Section~\ref{smoothrat2}. Since the graph projection is an isomorphism near $c_\eta$, that cusp remains singular upstairs.

Now let $C\simeq\mathbf P^1$ be a smooth embedded horizontal curve in $Z$, with composite $p:C\to\mathbf P^1$ nonconstant. Invert \eqref{smoothrate1} on the nonspecial fibres. Properness extends the resulting map to $\gamma:C\to K$ with $x\gamma=p$. Wherever $\Psi$ is defined on $\gamma$, its composite agrees with the original projection of $C$ to $K'$ by separatedness.

Normalize $C$ in the quadratic algebra obtained by pulling back the generic double cover $E^{r+1}\to K$ along $\gamma$. It cannot split, since a splitting would give a nonconstant rational lift from $\mathbf P^1$ to an abelian variety. We obtain a connected smooth double cover $\rho:C'\to C$ and a morphism $f:C'\to E^{r+1}$. Branch points can occur only where $\gamma$ maps to an image of a two-torsion tuple. There $s\ne0$, so the point projects to some $c_\eta$ in $K'$. Each of these points has just one lift to $Z$. Because $C$ is \textbf{embedded}, there are at most four branch points. Riemann--Hurwitz gives $g(C')\le1$, and nonconstancy of $f$ excludes genus zero. Thus $g(C')=1$ with exactly four branch points.

Choose a ramification point as origin on $C'$. Its image is a two-torsion tuple. By rigidity, $f$ is a homomorphism translated by this tuple, and its first coordinate $f_X$ is a translated isogeny. Whenever $p$ has value in $\Delta$, the first coordinate of every point above it is two-torsion. The inverse image of torsion under an isogeny is torsion, so all the coordinates of $f$ there are torsion. This proves that $s\ne0$ at every point of $\gamma(C)$ over $\Delta$. In particular the possible indeterminacy of \eqref{smoothrate1} introduces no further cases.

Each of the four special fibres on $C$ consists of a single point, by uniqueness of the lift of $c_\eta$ and injectivity of the embedding. If $h=\deg p$, those fibres contribute $4(h-1)$ to ramification, at most $2h-2$. Thus $h=1$.

The identity $\lambda f_X=p\rho$ now gives $\deg f_X=1$. Identifying $C'$ with $E$ by this coordinate shows that the lift has the form
\begin{equation}
Y_i=[a_i]X+T_i,\qquad a_i\in\mathbb Z,\quad T_i\in E[2].
 \label{smoothrate2}
\end{equation}
Indeed morphisms of elliptic curves are translates of homomorphisms, and the deck transformation acts by simultaneous negation. Conversely every tuple \eqref{smoothrate2} descends to a section of $K'\to\mathbf P^1$, since \eqref{smoothrate1} is defined over all points of the tuple above the special fibres. Whenever the rational map defining $Z$ is defined generically on that section, it lifts uniquely to a section of $Z$ by properness. A section of a separated morphism is a closed immersion.

\section{A graph that evaluates a polynomial on the slopes}\label{smoothrat4}

By the Davis--Putnam--Robinson--Matiyasevich theorem \cite{DPRM}, choose one integer polynomial $G(n,z_1,\ldots,z_r)$ with computably enumerable complete solubility in the integers $z_i$ as $n$ varies over the natural numbers. Natural-number witnesses can be replaced by sums of four squares. Fix $b_0\ge1$ bounding the total degree in the $z_i$.

The nonspecial fibre at $\lambda(T)$ is a copy of $E^r$ by using $X=T$ as the representative. Every section \eqref{smoothrate2} meets it at a point of the finite set $Q$ corresponding to $E[6]^r$. Let $q$ be the point corresponding to all $Y_i=O$. It is rational over $\mathbf Q$, and the section passes through it precisely when
\begin{equation}
T_i=O,\qquad a_i=3z_i\quad\text{for integers }z_i
 \label{smoothrate3}
\end{equation}
for every $i$, since $T$ has order three.

Fix an invariant nonzero differential $\omega$ on $E$ over $\mathbf Q$. Using the étale lift $(T,O,\ldots,O)$ to specify cotangent vectors at $q$, choose functions $t,u_1,\ldots,u_r,v$ regular on an affine open containing $Q$ and all $c_\eta$ such that
\begin{equation*}
t(q)=u_i(q)=0,\quad dt(q)=\omega_X,\quad
 du_i(q)=\tfrac13\omega_{Y_i},\quad v(q)=1,
\end{equation*}
and $t=1,\ v=0$ at every point of $Q\setminus\{q\}$ and every $c_\eta$. These conditions are over $\mathbf Q$. Use an affine chart containing all of the specified points and apply the Chinese remainder theorem to the first infinitesimal neighbourhood of $q$ and the other reduced finite loci. Along each section \eqref{smoothrate3}, $t$ has order one at $q$ and $u_i/t$ has value $z_i$ there. This follows from pullback of invariant differentials by multiplication on $E$.

Use the cuspidal cubic $D$ with normalization
\begin{equation*}
\kappa([a:b])=[a^3:ab^2:b^3].
\end{equation*}
Write $d_0=\kappa([1:0])$ and $d_\infty=\kappa([0:1])$. For the numerical input $n$, let $Z_n$ be the reduced graph closure of
\begin{equation}
\begin{gathered}K'\dashrightarrow D,\qquad
 \kappa\!\left([t^{2b_0+1}:v\,G_n^{\rm hom}(t,u)^2]\right),\\
 G_n^{\rm hom}(t,u)=t^{b_0}G(n,u_1/t,\ldots,u_r/t).
 \end{gathered}\label{smoothrate4}
\end{equation}
This is regular near all four $c_\eta$ and all points of $Q\setminus\{q\}$, where its value is $d_0$. Section~\ref{smoothrat3} applies. Every section \eqref{smoothrate2} meets the domain generically. For one through $q$, the value in its graph extension is exactly
\begin{equation*}
\begin{cases}
 d_0 & G(n,z)=0,\\
 d_\infty & G(n,z)\ne0 .
 \end{cases}
\end{equation*}
Indeed, in the second case the second homogeneous coordinate before $\kappa$ has order $2b_0$ and the first has order $2b_0+1$. In the first case the second has order at least $2b_0+2$, allowing infinite order. This strict separation is the reason for the square and the odd exponent.

\section{Destroying smoothness at a finite set}\label{smoothrat5}

Embed $K'\times D$ in a fixed projective space $\mathbf P^M$. Let
\begin{equation*}
B=\big((Q\setminus\{q\})\times\{d_0\}\big)
 \ \cup\ \{(q,d_\infty)\}
\end{equation*}
as a finite reduced subset defined over $\mathbf Q$, whether or not all these points are on every graph.

There is a finite morphism $\theta:\mathbf P^M\to\mathbf P^J$ to its image, injective on geometric points and an isomorphism onto its image away from $B$, whose differential vanishes at every point of $B$. To construct it, choose a linear form $l$ nonzero on $B$ and a large integer $b$. Use the system of degree-$b$ forms $h$ satisfying $d(h/l^b)=0$ at every point of $B$. Values at the finite set are arbitrary by first-order interpolation for large $b$. Off $B$ this system contains the products of all linear forms with degree-$(b-1)$ forms vanishing to order two on $B$. The latter forms have no base points off $B$ for large $b$, so these blocks recover the original projective coordinates locally, separating all points off $B$ from one another and from $B$. This proves the claimed properties. Properness and finite fibres give finiteness. The condition on derivatives holds in the target chart supplied by $l^b$.

Let $S_n=\theta(Z_n)$ with reduced structure. Every smooth embedded rational curve in $S_n$ lifts to $Z_n$ via the inverse off the finite set, extended by properness from the smooth source. If it passed through $\theta(B)$, the differential of its inclusion into projective space would be zero there by the chain rule, impossible for a closed immersion. Hence it avoids $\theta(B)$ and lifts isomorphically. Conversely a smooth curve in $Z_n$ avoiding $B$ stays smooth and embedded.

By Sections~\ref{smoothrat3} and~\ref{smoothrat4}, the surviving smooth rational curves are exactly the sections \eqref{smoothrate3} satisfying $G(n,z)=0$. All other sections are removed from the smooth-curve problem by their one contact with $B$. There are no vertical smooth rational curves. Distinct tuples give distinct curves because over a general $X$ the simultaneous quotient has a unique representative with that specified first coordinate. All surviving curves are defined over $\mathbf Q$ and isomorphic to $\mathbf P^1$ by the section construction.

\section{A uniform smooth hypersurface}\label{smoothrat6}

Embed the $S_n$ in their common projective space and adjoin a fixed cuspidal plane cubic in a disjoint linear block, obtaining $S_n^+\subset\mathbf P^q$. This adds no smooth rational curve, since an integral curve in the union lies in one member. All dimensions and ambient spaces used so far are independent of the numerical input $n$.

The equations of $S_n^+$ are effectively obtainable with a uniform degree bound for generators of the ideal sheaf. Here are details about uniformity. All auxiliary data before \eqref{smoothrate4} and in the pinching morphism are fixed rational algebraic data. Graph closure in \eqref{smoothrate4} can be computed by eliminating on a dense affine open where $t\ne0$ and the functions are defined. This open is independent of $n$. The output is the scheme-theoretic closure of the graph on that reduced integral open, hence reduced and integral. One can directly eliminate for the image under $\theta$ on the same open. Use the affine cone with an extra scalar for homogeneous coordinates, and inverse variables for nonvanishing denominators. Taking closure gives the projective image because $\theta$ is proper. A fixed union is given by ideal intersection, also by elimination.

For uniformity, perform the finite Gröbner basis computations over $\mathbf Q(n)$ with an elimination order, recording every nonzero coefficient used as a divisor or leading coefficient during the algorithm. Outside the zeros and poles of finitely many nonzero univariate polynomials the same computations specialize, giving the elimination ideals of the specialized data. There are only finitely many exceptional integer inputs, which can be processed separately. Thus one common degree $\ell$ suffices to generate the twisted ideal sheaf of every $S_n^+$ by degree-$\ell$ forms, by multiplying lower-degree generators by monomials.

We now apply Theorem~\ref{main} to $S_n^+$. Let $N>2q$ with $N\ge5$. Take $a=\ell$ as above and choose $m$ at least $\binom{N+a}{a}+5N+2$. A basis of the degree-$a$ equations of $S_n^+$ has at most $\binom{N+a}{a}$ elements, so this $m$ works for every $n$. Set $g_0=1$, $\lambda=1$ and take any fixed $d$ as in \eqref{largeD}. Section~\ref{effective} gives an algorithm to construct a rational equation in each case. The linear inclusion is fixed, so the added plane cubic is literally the same curve in the same coordinates. Every geometric rational curve of the hypersurface lies in $S_n^+$, by Theorem~\ref{main}(i).
Consequently all smooth rational curves on the computed hypersurface are precisely the surviving sections of Section~\ref{smoothrat5}. Including the fixed cubic ensures geometric rational curves exist even on negative instances. The construction is uniform in the numerical input with fixed $N,d$, and adjunction gives ampleness of the canonical bundle.

\section{Complexity and scope}\label{smoothrat7}

For the upper bound enumerate curve degrees. In each degree, tuples of homogeneous binary forms without common zero, satisfying the input equation, parametrize maps. Injectivity on geometric points and nonzero differential everywhere are expressible over algebraically closed fields by quantifier elimination. For a proper map of a smooth curve these conditions give a closed immersion. Thus existence of a smooth embedded rational curve is computably enumerable. The reduction proves completeness. It also rules out a recursive upper bound for the least degree of a successful smooth rational curve in terms of the input equation length on this fixed-dimensional, fixed-degree family.

The following distinction is central. The pinching in Section~\ref{smoothrat5} can turn smooth rational curves into singular ones, so it need not destroy their parametrizations. The theorem concerns closed \textbf{smooth} rational curves. It does not address absence of all rational images or Brody hyperbolicity.

\chapter{Incidence on a fixed hypersurface}\label{incidence}

The decision problem in Chapter~\ref{smoothrat} varies the equation of the hypersurface. We can instead hold the hypersurface fixed and vary a point of a cubic, or a pair of points already joined by two lines. This gives a way of measuring how much is lost in passing from smooth embedded curves to the compactified mapping problem. We also give a one-parameter version of the varying equation, with an exact description at \emph{every complex parameter} of a nonempty Zariski open.

Throughout this chapter $E,T,K',q,Q,c_\eta$ have the meanings of Chapter~\ref{smoothrat}. We use the sections of \eqref{smoothrate2} and, when passing through $q$, the integer vector of \eqref{smoothrate3}. The number $r$ of later elliptic factors is chosen to accommodate the integer variables of a fixed polynomial.

\section{One more jet}

\begin{lemma}\label{jet2}
One can choose the functions $t,u_1,\ldots,u_r$ of Section~\ref{smoothrat4} so that on every section through $q$ with slopes $3z_i$,
\[
 t\ \text{is a uniformizer},\qquad
 u_i/t=z_i+O(t^2).
\]
Here the remainder means divisibility in the completed local ring of the section. The choices are independent of the integer vector.
\end{lemma}
\begin{proof}
Choose formal primitives of the invariant differential $\omega$ at $T$ and at $O$, each with constant term zero. They exist over $\QQ$ by integrating formal power series in a rational local parameter in characteristic zero. At the chosen lift of $q$, the quotient map is \'etale with identical residue fields, and $K$ and $K'$ are locally isomorphic over this nonspecial fibre. Their completed local rings therefore permit these series as coordinates.

Prescribe $t$ modulo the cube of the maximal ideal to agree with the first primitive at $T$, and $u_i$ to agree with one third of the primitive at $O$ on the $i$th later factor. Use the Chinese remainder theorem on an affine containing the same finite set as before, preserving $t=1$ at $Q\setminus\{q\}$ and at the four $c_\eta$. A section in question lifts formally with $Y_i=[3z_i]X$. Pulling back the $i$th primitive along this lift gives exactly $3z_i$ times the first primitive, by equality of derivatives and zero constant terms. Thus $u_i-z_it$ vanishes to order at least three, and the derivative of $t$ is nonzero. Division proves the claim.
\end{proof}

For any polynomial $G$ of total degree at most $b$ we use
\[
 G^{\mathrm{hom}}(t,u)=t^bG(u_1/t,\ldots,u_r/t).
\]
The lemma gives $G(u/t)=G(z)+O(t^2)$ on each of the sections. This extra order lets the value of a rational map distinguish a failed equation from an arbitrary prescribed finite output. A first-order calculation alone would leave an uncontrolled constant after the division by $t$ below.

\section{All affine marks on a cubic}

\begin{theorem}\label{singlemark}
For each computably enumerable set $W\subseteq\ZZ$ there are a smooth projective hypersurface $H/\QQ$ with ample canonical bundle and a plane cuspidal cubic $D_0\subset H$ with normalization $\kappa_0:\PP^1\to D_0$ over $\QQ$ such that for \emph{all} $y\in\CC$,
\[
 \kappa_0([1:y])\ \text{lies on a smooth embedded rational curve in }H_\CC
 \quad\Longleftrightarrow\quad y\in W .
\]
Every successful curve through one of these affine marks is defined over $\QQ$ and isomorphic over $\QQ$ to $\PP^1$. Every affine mark is smooth on $D_0$.
\end{theorem}
\begin{proof}
Use \cite{DPRM} to choose $G(j,w)$ over $\ZZ$ with $j\in W$ equivalent to existence of an integral $w$ satisfying $G(j,w)=0$. For signed input one may encode $j$ by a difference of two naturals, include the equality in the Diophantine system and combine equations by sums of squares over the integers. We make no use of that sum-of-squares equivalence for complex witnesses. The geometry has already forced integral slopes before the polynomial is tested.

Take $z=(j,w)$ and $b\ge\max(1,\deg G)$. Use the plane cubic $D$ parametrized this time by
\[
 \kappa([a:b'])=[a^3:a^2b':(b')^3].
\]
Its equation in coordinates $[A:B:C]$ is $B^3=A^2 C$ and its only singularity is $[0:0:1]$. Consider the reduced graph closure $Z$ of the rational map
\begin{equation}\label{singleformula}
 K'\dashrightarrow D,\qquad
 \kappa\big([t^{b+1}:t^b u_1+G^{\mathrm{hom}}(t,u)]\big).
\end{equation}
The first coordinate before $\kappa$ is a unit near all $c_\eta$. Section~\ref{smoothrat3} therefore excludes smooth vertical rational curves and forces any smooth horizontal one to be a section. Every section through $q$ meets the domain generically, since $t$ vanishes simply there. Over $q$ the value of its unique lift is computed from the affine ratio
\[
 \frac{u_1}{t}+\frac{G(u/t)}{t}
   =j+\frac{G(j,w)}{t}+O(t).
\]
It is the affine value $j$ for a successful tuple. Otherwise the ratio has a pole and the value is the cusp. This gives the exact finite output, with no sign or reality restriction on the proposed mark.

Embed $K'\times D$ by a very ample embedding of $K'$ and the plane embedding of $D$, followed by Segre. Take the reduced union
\[
 S=Z\cup D_0,\qquad D_0=\{q\}\times D .
\]
The second component is a plane cubic under this embedding. Any smooth integral rational curve in $S$ must lie in $Z$, because a closed integral curve lying in $D_0$ would equal the singular curve itself. A curve through an affine mark must consequently be a lifted section through $q$. Conversely a successful tuple gives a section and hence a closed immersion into the graph. The sections with slopes $3z_i$ have no two-torsion translations and are defined over $\QQ$, including their unique graph lifts. Put $S$ into a smooth hypersurface by Theorem~\ref{main}. All geometric rational curves of $H$ lie in $S$, and the linear enlargement preserves the plane of $D_0$. This proves the equivalence.
\end{proof}

Taking a computably enumerable complete subset of $\NN$ gives the asserted decision problem for a single moving rational point. Its bit length in the given parametrization is linear up to an additive constant in the input bit length, after fixed coordinates have been chosen. A parametrization of the cubic itself passes through every tested point. In particular a point need not be detected by smooth rational curves even when its membership in a fixed degree-three rational image is automatic.

Taking $W=\NN$ gives a different consequence. Expand the real field by the real points of the union of smooth geometric rational curves in $H$. Pullback by the affine parametrization gives exactly the naturals. Conversely for each fixed degree the binary-form test of Section~\ref{smoothrat7} with a marked image gives a constructible condition over $\QQ$ on the point. Its truth on real Cauchy codes is arithmetical, and so is the existential quantifier over the degree. The same coding argument as in Section~\ref{walk7} gives the Turing degree of standard second-order arithmetic truth for this expansion.

\section{Two points already joined by two lines}

\begin{theorem}\label{twomarks}
Let $k\ge1$ and $W\subset\ZZ^k$ be computably enumerable. There are a smooth hypersurface $H/\QQ$ with ample canonical bundle, a linear subspace $L=\PP^k$ and a rational point $o\notin L$ on $H$ such that for every $z\in\CC^k$,
\[
 \begin{gathered}
 \text{some smooth rational curve in }H_\CC\text{ contains }o
          \text{ and }[1:z]\in L\\
 \Longleftrightarrow\quad z\in W.
 \end{gathered}
\]
In every case two lines in $H_\CC$ connect these points through one fixed intermediate rational point. Both lines are defined over $\QQ$ for rational marks, as are all successful smooth rational curves for the tested pairs.
\end{theorem}
\begin{proof}
Choose $G(z_1,\ldots,z_r)$ of degree at most $b$ with $b\ge1$ whose integer zeros project in the first $k$ positions to $W$. Use the reduced graph closure $Z$ of
\[
 K'\dashrightarrow\PP^1\times\PP^k,\qquad
 \big([t^b:G^{\mathrm{hom}}(t,u)],\ [t:u_1:\cdots:u_k]\big).
\]
The graph is isomorphic to $K'$ near each $c_\eta$ under projection. The horizontal argument of Section~\ref{smoothrat3} uses only this property and the isomorphism to the quotient on the base open for $K'$. It still applies to smooth horizontal curves in $Z$. Vertical curves may now be smooth, but cannot contain two points over distinct base values.

Take $o$ to be the unique graph lift of $c_{\lambda(O)}$ and
\[
 L=\{q\}\times\{[1:0]\}\times\PP^k.
\]
These have distinct base values $\lambda(O)$ and $\lambda(T)$. Use a Segre embedding as above, keeping both projective factors linear. Choose a rational point $p_\infty$ at infinity in $L$ and let $\ell$ be the line spanned by $o,p_\infty$. The reduced union $S=Z\cup L\cup\ell$ contains every mark and has the required two-line connections via $p_\infty$. An irreducible curve through $o$ and an affine mark cannot lie in $L$ or $\ell$, since $o\notin L$ and $\ell\cap L=\{p_\infty\}$. Hence it lies in $Z$ and is horizontal.

Such a smooth rational curve is a section. Meeting the fibre at $q$ forces \eqref{smoothrate3}, with integer slopes recorded by some $z'\in\ZZ^r$. On that section the value of the graph at $q$ is
\[
 \big([1:G(z')],\ [1:z'_1:\cdots:z'_k]\big).
\]
This must give the mark. Conversely every solution with the prescribed first coordinates lifts to a section through the mark and also through $o$, since over $\lambda(O)$ all torsion tuples in question map to $c_{\lambda(O)}$. The section is defined over $\QQ$. Apply Theorem~\ref{main} to $S$ as before.
\end{proof}

For $k=1$ and a complete set, the two-point evaluation problem for connected stable maps already has a positive answer in degree two for every input. Glue the two lines at $p_\infty$ with the given points as markings. Both components are mapped isomorphically to their images, so stability holds. There is no recursive upper bound on the least degree of a smooth embedded witness on affirmative inputs in terms of input length. Such a bound and elimination in each degree would decide membership in $W$.

\section{The complete locus in a one-parameter family}

\begin{theorem}\label{familyinc}
For every computably enumerable $W\subset\ZZ$ there is a nonempty open $U\subset\mathbb A^1_{\QQ}$ and a smooth projective family of smooth hypersurfaces $\mathcal H\subset\PP^N\times U$ of one degree $d>N+1$ with the same fixed cuspidal cubic in every fibre and
\[
 \{\tau\in U(\CC):\mathcal H_\tau\text{ contains a smooth rational curve}\}
   =W\cap U(\CC).
\]
\end{theorem}
\begin{proof}
Keep the polynomial $G(j,w)$ for $W$, and take the functions of Lemma~\ref{jet2} with $v$ as in Section~\ref{smoothrat4}. Put
\[
 R_\tau=t^b(\tau-u_1/t+tG(u/t)).
\]
This is polynomial in the local functions for $b\ge\max(1,\deg G)$. Return to the normalization convention of Section~\ref{smoothrat4}, with $d_0=\kappa([1:0])$ and $d_\infty=\kappa([0:1])$. Use the graph map
\[
 \kappa\big([t^{2b+3}:vR_\tau^2]\big).
\]
At every $c_\eta$ and every point of $Q\setminus\{q\}$ its value is $d_0$. On the section indexed by $(j,w)$ through $q$ we have
\[
 R_\tau=t^b\big(\tau-j+tG(j,w)+O(t^2)\big).
\]
The order of $vR_\tau^2$ is $2b$ when $\tau\ne j$, and $2b+2$ when $\tau=j$ and $G(j,w)\ne0$. It is at least $2b+4$ in the remaining case, allowing infinite order. Thus the lifted value is $d_0$ exactly for $\tau=j$ and $G(j,w)=0$, and otherwise $d_\infty$. The same morphism $\theta$ as in Section~\ref{smoothrat5} kills smoothness over $Q\setminus\{q\}$ and at $(q,d_\infty)$. There are no smooth vertical rational curves. Add the fixed cubic in the disjoint block.

Perform the graph and image eliminations over $\QQ(\tau)$ as in Section~\ref{smoothrat6}. Outside the finitely many zeros and poles of coefficients needed during those computations, the same generators describe the specialized schemes. This assertion holds at geometric parameters as well. It follows by retaining the leading terms, all division steps and the reductions of the finitely many critical pairs in the Gr\"obner basis computation. The dense chart with $t\ne0$ works in each fibre. Multiplication by monomials then gives generators of one degree for every parameter on the open.

Use Theorem~\ref{main} over $\QQ(\tau)$ for the resulting generic scheme. One may use fixed rational linear forms and repeated generators. The nonzero coefficients, discriminant and incidence conditions used in the construction persist after a further finite exclusion. Clear denominators. On the resulting open the equation defines a smooth projective family by the relative Jacobian criterion, and the proof of confinement applies pointwise to every complex fibre. This gives exactly the stated locus.
\end{proof}

For infinite $W$ this locus is countable and Zariski dense. It is not constructible, since an infinite constructible subset of the complex affine line contains a nonempty open. The family therefore distinguishes geometric generic absence from absence on any open set of complex parameters.

\begin{corollary}\label{polytime}
There exists one polynomial $F(u;X)$ with integral coefficients, homogeneous of fixed degree in $X$, defining a smooth hypersurface for every integer $u\ge0$, such that existence of a smooth geometric rational curve on that fibre is computably enumerable complete under polynomial-time many-one reductions in binary notation.
\end{corollary}
\begin{proof}
Use a computably enumerable language $A$ complete under polynomial-time reductions, for example acceptance of a word by a coded Turing machine, with the machine description self-delimiting. Let $W$ consist of the positive integers with binary expansion $1w$ for $w\in A$. Apply Theorem~\ref{familyinc}. Choose an integer $a\ge0$ larger than every nonnegative integer outside $U$. Use the parameter $\tau=a+u$ and clear fixed rational denominators in the polynomial family. All nonnegative integer fibres are smooth. For input $w$ with value of $1w$ at least $a$, subtract $a$ from that value. The finitely many remaining cases can be assigned fixed yes and no instances by a finite table, which exists because $A$ and its complement are infinite. Evaluation of a fixed polynomial list takes polynomial time in binary length, and the upper bound follows by enumerating degree and testing closed immersions. This is a fixed-family assertion with no numerical optimization of $N$.
\end{proof}

\chapter{The arithmetic input}\label{heights}

This chapter begins the conditional part of the paper. Its goal is a height estimate for every minimal vanishing sum of bounded length and bounded algebraic degree. It is important to include points in exceptional subvarieties. Omitting even one of those subvarieties could leave unwanted solutions of the hypersurface equation.

\section{Absolute normalizations}

Let $K$ be a number field. At a finite place $v$ normalize the discrete valuation $\ord_v$ to have value group $\ZZ$ and put
\[
 \lambda_v=\frac{\log\#\kappa(v)}{[K:\QQ]},\qquad
 \delta_K=\frac{\log|\operatorname{Disc}(K)|}{[K:\QQ]} .
\]
For a tuple $z$ with entries in $K$, not all zero, set
\[
 h([z])=\frac1{[K:\QQ]}\sum_{\sigma:K\hookrightarrow\CC}
          \log\max_i|\sigma z_i|-\sum_{v\ \mathrm{finite}}\lambda_v
          \min_i\ord_v(z_i),
\]
using $\ord_v(0)=+\infty$. The product formula makes this independent of a common scaling. Extension of the number field preserves $h$, by the local degree formula. Write $h(u)=h([1:u])$ for a scalar. For nonzero entries define
\[
 \operatorname{rad}_K(z)=\sum_{v:\,\exists i,j,\ \ord_v(z_i)\ne\ord_v(z_j)}
                  \lambda_v
\]
with the sum over finite places. A scalar $u\ne0$ has finite-place support of total weight at most $2h(u)$, since its positive and negative orders separately have weighted sum at most $h(u)=h(1/u)$. Powers do not increase support.

We use the standard Weil height machine \cite{HS}. In particular, a tuple of fixed multihomogeneous polynomials has projective height at most the sum of its block degrees times the input heights plus $O(1)$ wherever it gives a point. For ambient tuples this follows from the maximum norm estimate at each place, using the ultrametric inequality at finite places. All but finitely many nonarchimedean coefficient costs vanish. Heights of line bundles on projective varieties are taken up to bounded functions. An effective divisor has height bounded below away from its support. Ample heights are bounded below and dominate any given line bundle height up to a constant factor and a bounded term. The latter assertion follows by taking a high tensor power of the ample bundle tensored with the inverse of the given bundle.

\begin{lemma}\label{basefield}
For fields $F\subset K$ and a tuple defined projectively over $F$ with nonzero entries,
\[
 \delta_F+\operatorname{rad}_F(z)\le
 \delta_K+\operatorname{rad}_K(z).
\]
\end{lemma}
\begin{proof}
Scale the tuple into $F$. A place contributing to the radical downstairs contributes at every place above it. Writing $e_w,f_w$ for the indices over $v$, its loss in normalized weight is
\[
 \lambda_v\left(1-\frac{\sum_{w\mid v} f_w}{[K:F]}\right)
 =\frac{\lambda_v}{[K:F]}\sum_{w\mid v} f_w(e_w-1).
\]
The exponent of the different is at least $e_w-1$. The discriminant formula in towers gives the required compensation, after summing over the contributing places. All other contributions of the relative discriminant are nonnegative.
\end{proof}

\begin{lemma}\label{disc}
Let $K=\QQ(t,P)$ for two projective tuples of fixed lengths and suppose $[K:\QQ]\le b$. Then
\[
 \delta_K\ll_b 1+h(t)+h(P)
\]
with dependence also on the lengths. The same conclusion holds for a single tuple.
\end{lemma}
\begin{proof}
Divide each tuple by one nonzero coordinate. Each resulting scalar has height at most the height of its original tuple. A linear combination $\alpha$ of these scalars with nonnegative integer coefficients bounded by $b^2$ generates $K$. Indeed any two distinct embeddings differ on at least one scalar. The product of the resulting nonzero linear differences in the coefficients is a nonzero polynomial of degree at most $\binom b2$. It cannot vanish on the whole indicated grid, by univariate interpolation in each variable. Distinct conjugates then give primitivity. The elementary height inequalities give $h(\alpha)\ll_b 1+h(t)+h(P)$.

If $n=[K:\QQ]>1$, take the primitive integral minimal polynomial with positive leading coefficient $a$. Its Mahler measure is $\exp(nh(\alpha))$, by the product formula and the nonarchimedean Gauss norm of the primitive polynomial. In particular $a\le\exp(nh(\alpha))$. Now $\beta=a\alpha$ is integral by substitution in the polynomial, and $h(\beta)\le(n+1)h(\alpha)$. The discriminant of the order $\ZZ[\beta]$ dominates the absolute field discriminant in absolute value. For each of its conjugate differences use
\[
 |\beta_i-\beta_j|\le2\max(1,|\beta_i|)\max(1,|\beta_j|).
\]
The logarithm of the squared product is at most $n(n-1)\log2+2(n-1)n h(\beta)$. Divide by $n$. Degree one is immediate.
\end{proof}

\section{Precisely what is assumed}

For a smooth projective integral $X/\QQ$ and a reduced divisor $\Delta$ with geometric simple normal crossings, choose a proper model and the closure of the boundary off finitely many primes. Write $N_F^{(1)}(\Delta,x)$ for the sum of $\lambda_v$ over good finite places of $F$ where $x$ reduces into that boundary. Count a place once even at a crossing. Models agree after discarding finitely many primes, whose total possible contribution is bounded independently of $F$.

\begin{hypothesis}[Truncated height inequality]\label{vojhyp}
For such $(X,\Delta)$, any ample line bundle $A$, integer $b\ge1$ and rational $\epsilon>0$, there are a proper closed subset $Z$ containing $\Delta$ and a constant $c$ such that
\begin{equation}\label{trunc}
 h_{K_X+\Delta}(x)
 \le \delta_F+N_F^{(1)}(\Delta,x)+\epsilon h_A(x)+c
\end{equation}
for every algebraic point outside $Z$ with $F=\QQ(x)$ and $[F:\QQ]\le b$. Here $K_X$ denotes the canonical class. Integrality is over $\QQ$, with no requirement of geometric integrality.
\end{hypothesis}

This is a restricted form of a conjectural inequality of Vojta \cite{Vojta}. In the December 11 version of \cite{OAI}, Theorem A states a stronger effective inequality. Specialize its ground field to $\QQ$, use projective $X$, take its big bundle to be ample and forget effectivity. Its normalized absolute discriminant and contact count are those in \eqref{trunc}. The assertion about the exceptional set for that theorem suffices. We do not need a proposed description of the exceptional locus or an effective non-density theorem.

The bounded-degree clause of statement 24 in the collection associated with Alp\"oge's announcement of work with Claude \cite{Alp} also gives the displayed inequality with the indicated geometric conventions. In particular it is the error term of formula (46) of that account that is relevant. If one uses a formulation only for geometrically integral varieties over number fields, one can take the field of constants of a smooth integral projective model as base field. The model is geometrically integral over that field in characteristic zero, and every point field over $\QQ$ contains the corresponding copy of the constants. Fixed-field changes of normalization add only bounded terms when the inequalities are written in absolute heights.

We treat the preprint and the announced statements as conditional inputs. The deduction below uses the assertion of Hypothesis~\ref{vojhyp} explicitly. It does not verify either proof, assume the accuracy of a formal transcription, or use a claim about the verification status of any proof. Qualitative non-density of rational points on varieties of general type alone would not supply the estimates that follow.

\section{The logarithmic Gauss map}

Fix $s\ge3$. In $\PP^{s-1}$ let $X_s$ be $\sum_{i=1}^s z_i=0$, and let $D_s$ be its reduced coordinate boundary. Say that a point is minimal if all coordinates are nonzero and no nonempty proper subset has zero sum. Denote the open set of these points by $U_s$. We need the following unconditional geometric fact.

\begin{lemma}\label{logbig}
Suppose $Y\subset X_s$ is an integral complex projective subvariety of dimension $p>0$ meeting $U_s$. Let $\nu:\widetilde Y\to Y$ be a smooth projective resolution such that $\Delta=(\nu^{-1}D_s)_{\red}$ is a simple normal crossings divisor. Then $K_{\widetilde Y}+\Delta$ is big.
\end{lemma}
\begin{proof}
Work first on the smooth torus locus of $Y$. Divide by $z_s$, writing $x_i=z_i/z_s$ for $i<s$ and $x_s=1$. Translation to the identity in the torus identifies the tangent spaces with $p$-planes in $\CC^{s-1}$ by the differentials $dx_i/x_i$. Denote the resulting map to the Grassmannian by $\tau$.

If a general fibre had positive dimension, through a general point there would be an irreducible curve in its closure generically in that fibre. This follows by slicing a positive-dimensional component through the point in the constant fibre dimension locus. On the smooth complete model of the curve some $x_i$ is nonconstant, hence has a zero or pole. At such a point take the vector $u$ of orders of all the $x_i$, $i<s$. It is a nonzero integral vector. If $V$ is the constant translated tangent plane on the curve, any linear functional annihilating $V$ gives a linear combination of the $dx_i/x_i$ restricting to zero. Its residue annihilates $u$, so $u\in V$.

For each fixed nonzero integral vector the condition of containing it is closed in the Grassmannian. We have covered a nonempty open of the domain by countably many such inverse images. An irreducible complex variety cannot be covered by countably many proper closed subvarieties. For example, restrict to an affine open with a finite dominant map to affine space and use the dimension bound for the images. For affine space, choose coordinates algebraically independent over the countable field generated by the coefficients of one nonzero equation for each proper subset. Thus some fixed $u\ne0$ is tangent in translated coordinates on a dense open.

Set $u_s=0$. The derivation $\partial x_i=u_i x_i$ preserves the Laurent ideal of the torus part of $Y$, since it is tangent on a dense smooth open. Applying its powers to $\sum x_i$ gives
\[
 \sum_{\omega}\omega^j\left(\sum_{i:u_i=\omega}x_i\right)=0,
 \qquad 0\le j<\#\{\omega\},
\]
where the zeroth row has all coefficients one and $\omega$ ranges over the distinct weights. The matrix is Vandermonde and invertible. There are at least two weights, so a proper subsum vanishes identically. This contradicts $Y\cap U_s\ne\varnothing$. Hence $\tau$ is generically finite onto its image.

On $\widetilde Y$ all the $x_i$ have divisors supported on $\Delta$. Locally they are units times monomials in boundary parameters, with integral exponents. Their logarithmic differentials are sections of $\Omega^1_{\widetilde Y}(\log\Delta)$. The wedges of $p$ such sections belong to $K_{\widetilde Y}+\Delta$. Their projective coordinates are those of $\tau$ under the Pl\"ucker embedding, since the wedges are the maximal minors of the logarithmic differential matrix. The corresponding linear system has image of dimension $p$, proving bigness.
\end{proof}

\section{Removing exceptional subvarieties}

\begin{proposition}[Conditional radical bounds]\label{radbound}
Assume Hypothesis~\ref{vojhyp}. For fixed $s\ge2$ and $b$ there exists $C_{b,s}$ such that, for every number field $K$ of degree at most $b$ and every minimal vanishing sum of $s$ nonzero entries in $K$,
\begin{equation}\label{many}
 h([z])\le C_{b,s}\big(1+\delta_K+\operatorname{rad}_K(z)\big).
\end{equation}
For $s=3$ one has, more precisely,
\begin{equation}\label{three}
 h([z])\le \tfrac{21}{20}\big(\delta_K+\operatorname{rad}_K(z)\big)+O_b(1).
\end{equation}
\end{proposition}
\begin{proof}
Two terms give a fixed point. For three terms $X_3$ is a projective line with three distinct boundary points. The log canonical bundle has degree one and is the hyperplane bundle. In coordinates locally scaled to have minimum valuation zero, reduction into $D_3$ is exactly inequality of valuations. Apply \eqref{trunc} with $A=\OO(1)$ and $\epsilon=1/21$. Move the height term to the left. The exceptional set is finite and off the boundary its heights are bounded. Lemma~\ref{basefield} permits the use of $K$ even when the projective point is defined over a smaller field.

For general $s$, argue by induction on the dimension of an integral closed $\QQ$-subvariety $Y\subset X_s$ meeting $U_s$, starting with the trivial case of finite support. Resolve the pair in characteristic zero \cite{Hironaka}, obtaining a projective smooth model with reduced inverse image of the boundary a geometric simple normal crossings divisor. Each geometric component meets the indicated open generically, since the components are conjugate. Lemma~\ref{logbig} makes the log canonical bundle $L$ big. Bigness can be checked after scalar extension by growth of the spaces of sections.

Take $A$ very ample upstairs. By the Kodaira lemma there is $m>0$ such that $mL-A$ has a nonzero section. Away from its zero divisor
\[
 h_L\ge m^{-1}h_A-O(1).
\]
Use \eqref{trunc} upstairs with $\epsilon=1/(2m)$. Off the new exceptional set we get
\[
 h_A\le 2m\big(\delta_F+N_F^{(1)}(\Delta,x)\big)+O(1).
\]
The pullback of the hyperplane height on $Y$ is bounded above by a fixed multiple of $h_A$ plus a constant. Remove also the closed subset where the resolution fails to be an isomorphism. On the remaining open the lift has exactly the field $F$ of the original point. After excluding finitely many primes the model morphism takes the boundary into the coordinate divisor, by spreading out the inclusion of supports. Every counted contact upstairs therefore gives a place of the radical downstairs, and the excluded primes contribute at most a bounded amount.

The complements of these good opens, including the images of proper exceptional sets on the resolution, lie in a proper closed subset of $Y$, by properness and the dimension bound. Apply induction to its finitely many integral components meeting $U_s$. Taking a maximum gives one constant on $Y$. Start with $Y=X_s$, and finish by Lemma~\ref{basefield}.
\end{proof}

The distinction between \eqref{many} and \eqref{three} will matter. In controlling ratios along a forest, any fixed loss can be paid for by the exponent $D$. To force a large supply of primes of order exactly one in a prescribed expression, the coefficient of the radical must be controlled more closely. Only the three-term case requires that control.

\chapter{Prescribing points and maps in families}\label{uniform}
\noindent\emph{All arithmetic conclusions of this chapter assume Hypothesis~\ref{vojhyp}.} The geometric open conditions on the coefficient data will also be used in Chapter~\ref{sim}.

Call a characteristic-zero field $E$ admissible for $b$ if
\begin{equation*}
[E : \mathbb Q(s_1,\ldots,s_j)]\le b
\end{equation*}
for some algebraically independent tuple of any finite length, including zero. In particular, the coefficients of equations over such a field may themselves be functions of several variables.

\begin{theorem}\label{thm:uniform}
Fix $b,r,q,a\ge1$ and $n>2q$. Let $t$ be the concatenated coefficient list of $r$ forms of degree $a$ on $\mathbb P^q$, with one additional dummy coordinate, viewed as homogeneous coordinates on $\mathbb P^s$. Let $W_t$ be their common zero scheme. For all sufficiently large $d$ there is a single bihomogeneous equation with integer coefficients
\begin{equation*}
H(t,X)=0,\qquad X\in\mathbb P^n,\qquad\deg_X H=d
\end{equation*}
such that for every admissible field $E$ and every $t\in\mathbb P^s(E)$ the hypersurface is smooth, contains $W_t$ scheme-theoretically in the standard linear subspace, and
\begin{equation*}
H_t(E)=W_t(E).
\end{equation*}
We make an existence assertion under Hypothesis~\ref{vojhyp}. No choice of affine chart, clearing of denominators or coefficient bound enters the evaluation. The dummy coordinate permits all input forms to be zero.
\end{theorem}

\begin{corollary}[Preservation of sections]\label{cor:uniform}
Let $Z\subset B\times\mathbb P^q$ be any closed subscheme, with $B$ projective over $\mathbb Q$. There is an open $B^\circ\subset B$, containing $B(E)$ for every admissible $E$, and a smooth family of hypersurfaces in $\mathbb P^n$ over $B^\circ$ containing $Z|_{B^\circ}$ and having exactly its $E$-points for all such $E$. In particular if $B$ is integral with admissible function field, this keeps \textbf{all rational sections}, and does so simultaneously on every integral dominant base change with admissible function field.
\end{corollary}

Indeed after embedding $B$ projectively, use finitely many bihomogeneous generators with both degrees raised to common values by taking all monomial multiples. Use positive degree in the fibre. Their coefficient forms on $B$ may have common zeros. Append identically zero fibre equations if needed, and for the dummy coordinate issue use the following equivalent variant of the theorem. Allow \textbf{any finite list} of dummy coordinates ignored by the input equations. Append all monomials of the common base degree as these coordinates. This gives a morphism to the parameter space. Pull back $H$ and take the open where its fibre discriminant is nonzero. The Jacobian criterion gives smoothness there. Sections at the generic point are rational sections, giving the last assertion.

\section{A rational function uniformly expanding height}\label{uniform1}

Use the notation of Chapter~\ref{heights}. The estimates we need are the following, for every fixed length $m\ge3$ and absolute degree bound $b$. For a tuple $z$ giving a minimal vanishing sum in $K$ with $[K:\mathbb Q]\le b$ we have
\begin{equation}
h([z_1:\cdots:z_m])\le
 C_{b,m}\big(1+\delta_K+\operatorname{rad}_K(z)\big).
 \label{uniforme1}
\end{equation}
For length three we also have the sharper coefficient $21/20$ in front of the discriminant and radical with an additive constant. We use the discriminant bound from Lemma~\ref{disc} over the fields of definition of both a parameter and a parameter-point pair.

For any prescribed $A>0$, construct a rational function $U$ on $\mathbb P^s$ over $\mathbb Q$ which is finite and nonzero at every point of degree at most $b$ and satisfies
\begin{equation}
h(U(t))>A(1+h(t)) \label{uniforme2}
\end{equation}
there. Choose $l>bs$ and put $F=\sum_{j=0}^s 2^j t_j^l$. At any place over 2 the nonzero summands have distinct orders modulo $l$, so $F$ is nonzero. Form a list $x_i$ consisting of $1,2$ followed by every $t_jt_k^{l-1}/F$ (take $l\ge2$). Write $h_x=h([x_i]_i)$. Then $h_x\ge\log 2$ and $h_x\ge h(t)$ by retaining a column with $t_k\ne0$.

Take
\begin{equation*}
U=\sum_{i=0}^{m-1}2^i x_i^L
\end{equation*}
for $L>b m$. Again no sum of nonzero summands vanishes by the 2-adic orders. Thus the relation with $-U$ appended is minimal after dropping zeros. Its projective height is at least $L h_x-O_m(1)$ by keeping the original summands. Its radical is at most $2m h_x+2h(U)+\log 2$, using the entry $1$. Apply \eqref{uniforme1} over $\mathbb Q(t)$, with its discriminant bounded as above. This gives
\begin{equation*}
L h_x\ll 1+h_x+h(U)
\end{equation*}
with constants independent of $L$. Since $h_x$ is bounded below and dominates $h(t)$, choosing $L$ large proves \eqref{uniforme2}. The numerator and denominator of $U$ have the same degree and the displayed denominator $F^L$ never vanishes on our test points.

\section{A fixed linear system}\label{uniform2}

Use the $r$ equations and all products of a normal coordinate $X_{q+1},\ldots,X_n$, a monomial of degree $a-1$ in $X$, and one coordinate $t_j$, including every dummy coordinate. Repeat each form $5n+2$ times to get $Q_i$, $1\le i\le m$. All have bidegree $(1,a)$. Choose integral linear forms $L_i(X)$ with any $n+1$ independent and with the following property. No projective line supports a forest of $2n-1$ edges on the indices for which the used restrictions are nonzero and proportional along the edges. For a fixed line the restrictions are free binary forms. Rooting each tree, each child costs one dimension by proportionality to its parent. Lines vary in dimension $2n-2$, so the closure of the bad locus is proper for each forest. There are finitely many, and elimination finds suitable forms.

For $D=d-a>0$ use
\begin{equation}
G=\sum_i c_i Q_i L_i^D. \label{uniforme3}
\end{equation}
For any geometric $t$ this has base locus the support of $W_t$. Indeed at most $n$ linear factors vanish at a point and each form is repeated more often. Bertini gives smoothness off the base locus for general $c$. At a base point choose a nonvanishing $t_j$ and a nonvanishing monomial in the first $q+1$ coordinates. The normal summands then give derivatives spanning all $n-q$ normal directions. Since $n-q>q$, incidence dimension excludes singularities anywhere on the base locus for general $c$. The discriminant $\Delta(t,c)$ of \eqref{uniforme3} in $X$ is therefore nonzero as a polynomial in $c$ for every $t$. Every summand vanishes scheme-theoretically on $W_t$.

\section{Excluding unwanted points with moving coefficients}\label{uniform3}

For now take a pair $(t,P)$ of joint degree at most $b$ over $\mathbb Q$. Normalize one nonzero coordinate in each tuple to one. Write $K=\mathbb Q(t)$, $E=K(P)$, $h=h(P)$, and put
\begin{equation*}
c_i=v_i R^i,\qquad F_i=v_i Q_i,\qquad B'=1+h(t)+\sum_i h(v_i)
\end{equation*}
for nonzero $v_i,R\in K$. For a solution outside $W_t$ there are more than $4n$ nonzero terms. Partition them into minimal vanishing sums. The orders of nonzero evaluations $F_i(t,P)$ and $L_i(P)$ are supported at places of total weight $O(B'+h)$ since
\begin{equation*}
h(F_i(t,P))\le ah+B'+O(1),\qquad h(L_i(P))\le h+O(1).
\end{equation*}
These follow directly by local maxima in the normalized coordinates. Thus the radical in each block is $O(B'+h+h(R))$, independently of $D$. Also $\delta_E\ll B'+h$. Applying \eqref{uniforme1} in each block (a two-term ratio is $-1$) and dividing the term ratios by the coefficient ratios gives
\begin{equation*}
D h(L_i(P)/L_j(P))\ll B'+h+h(R)
\end{equation*}
along any edge within a block.

Connect the blocks internally by trees and retain $2n-1$ edges. The rows $L_i-(L_i(P)/L_j(P))L_j$ have rank $n$, since otherwise their common kernel contains a line through $P$ forbidden by the forest condition. Represent $P$ by signed minors of $n$ independent rows. Local determinant bounds show that $h$ is at most the sum of the corresponding ratio heights plus a fixed constant. Consequently, with $C$ independent of $D,t,v_i,R$,
\begin{equation}
(D-C)h\le C(B'+h(R))+CD. \label{uniforme4}
\end{equation}

Write $S_1(R)$ for the weight \textbf{over $K$} of finite places with order exactly one. At any place $w$ of $E$ above one of them, some surviving $F_i(t,P)$ has nonzero order. Otherwise the orders of all surviving terms would be distinct modulo $D$ since they are congruent to $i e(w/v)$ and $D>mb$, an impossibility for a vanishing sum. The sum of weights above $v$ is at least $\lambda_v/b$. Counting zeros and poles gives
\begin{equation*}
S_1(R)\le C'(B'+h).
\end{equation*}
Choose $D$ large enough in \eqref{uniforme4}, depending only on the fixed format and $b$, to obtain
\begin{equation}
S_1(R)\le \tfrac14 h(R)+C_D B'. \label{uniforme5}
\end{equation}
Here and below one can increase each bound to a positive integer.

\section{Avoidance and simple zeros}\label{uniform4}

Fix a qualifying $D$. Choose $J\ge2$ larger than each individual $c_i$-degree in $\Delta$. The polynomial $\Delta(t,(U^{J^i})_i)$ in $U$ is nonzero at every $t$ by uniqueness of base-$J$ expansions. Its coefficient vector at $t$ has projective height at most $C_1(1+h(t))$ by evaluation of fixed polynomials. Any root of a nonzero polynomial has height bounded by the projective coefficient height plus a constant depending on degree. Indeed at each place divide by the actual leading coefficient and use the local root bound, with factor two only at archimedean places. Thus \eqref{uniforme2} chooses $U(t)$ avoiding all these roots. Set $v_i=U(t)^{J^i}$.

Now $\Delta(t,(v_i R^i)_i)$ is nonzero in $R$ by testing at one. Any root has height at most $C_2 B'$ and $B'\ll h(U)$ by \eqref{uniforme2}. Take $T=U^p$ and $R=T^{20}-1$ for a sufficiently large fixed $p$. Then $|h(R)-20h(T)|\le\log 2$ and $R$ avoids these roots. We can require $h(R)>4C_D B'$.

To contradict \eqref{uniforme5}, apply the sharper three-term bound \eqref{three} to $1+R=T^{20}$ over $K$. Let $S$ be the weight of the positive orders of $R$. Outside the zeros and poles of $T$ only these places can contribute to the radical. Hence
\begin{equation*}
20 h(T)\le(21/20)(\delta_K+2h(T)+S)+O(1).
\end{equation*}
Since $\delta_K\ll 1+h(t)$, increasing $p$ gives $S\ge16h(T)$. Counting multiplicities gives $S_1(R)\ge 2S-h(R)\ge h(R)/2$ after another fixed increase if necessary. This contradicts \eqref{uniforme5}. All choices have been made uniformly in $t$.

Clear the common denominator of the coefficients in \eqref{uniforme3} using a power of $F$ from Section~\ref{uniform1} and integer constants. This gives integral bihomogeneous $H$, since $U$ is a ratio of equal-degree forms. The clearing factor never vanishes at degree at most $b$. The proof over bounded-degree algebraic points is complete.

\section{Specializing parameters and witnesses together}\label{uniform5}

Suppose an admissible field gives a bad parameter, either a vanishing discriminant or a point outside the desired subscheme. Spread the parameter and in the second case the witness over a nonempty open of an integral finite étale model of the field over an open of affine $s_1,\ldots,s_j$-space. Shrink to preserve all nonvanishing conditions. The image is open and contains a rational tuple. A closed point above it has degree at most $b$, producing a forbidden algebraic specialization with that \textbf{joint} degree bound. The same argument excludes vanishing of the common denominator. The construction itself gives scheme-theoretic containment before specialization. The argument for tuples of dummy coordinates is unchanged, since every occurrence of the parameter length is allowed in the constants. This establishes the theorem and its family version.

\chapter{Simultaneous consequences}\label{sim}

\section{An open parameter space with all the comparisons}

We bring the geometric and arithmetic constructions together. In this section the arithmetic choice of the coefficient functions is conditional on Hypothesis~\ref{vojhyp}. The geometric assertions for an equation satisfying the indicated open conditions use only the earlier unconditional arguments.

\begin{theorem}\label{joint}
Assume Hypothesis~\ref{vojhyp}. Let $B$ be projective over $\QQ$ and let $Z\subset B\times\PP^q$ be a closed subscheme. Fix $n\ge5$ with $n>2q$, a degree bound $b$ for admissible fields as in Chapter~\ref{uniform}, a genus bound $g_0\ge1$ and $\lambda>0$. In every sufficiently large fibre degree $d$ there exist an open $B^\circ\subset B$ and a smooth family $\mathcal H\subset B^\circ\times\PP^n$ of degree-$d$ hypersurfaces containing $Z^\circ=Z|_{B^\circ}$ with the following properties.
\begin{enumerate}
\item For every admissible field $E$, every $E$-point of $B$ belongs to $B^\circ$, and $Z^\circ(E)=\mathcal H(E)$ over $B(E)$.
\item On every geometric fibre over $B^\circ$, the genus and degree inequalities of Theorem~\ref{main}(i) hold outside $Z$. On every complex fibre all nonconstant entire curves lie in $Z$.
\item For all $0\le g\le g_0$, $l\ge0$, $e>0$ the morphism of relative classical stacks
\[
 \MM_{g,l}(Z^\circ/B^\circ,e)
 \longrightarrow\MM_{g,l}(\mathcal H/B^\circ,e)
\]
is an isomorphism. The local factorization assertion of Theorem~\ref{main}(iii) holds over any base change of $B^\circ$.
\item For a prescribed finite list of Hilbert polynomials one can additionally impose the comparison of Theorem~\ref{hilbertbound} on all the fibres and their relative families.
\end{enumerate}
\end{theorem}
\begin{proof}
Use the presentation by generators and dummy coordinates of Corollary~\ref{cor:uniform}. On the parameter space take the open where the height-expanding rational function $U$ is defined with nonzero numerator and denominator, $R=U^{20p}-1$ is nonzero, and the resulting homogeneous equation has nonvanishing discriminant. Include the nonvanishing of the denominator used to clear coefficients. Pull this open back to $B$. Nonvanishing for bounded-degree parameters was proved in Chapter~\ref{uniform}. It persists at all admissible parameters by the same specialization argument. This proves the first assertion and smoothness. The open can be empty on a component with no points of any of the indicated fields.

On this open take, locally, as the list of generators the original input equations and the normal monomial multiples times the parameter coordinates, before repetition. At least one parameter coordinate is a unit locally, and the monomial multiples generate the normal ideal after twisting. Thus the generators cut out $Z$ scheme-theoretically, also after arbitrary base change. The vector of evaluations of a formal tuple of relation coefficients is sent into a block matrix with $5n+2$ copies for each generator, with individual multipliers $v_iR^i$ and the common clearing factor. They are all units in the chosen trivializations. Hence every nonzero tuple on a geometric fibre has at least $5n+2$ nonzero entries after applying this matrix, even if many generators are redundant or identically zero. The forms $L_i$ are fixed over $\QQ$. Their incidence conditions are geometric.

The number of rows, degrees of generators and number of columns are independent of $D$. Increase $D$ so that \eqref{largeD} holds with $N=n$, and, if requested, so that the bound in Theorem~\ref{hilbertbound} holds. Lemma~\ref{boundedtest} only uses the ambient dimension, tuple format and polynomials. All those choices precede the arithmetic selection of $U$ and $p$. We may therefore use the geometric estimates on every fibre. Section~\ref{moving} applies to the relative equation. For the Hilbert assertion the proof by graded layers is identical with these moving generators. Alternatively work on the relative Hilbert scheme over the Noetherian open $B^\circ$ and pull back its local assertion. Nothing here requires flatness of $Z$ over $B$.
\end{proof}

\begin{corollary}\label{sections}
Under the same hypothesis, if $B$ is integral with admissible function field, rational sections of $\mathcal H$ over $B$ are exactly rational sections of $Z$. This remains true after every dominant integral base change with admissible function field. If the new base is reduced and integral and a section of the hypersurface is regular on an open of it, its factorization is regular on the same open.
\end{corollary}
\begin{proof}
The generic point lands in $B^\circ$. Over the new function field apply the point comparison to that parameter. A rational section is a point of the generic fibre because the morphisms are of finite presentation. On an integral open all pullbacks of local ideal generators vanishing at the generic point vanish identically, proving the assertion about the domain of regularity.
\end{proof}

For a fixed geometrically integral base, the constant-field degree alone does not bound the degree of a finite extension of a purely transcendental field presenting its function field. The admissibility assumption concerns an actual presentation. For a fixed target over a constant field, Proposition~\ref{extensionpoint} gives a separate geometric method when the sectional genus of a model is controlled and the constant points have already been compared. Any one finitely generated field $F/\QQ$ satisfies it for some finite $b$ by choosing a transcendence basis, and a finite list of fields can be treated using the maximum of the resulting bounds. In contrast, one cannot retain equality of all algebraic points over $\overline{\QQ}$ when $Z$ is a proper closed subset of a geometric hypersurface.

\section{A contrast between parameter fields and geometric fibres}

Here is an application to two earlier results also indexed by the Google DeepMind Formal Papers collection \cite{Formal}. We specify the original mathematical statements so that the deductions can be checked independently of any machine formalization. We take neither the catalogue nor a formalization label as a verification of new hypotheses.

\begin{example}[An arithmetic family of smooth input schemes]
Use the characteristic-zero case of the theorem of Asgarli, Ghioca and Reichstein \cite{AGR}. For $q>2$ and $a>2$ one has a $q$-dimensional linear system of degree-$a$ hypersurfaces in $\PP^q$ over $\QQ$ with every rational member smooth. Take $B=\PP^q$ parametrizing this system and $Z$ its universal divisor. Conditional on Hypothesis~\ref{vojhyp}, Theorem~\ref{joint} with $b=1$ gives a smooth family of ambient hypersurfaces over an open containing every rational parameter. The inclusion on each rational fibre preserves all rational points, and on all complex fibres in the open it preserves the positive-degree mapping problems up to genus $g_0$. Since $\QQ(B)$ is rational, it also preserves the rational sections. One may intersect the open with the smooth locus of the input family here without losing any rational parameter. For higher $b$ that last shrinking need not preserve all the required points.

The output hypersurface equation has polynomial dependence on the parameter after clearing denominators. Its degree in the parameter can be large. The linearity assertion of \cite{AGR} concerns the input family only.
\end{example}

\begin{example}[Slow growth on a prescribed plane]\label{slow}
This example is independent of Hypothesis~\ref{vojhyp}. Take $S=\PP^q$ linearly embedded with $q\ge1$ in Theorem~\ref{main}. In the compact-open topology let $\mathcal E(X)=\Hom_{\mathrm{hol}}(\CC,X)$. Then
\[
 \mathcal E(H)=\mathcal E(\PP^q)\ \cup\ \{\text{constant maps into }H\},
\]
and both subsets on the right are closed. The first is closed by evaluation at each point and the second by equality of all evaluation maps. Their intersection is the space of constants in $\PP^q$.

By the slow growth theorem of Chen, Huynh and Xie \cite[Theorem~1.3]{CHX}, given a positive continuous function $\phi$ tending to infinity and a fixed countable nonempty set of directions, one can choose an entire curve into $\PP^q$ with dense translation iterates for every nonzero step in these directions and with characteristic bounded by $\phi(R)\log R$ for large $R$ in their normalization. Compose with the linear inclusion. For any such step the closure of the forward translation orbit in $\mathcal E(H)$ is exactly $\mathcal E(\PP^q)$, by closedness and the subspace topology. The hyperplane bundle restricts to the same bundle with linear inclusion changing the characteristic by at most $O(1)$. The additive ambiguity can be absorbed for large $R$ by starting with $\phi/2$. Thus the whole space of nonconstant entire maps, together with its limiting constants, is captured by one slowly growing curve. No orbit of a nonconstant map can approach a constant outside the plane.
\end{example}

\section{Simultaneous decision problems over arithmetic fields}

The distinction between arithmetic and geometric existence can also be seen in fixed-degree decision problems. We give the deduction with its second input separately identified.

\begin{hypothesis}\label{defZ}
For every number field $L$, the subset $\ZZ\subset L$ has an existential polynomial definition over $L$.
\end{hypothesis}

This is the part of Jaswal and Ryan \cite[Theorem A]{JR} we use. Their general number-field argument uses an asserted $abc$ estimate. We treat the cited preprint as conditional too. For a single field $F$ below, only one auxiliary number field $L$ is needed. No uniform formulas or effective dependence on $L$ are required.

\begin{theorem}\label{arithproblem}
Assume Hypotheses~\ref{vojhyp} and~\ref{defZ}. Fix a finitely generated field $F/\QQ$. There are fixed $N$ and $d_0$ such that for each fixed $d\ge d_0$ one can computably produce smooth degree-$d$ hypersurfaces $H_j/\QQ$ in $\PP^N$ from natural numbers $j$ with the following properties. For every intermediate field $\QQ\subseteq K\subseteq F$, the following questions on the produced inputs have the same computably enumerable complete set of affirmative instances.
\begin{enumerate}
\item Does $H_j$ have a $K$-point?
\item Does $H_j$ contain a projective line defined over $K$?
\item Is there a nonconstant $K$-morphism $\PP^1_K\to H_j$ of a prescribed positive degree $e$?
\end{enumerate}
The same construction works for all $e$ and $K$. Each affirmative instance has a line over $K$ through every $K$-point. The canonical bundles can be required ample.
\end{theorem}
\begin{proof}
Fix a computably enumerable complete subset $A\subset\NN$. Let $k$ be the algebraic closure of $\QQ$ in $F$. This is a number field, by bounding degrees of finite constant extensions using a transcendence basis. In characteristic zero the extension $F/k$ is regular. Choose a smooth geometrically integral projective model $M/k$, allowing $\Spec k$ in dimension zero, by projective closure and resolution. A closed point supplies a number field $L/k$ with $M(L)\ne\varnothing$.

By \cite{DPRM} choose a polynomial in an input and integer witnesses defining $A$. Impose the existential definition from Hypothesis~\ref{defZ} on every witness, replacing natural numbers by sums of four squares where necessary. This yields a fixed affine $L$-scheme $V$ with a coordinate $t$ for which
\[
 V_j(L)\ne\varnothing\quad\Longleftrightarrow\quad j\in A
 \qquad(j\in\NN).
\]
Here the subscript is the fibre over $t=j$. Embed the affine data in $\mathbb A^1\times\mathbb A^m$ and take the closure in $\PP^1\times\PP^m$, using reductions if needed. Boundary points could change the decision problem. Apply Poonen's projective construction \cite[Theorem~1.3]{Poonen} to the closure and its open $V$. It gives a projective $L$-scheme $Y$ mapping to the closure with image of $Y(L)$ exactly $V(L)$. Compose with the first projection. It follows that $Y_j(L)$ is nonempty exactly on $A$.

Use Weil restriction and the diagonal to form
\[
 W=\PP^1_{\QQ}\times_{\operatorname{Res}_{L/\QQ}\PP^1_L}
                  \operatorname{Res}_{L/\QQ}Y.
\]
The restrictions exist for these projective schemes. Indeed after a finite Galois splitting extension they are products of conjugates with permutation descent data. Exterior tensor products of the conjugate ample bundles have compatible descent data and provide projective embeddings by descent. The diagonal imposes equality of all parameter coordinates. For $j\in A$ the point of $Y_j(L)$ gives a point of $W_j(\QQ)$.

Conversely $W_j(F)\ne\varnothing$ gives a point of $Y_j$ over $F\otimes_{\QQ}L$. Project to the quotient $F\otimes_k L$. This is a field by regularity and equals $L(M_L)$, since $L/k$ is finite. The point is a rational map $M_L\dashrightarrow Y_j$. A proper target and a smooth $L$-point of the source give an $L$-point of the target by Lang--Nishimura. One direct proof in positive dimension is to blow up a smooth rational point and use the generic point of its exceptional divisor, a discrete valuation with purely transcendental residue field. Properness gives a point over this residue field, which specializes to an $L$-point on a nonempty open of projective space since $L$ is infinite. In dimension one use the local discrete valuation at the point itself, and in dimension zero the assertion is immediate. Thus $j\in A$.

Embed the projective family $W\times\PP^1$ over the parameter line into $\PP^1\times\PP^q$ using a fixed embedding of $W$ and the Segre embedding with the additional factor. In particular the new ruling curves have degree one. Choose an admissibility bound $b$ for $F$. Apply Theorem~\ref{joint} to this family with any fixed $g_0\ge1$ and $\lambda>0$. Each integer parameter is in the good open. After fixing the resulting equation for the chosen $d$, substitution of $[j:1]$ is computable. We have
\[
 \begin{aligned}
 j\in A&\ \Longrightarrow\ W_j(\QQ)\ne\varnothing
       \ \Longrightarrow\ H_j\text{ contains a line over }\QQ,\\
 j\notin A&\ \Longrightarrow\ W_j(F)=\varnothing
       \ \Longrightarrow\ H_j(F)=\varnothing .
 \end{aligned}
\]
In the first case any positive degree is realized by composing a parametrization with $[u:v]\mapsto[u^e:v^e]$. In the second case evaluating a putative morphism on a rational point is impossible. For any intermediate $K$, a $K$-point belongs after extension to $F$ to the closed subscheme $W_j\times\PP^1$, so already belongs to it over $K$ by faithful flatness. Its ruling gives the claimed line.

Finally, any such $K$ is finitely generated. Extend a transcendence basis of $K$ to one of $F$. Each finite algebraic subextension of $K$ over the first purely transcendental field retains its degree upon adjoining the additional independent variables. Those degrees are bounded by the degree of $F$ over the full purely transcendental field. Hence $K$ has a finite presentation as a field extension and admits a computable presentation by rational functions and finite-extension arithmetic. Points, lines and parametrizations of a fixed degree can all be enumerated and tested there. This also gives the upper bounds on arbitrary promised smooth inputs. Adjunction gives the ampleness assertion.
\end{proof}

The algorithm in Theorem~\ref{arithproblem} is nonuniform in $F$ and $d$. Existence of a fixed finite rational coefficient list allows that list to be built into a program. We have not given an algorithm extracting it from an arbitrary field presentation and a degree. The proof for smooth embedded curves over $\CC$ in Chapter~\ref{smoothrat} has no such arithmetic hypothesis. In particular, the existence of the ubiquitous singular rational cubic there cannot be used to infer anything about the negative instances here.

\section{Dependence of the results}

In the parameter argument the use of Hypothesis~\ref{vojhyp} occurs in Proposition~\ref{radbound}. Any proof of \eqref{many} and \eqref{three} with the same uniformity would suffice in its place. Hypothesis~\ref{defZ} enters only in passing from integer witnesses to field-valued witnesses in Theorem~\ref{arithproblem}. The examples rely directly on \cite{AGR,CHX}.

\backmatter

\end{document}